\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{fancyhdr,booktabs,longtable,array,tabularx,graphicx,mathrsfs}
\usepackage[expansion=false]{microtype}
\DeclareMathAlphabet{\mathsf}{T1}{lmss}{m}{n}

\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue,linkcolor=blue,citecolor=blue,
            urlcolor=blue,filecolor=blue,linktoc=all,bookmarksdepth=3,bookmarksnumbered=true]{hyperref}
\makeatletter
\let\rh@tocpart\l@part
\renewcommand*{\l@part}[2]{\rh@tocpart{#1}{#2}}
\newcommand*{\l@references}[2]{\rh@tocpart{#1}{#2}}
\providecommand*{\toclevel@references}{0}
\renewcommand\part{%
  \if@noskipsec\leavevmode\fi
  \par\nobreak\addvspace{2.5ex}\nobreak
  \@afterindentfalse\secdef\@part\@spart}
\long\def\@part[#1]#2{%
  \def\@currentlabelname{#1}%
  \ifnum\c@secnumdepth>\m@ne
    \refstepcounter{part}
  \fi
  {\parindent\z@\raggedright\interlinepenalty\@M\normalfont
    \ifnum\c@secnumdepth>\m@ne
      \Large\bfseries\leavevmode%
      \addcontentsline{toc}{part}{\thepart\hspace{1em}#1}%
      \partname\nobreakspace\thepart\quad
    \else
      \leavevmode\phantomsection%
      \addcontentsline{toc}{part}{#1}%
    \fi
    \Large\bfseries #2\markboth{}{}\par}%
  \nobreak\vskip 1ex\@afterheading}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.4em}}
\renewcommand*{\l@subsubsection}{\@dottedtocline{3}{4.9em}{4.2em}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newenvironment{papertable}[1]{%
  \begin{center}\begin{minipage}{\linewidth}\centering\normalfont
  \refstepcounter{table}\textbf{Table \thetable.} #1\par\smallskip
}{\par\end{minipage}\end{center}}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\papertitle}{Refinements of Zero Proportions for Level-One Automorphic \texorpdfstring{\(L\)}{L}-Functions}
\newcommand{\paperauthor}{Baiying Liu}
\title{\papertitle}
\author{\paperauthor}
\date{}
\hypersetup{pdftitle={\papertitle},pdfauthor={\paperauthor}}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ind}{\mathbf1}
\numberwithin{equation}{section}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Rea}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\allowdisplaybreaks[1]
\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We study the zeros of standard \(L\)-functions in level-one
families over \(\mathbb Q\), with each form counted once.
For degree \(n\ge2\) we prove that the proportion
of distinct zeros of each Maa\ss{} form is at least
\[
 \frac{1}{n(1+e^{2/n}/4)}-o(1)
\]
as the height \(T\) tends to infinity, uniformly for spectral
parameters of size \(O(T)\). The proof separates prime powers
below \(T^{1-\epsilon}\) and uses Rankin--Selberg positivity.
In particular the lower limiting family proportion satisfies
\(\liminf_{n\to\infty} n\kappa_n^{\rm d}\ge4/5\).

Using the estimates of Axiom Math \cite{B,C} specified below,
we obtain lower bounds of \(86.761819\%\), \(82.633733\%\)
and \(36.6910\%\) for the proportion of simple critical zeros
in degrees two, three and four, respectively. In the first two
degrees we estimate a Gram matrix on five consecutive ordinates.
In degree four we use a convolution inequality for the limiting
Rankin--Selberg measure. In higher degrees we average both end
moduli in the Kuznetsov formula. We give explicit family bounds
for both counts through degree \(32\).
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:families}
For each form \(F\) let \(N(T,F)\) be the number of nontrivial
zeros of its standard \(L\)-function with \(|\Im\rho|\le T\),
counted with multiplicity. Let \(N_0\) count those that are
simple and satisfy \(\Rea\rho=1/2\), and let \(N_{\rm d}\)
count each complex location once within that form, with
no restriction on real part. Write
\[
 \kappa_n=\liminf_{T\to\infty}\frac{\sum_F N_0(T,F)}{\sum_F N(T,F)},
 \qquad
 \kappa_n^{\rm d}=\liminf_{T\to\infty}
             \frac{\sum_F N_{\rm d}(T,F)}{\sum_F N(T,F)} .
\]
In degree two we take the level-one Maa\ss{} family of both
parities together, or separately the even-weight holomorphic
family. In degree three we use a regular spherical spectral
region as specified in Section~\ref{ax28:gram}.

For \(n\ge4\) let \(\mathcal F_\Omega(T)\) consist of the members
of an orthonormal basis of cuspidal Hecke eigenforms on
\[
 X_n=\mathrm{SL}_n(\mathbb Z)\backslash
       \mathrm{SL}_n(\mathbb R)/\mathrm{SO}(n)
\]
whose imaginary spectral parameters belong to \(T\Omega\).
For even \(n\) we include both reflection sectors. Here \(\Omega\)
is permutation invariant, compact of positive volume in the
real trace-zero hyperplane and has null boundary. These are
standard degree-\(n\) functions in the level-one \(\mathrm{GL}_n\)
setting over \(\mathbb Q\). Each form has weight one in the sums.
We always let \(T\to\infty\) for fixed \(n\) before letting \(n\to\infty\).

\paragraph{The unconditional estimate.}
For this result let \(n\ge2\) and let \(F\) correspond to a unitary cuspidal
representation of \(\mathrm{GL}_n(\mathbb A_{\mathbb Q})\) with
trivial central character, unramified at each finite place.
At infinity the Langlands parameter is the direct sum of the characters
\(\operatorname{sgn}^{e_F}|\cdot|^{\mu_j}\), \(1\le j\le n\),
with common parity \(e_F\in\{0,1\}\) and \(\sum_j\mu_j=0\).
The central character forces \(ne_F\) to be even. Thus the
setting includes both reflection types for even \(n\).
Write \(t_j=\Im\mu_j\). The nontrivial zeros are
the zeros of the completed standard function.

\begin{theorem}[Distinct zeros of an individual form]\label{un:thm}
Fix \(n\ge2\) and \(A>0\). As \(T\to\infty\), uniformly for
the above forms \(F\) satisfying \(\max_j|t_j|\le AT\), we have
\begin{equation}\label{un:uniform}
 \frac{N_{\rm d}(T,F)}{N(T,F)}
 \ge c_n-o_{n,A}(1),\qquad
 c_n=\frac{1}{n(1+e^{2/n}/4)} .
\end{equation}
For a fixed form \(F\) we have
\begin{equation}\label{un:fixed}
 \liminf_{T\to\infty}\frac{N_{\rm d}(T,F)}{N(T,F)}
 \ge \frac{1}{n+1/(3n)} .
\end{equation}
\end{theorem}

\sectionopening{Theorem~\ref{un:thm} gives an unconditional
bound for distinct zeros. Its proof in Sections~\ref{un:analytic}
and~\ref{un:moment} is independent of the family estimates in
the intervening sections. We compare our bounds with those of Axiom Math \cite{B,C}
for the same spectral families. Sections~\ref{ax28:gram} and
\ref{ax28b:fourlaw} treat \(2\le n\le4\).
For \(n\ge5\) we relate both counts to the distribution of the
Rankin--Selberg coefficients in Section~\ref{ax28g:rank}.
Theorem~\ref{ax28j:table} gives the resulting bounds.}

\begin{corollary}\label{un:fam}
Fix \(n,A\) as in Theorem~\ref{un:thm}. For each \(T\) let
\(\mathcal F(T)\) be a finite set in its range and let the
weights \(q_F=q_F(T)\ge0\) have positive
sum for all sufficiently large \(T\). Then
\[
 \kappa_n^{\rm d}(q):=\liminf_{T\to\infty}
 \frac{\sum_{F\in\mathcal F(T)}q_FN_{\rm d}(T,F)}
      {\sum_{F\in\mathcal F(T)}q_FN(T,F)}
 \ge c_n .
\]
In particular, for the natural proportion \(\kappa_n^{\rm d}\)
in the level-one spectral families of \cite{C},
\begin{equation}\label{un:rate}
 \liminf_{n\to\infty}n\kappa_n^{\rm d}\ge\frac45,
 \qquad
 -\log\kappa_n^{\rm d}\le\log n+\log(5/4)+O(1/n).
\end{equation}
\end{corollary}
\begin{proof}
Lemma~\ref{un:count} gives \(N(T,F)>0\) uniformly for large
\(T\). Multiply \eqref{un:uniform} by \(q_FN(T,F)\) and sum.
The same error bound applies to each term, irrespective of the
weights. In the application \(q_F=1\) and \(t\in T\Omega\), where
\(\Omega\) is compact, permutation invariant, of positive volume
and with null boundary in \(\sum t_j=0\). Compactness gives \(A\).
The interior contains a ball away from all \(t_i=t_j\) for \(i\ne j\).
Apply the spherical Weyl law of Finis and Matz
\cite[Theorem 1.1 and Remark 1.3]{unFM} to \(\mathrm{GL}_n\)
with the unit of the full-level Hecke algebra and this ball
in imaginary spectral coordinates. The ball has smooth
boundary, and the derived group \(\mathrm{SL}_n\) is covered
by the verification of \(\mathrm{(TWN+)}\) cited immediately
before that theorem. The spectral count in \cite[(1.1)]{unFM}
distributes the mass over the Weyl orbit. A representative in
the ball suffices since \(\Omega\) is permutation invariant.
The Plancherel main term has positive leading coefficient and
the sum of the Hecke function over the rational center is
positive already at the identity. Thus the spherical cuspidal
spectrum gives nonemptiness. Here the central character is trivial since
it is unramified everywhere, trivial on the positive real
center and \(\mathbb Q\) has class number one.
Finally \(nc_n=(1+e^{2/n}/4)^{-1}\).
\end{proof}

In particular \(-\log\kappa_n^{\rm d}=o(n)\), which implies
the \(3n/16+O(n^{1/3})\) upper bound of Section~\ref{sec:short-rate}
without any estimates from \cite{B,C}. In the proof we take
Fourier support \([-d/n,d/n]\) with \(d<1\) on the scale \(n\log T\).
This separates the logarithms of the prime powers. The inequality
\eqref{un:triangle} leaves just one factor \(\log p\), so that
Lemma~\ref{un:rs} applies to each form. No change of weights
is required.

\paragraph{Bounds from family averages.}
For each \(T\) we sum the zero counts over the forms in the
family, giving each form weight one. We divide each sum by
\(\sum_F N(T,F)\) and take the lower limit as \(T\to\infty\).
The percentages in Table~\ref{tab:comparison} refer to these
ratios of sums. They need not hold for each individual form.

For the simple critical count and the distinct count in small
degrees we use the pair correlation estimates of Axiom Math
\cite[(3.7) and Theorem A.14.1]{B} and \cite[(9.6)--(9.8)]{C}.
For \(n\ge4\) the passage to natural weights uses
\cite[Section 12.3 and (13.5)--(13.7)]{C}.
Table~\ref{tab:dependencies} gives the other estimates used in
the proof. Section~\ref{sec:notation} identifies the Dirichlet
zero theorem used for long prime sums.

For the Maa\ss{} families one may take the larger of the
distinct percentage in Theorem~\ref{paper:main} and \(100c_n\)
from Corollary~\ref{un:fam}. For \(17\le n\le32\) the
unconditional bound alone exceeds the distinct entries of
Section~\ref{ax28j:finite}. In particular \(100c_{32}>2.468163\).
These comparisons follow by bounding \(e^{2/n}\) between its
Taylor sum through degree \(24\) and that sum plus the first
omitted term divided by \(1-2/(26n)\).

\begin{theorem}[Natural proportions from family averages]\label{paper:main}
For the families defined above, the last two
columns of Table~\ref{tab:comparison} give strict lower bounds for \(100\kappa_n\) and
\(100\kappa_n^{\rm d}\), respectively. The first two numerical
columns give the bounds of Axiom Math \cite[Table 1]{B} and
\cite[Theorem 1.1 and the table following Corollary 1.2]{C}.
\begin{papertable}{Lower bounds for the two zero proportions in percent}\label{tab:comparison}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
&\multicolumn{2}{c}{Axiom Math}&\multicolumn{2}{c}{Theorem~\ref{paper:main}}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Degree&Simple critical&Distinct&Simple critical&Distinct\\\midrule
2&86.688392&93.375172&86.761819&93.435119\\
3&81.530203&91.315489&82.633733&91.392798\\
4&28.747331&63.094645&36.6910&68.7362\\
5&4.805296&36.332568&7.03229&41.0486\\
6&1.784354&28.390682&2.14742&31.3496\\
7&0.678640&21.622157&1.21464&27.5474\\
8&0.257526&16.241141&0.699447&24.4449\\
10&0.033969&8.846819&0.177490&18.2921\\
16&0.000021&1.212090&\(4.62710\cdot10^{-4}\)&5.60936\\
32&\(6.97330238\cdot10^{-16}\)&0.004837&\(3.88273\cdot10^{-13}\)&0.159226\\
\bottomrule
\end{tabular}
\end{papertable}
Table~\ref{tab:higher} gives the bounds for every \(5\le n\le32\). For \(z_0\) the unique solution of
\(z/2+\cot(z/\sqrt2)/\sqrt2=2\) in \((1/2,3/5)\),
\[
 -\log\kappa_n\le
 \frac{n(\log n+2\log\log n)}{2(2-z_0)}+O(n),
 \qquad
 -\log\kappa_n^{\rm d}\le 3n/16+O(n^{1/3}).
\]
\end{theorem}

\paragraph{Comparison with Axiom Math.}
For the two degree-two families and the spherical family of
degree three, Axiom Math \cite[Table 1]{B} gives the first two
lines of the comparison. We retain the arithmetic estimates
of that paper and change the finite inequality for the zeros.
For example, the lower bound for simple critical zeros in
degree three increases from \(81.530203\%\) to \(82.633733\%\).
In degree four, the corresponding increase from \(28.747331\%\)
to \(36.6910\%\) comes from a restriction on the limiting
Rankin--Selberg measure. It enters when one passes from
harmonic to natural weights.

The dependence on \(n\) is different for the two counts.
For \(n\ge64\), \cite[Corollary 1.2]{C} gives
\[
 \kappa_n\ge n^{-14/5}(112n\log n)^{-5(n+1)/14},
 \qquad
 \kappa_n^{\rm d}\ge
 \left(1+0.27\cdot 2^{n(n-1)/(2n-3)}\right)^{-1}.
\]
The second bound holds for \(n\ge5\). Table~\ref{tab:rates}
compares the resulting upper bounds with those of Theorem~\ref{paper:main}.
\begin{papertable}{Upper bounds for the logarithmic rates}\label{tab:rates}
\(
\begin{array}{c|cc}
 &\text{Axiom Math}&\text{Theorem~\ref{paper:main}}\\ \hline
 \displaystyle\limsup_{n\to\infty}
 \frac{-\log\kappa_n}{n\log n}
 &\displaystyle\frac5{14}&\displaystyle\frac1{2(2-z_0)}\\[6pt]
 \displaystyle\limsup_{n\to\infty}
 \frac{-\log\kappa_n^{\rm d}}{n}
 &\displaystyle\frac{\log 2}{2}&\displaystyle 3/16
\end{array}
\)
\end{papertable}
The first inequality improves strictly since \(z_0<3/5\).
For distinct zeros, Corollary~\ref{un:fam} further reduces
the second upper bound to zero unconditionally.
Both comparisons concern lower bounds for the same ratios
of sums. Each location is counted separately for each form.

\paragraph{New ingredients.}
The five consecutive ordinates already occur in
\cite[Lemma 4.1 and Section 4.3]{B}. For \(n=2,3\) we vary the
Fourier coefficients separately for each degree and each
numerator. In degree four we retain the cubic term in the
logarithm of the Laplace transform and use positivity to bound
the convolution square. For \(n\ge5\) we use the full positive
measure in the logarithmic derivative to control the passage
to natural weights. Averaging the geometric side of the Kuznetsov
formula extends the range of the prime variance estimate.
For \(n\ge11\) we apply the large sieve separately to the two
end moduli, which gives the coefficient \(3/16\).
Section~\ref{sec:outline} describes how they enter the proof.

\paragraph{Acknowledgment.}
OpenAI Codex (GPT) and Anthropic Claude assisted the author
with drafting the manuscript, checking references, searching
for improved bounds, and reviewing the proofs.

\section{Notation and preliminaries}\label{sec:notation}

\sectionopening{In this section, we record the normalizations for
the two averages in Section~\ref{sec:families}. We specify the
arithmetic results used in Sections~\ref{ax28:gram},
\ref{ax28b:fourlaw} and \ref{ax28h:quarter}.}

For a nonnegative spectral weight \(h_F\) and
\(D_F=L(1,F,\mathrm{Ad})\), write
\[
 \mathbb E_h V=\frac{\sum_F h_F V_F/D_F}{\sum_F h_F/D_F},
 \qquad
 \mathbb E_{\rm nat}V=\frac{\sum_F h_F V_F}{\sum_F h_F}.
\]
For the holomorphic family use the adjoint value with the
normalization of \cite[Section 3]{B}. A common factor cancels
from either average.

\begin{lemma}[Change of weights]\label{lem:weights}
Let \(0\le V_F\le1\), \(\mu=\mathbb E_hD_F>0\) and \(P_F\ge0\).
If \(\Delta=\mathbb E_h|D_F-P_F|<\mu\), then
\[
 \left|\mathbb E_{\rm nat}V-
 \frac{\mathbb E_h(P_F V_F)}{\mathbb E_h P_F}\right|
 \le\frac{\Delta}{\mu}.
\]
\end{lemma}
\begin{proof}
Put \(v=\mathbb E_h(P_FV_F)/\mathbb E_hP_F\). Since
\(\mathbb E_hP_F\ge\mu-\Delta>0\), we have \(0\le v\le1\) and
\[
 \mu(\mathbb E_{\rm nat}V-v)
 =\mathbb E_h((D_F-P_F)(V_F-v)).
\]
The right side has absolute value at most \(\Delta\).
\end{proof}

The lemma is applied to bounded proportions. To recover
the ratio of sums in Theorem~\ref{paper:main}, one also needs
the zero counts on each spectral region. For these counts we use
\cite[Lemmas 3.1 and 3.9]{B} in degrees two and three and
\cite[(9.2) and Section 12.3]{C} in higher degrees.

The prime estimates in \cite[Section 3.1 and Lemma A.1.4]{B}
and \cite[Section 8.1]{C} use the Dirichlet zero theorem
\texttt{LFunction\_eq\_zero\_re} of \cite{Ser}, whose
verification is reported in \cite{Suth}.
For every Dirichlet character \(\chi\), including the character
modulo one, it gives
\[
 L(s,\chi)=0,\quad 0<\Rea s<1
 \quad\Longrightarrow\quad \Rea s=\tfrac12.
\]
This includes imprimitive characters, since the omitted Euler
factors have zeros only on \(\Rea s=0\). Together with classical
nonvanishing on \(\Rea s=1\) and the Euler product it excludes
zeros throughout \(\Rea s>1/2\).
For the identification with the classical Dirichlet
\(L\)-function see \cite[Section 3.1]{B}. The argument requires no
zero-location hypothesis for the cuspidal \(L\)-functions in
our families.

For an integrable function \(f\) and finite measures
\(\sigma,\tau\) on \(\mathbb R\) we use
\[
 \widehat f(t)=\int_{\mathbb R}f(v)e^{-2\pi itv}\,dv,
 \qquad
 (\sigma*\tau)(E)=\iint\ind_E(u+v)\,d\sigma(u)\,d\tau(v).
\]
A convolution power of order zero denotes the unit mass at zero.
All estimates in \(T\) are for fixed degree unless stated otherwise.

\begin{lemma}[Completion over \(\mathbb Z_p\)]\label{lem:completion}
Let \(\mathcal R=\mathbb Z_p\), \(D\in M_r(\mathcal R)\),
\(v_p(\det D)=e>0\). Fix \(\epsilon\in\mathcal R^\times\) and consider
\[
 G=\begin{pmatrix} D&X\\Y&z\end{pmatrix},
 \qquad \det G=\epsilon\in\mathcal R^\times,
\]
with integral entries and scalar \(z\). Modulo \(D\mathcal R^r\)
and \(\mathcal R^{1\times r}D\), respectively, the possible
pairs \((X,Y)\) number at most \(\varphi(p^e)\).
They occur only if \(\mathcal R^r/D\mathcal R^r\) is cyclic.
\end{lemma}
\begin{proof}
Integral changes of bases on the two sides of \(D\) carry the
two quotients isomorphically to the corresponding quotients
for its Smith normal form and multiply \(\epsilon\) by a fixed
unit. Since the rank modulo \(p\) increases by at most two
on adjoining the last column and the last line, the rank of
\(D\bmod p\) is at least \(r-1\). Thus in these bases
\(D=\operatorname{diag}(1,\ldots,1,p^e)\).
Integral operations using the unit pivots reduce the borders
to their last coordinates \(x,y\bmod p^e\). The remaining
determinant equation is
\[
 p^e z'-xy=\epsilon',\qquad \epsilon'\in\mathcal R^\times.
\]
Each unit \(x\bmod p^e\) determines \(y\equiv-\epsilon'/x\bmod p^e\).
Once lifts have been fixed the corner \(z'\) is unique.
\end{proof}

\section{Outlines of the proofs}\label{sec:outline}

\sectionopening{In this section, we describe the estimates that
lead to Theorem~\ref{paper:main}. Section~\ref{ax28:gram}
treats the low degrees directly. From degree four onwards the
passage to natural counts also involves a limiting measure.}

\proofstep{Degrees two and three}
The finite inequalities of Knausg{\aa}rd
\cite[Propositions~3.3 and~5.3]{Kna}, used in \cite[Section 3]{B},
involve eight points for the simple count and seven for the
distinct count. In Lemma~\ref{lem:five} we instead estimate
the trace on five consecutive points and sum over all such
groups. A given gap has total coefficient at most \(2(g+h)\).
For a test density \(f\) the two expressions to maximize are
\[
 \frac{2-C_b(f)-2b(g+h)}{1-x},\qquad
 \frac{3-C_b(f)-2b(g+h)}{2-x}.
\]
Here \(C_b\) is defined by \eqref{ax28:energy}. We vary \(f,g,h,x\)
together. In degree three we apply the local estimate
\cite[Theorem A.14.1]{B} for each \(b<4/3\) to both numerators.
The exclusion of neighborhoods of the spectral shifts is
removed only after averaging the bounded proportions.

\proofstep{Degree four}
Write \(\eta_4=\mu_4-\nu\) as in Section~\ref{ax28b:fourlaw}.
The support of \(\eta_4\) lies in \([1,2]\). On \([2,4)\) the measure
representing the logarithm of \(Z\) is therefore
\[
 \eta_4-\tfrac12\eta_4^{*2}+\tfrac13\eta_4^{*3}.
\]
Positivity in \eqref{ax28b:log} and the inequality on the
shorter interval \([2,3)\) give \eqref{ax28c:measure}.
Testing this relation at two frequencies while retaining the
quotient in Lemma~\ref{ax28e:lp} yields Theorem~\ref{thm:four}.

\proofstep{The simple count for large \(n\)}
The choice \(f_b^*(v)=z\cos(2zv)/\sin z\), \(z=b/\sqrt2\),
on \([-1/2,1/2]\) gives energy \(C^*(b)\).
The inequality \(C^*(b)<2\) begins at \(b>z_0\).
A term of order \(j\sim n/(2(2-z_0))\) in the positive
convolution expansion then gives \eqref{ax28g:asS}.
The factorial \(j!\) accounts for the leading term of
\(-\log\kappa_n\) in this estimate.

\proofstep{The distinct count for large \(n\)}
In \cite[Section 13]{C} the prime exponent \(\alpha=n-3/2\) gives
the parameter \(L=n(n-1)/(2\alpha)\). Averaging the logarithmic
derivative on vertical lines replaces the factor \(2^L\) in
the upper estimate for the change of weights by
\(\exp(L/2+O(L^{1/3}))\). This alone gives the coefficient \(1/4\).

To decrease \(L\) we prove that the variance of a prime sum
tends to zero on each compact subinterval of
\(\alpha<\log p/\log T<\beta\). Lemmas~\ref{ax28h:gap}
and~\ref{lem:rescale} then permit the replacement \(L\mapsto n(n-1)/(2\beta)\).

\begin{lemma}[Dependence on the prime exponent]\label{lem:rate}
Let \(\beta_n/n\to \vartheta>0\), and put \(L_n=n(n-1)/(2\beta_n)\).
If \(-\log\kappa_n^{\rm d}\le L_n/2+O(L_n^{1/3})\), then
\[
 \limsup_{n\to\infty}\frac{-\log\kappa_n^{\rm d}}n
 \le\frac{1}{4\vartheta}.
\]
\end{lemma}
\begin{proof}
Divide by \(n\) and use \(L_n/(2n)=(n-1)/(4\beta_n)\)
and \(L_n^{1/3}/n=O(n^{-2/3})\).
\end{proof}

Lemma~\ref{lem:rate} gives the comparison in Table~\ref{tab:exponents}.
\begin{papertable}{Prime ranges and the exponent for distinct zeros}\label{tab:exponents}
\(
\begin{array}{c|cc}
 &\lim_{n\to\infty}\beta_n/n&1/(4\vartheta)\\ \hline
 \text{One end modulus, Theorem~\ref{ax28h:main}}&7/6&3/14\\
 \text{Prescribed frequency, Theorem~\ref{ax28i:main}}&5/4&1/5\\
 \text{Both end moduli, Theorem~\ref{ax28k:main}}&4/3&3/16
\end{array}
\)
\end{papertable}
The last step uses the residue dependence in
Lemma~\ref{ax28k:local} and the mixed derivative estimate
in Lemma~\ref{ax28k:real}. Together they permit a second
application of the large sieve before the sum over moduli
is estimated in absolute value.

The length of the prime sum in the zero statistic plays a
different role. For the exponent \(3/16\), the uniform density
on an interval of length \(b<1\) gives the reciprocal bound
\(1/b+b/3\) in Lemma~\ref{lem:short-reciprocal}. Letting
\(b\uparrow1\) gives \(4/3\). The longer prime sums of
\cite[Section 8]{C} improve this constant to \(1.25980440\)
for \(n\ge6\) by Lemma~\ref{ax28g:energy}. We use this
improvement in the numerical bounds of Section~\ref{ax28j:finite}.

\paragraph{Dependence of the estimates.}
Table~\ref{tab:dependencies} lists the results of Axiom Math
\cite{B,C} used in proving Theorem~\ref{paper:main}.
For \(n\ge5\) we enlarge the range of the variance estimate
while retaining the limiting law of \cite[Section 13.2]{C}.
The proof of Theorem~\ref{un:thm} is independent of these
family estimates.

\begin{papertable}{Estimates used in Theorem~\ref{paper:main}}\label{tab:dependencies}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.29\linewidth}
 >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.23\linewidth}@{}}
\toprule
Estimate & Results used & Deduction here\\
\midrule
Degrees two and three & \cite[Lemmas 3.1, 3.4, 3.5, 3.9,
(3.7) and Theorem A.14.1]{B},
Lemma~\ref{lem:five} & Theorem~\ref{ax28j:small}\\
Degree four & \cite[(13.5)--(13.7), (13.17)--(13.18)]{C},
Lemma~\ref{ax28f:chord}, Proposition~\ref{ax28e:transfer}
& Theorem~\ref{thm:four}\\
Natural proportions, \(n\ge5\) & \cite[(11.1)--(11.2), (13.5)--(13.9)]{C},
Lemma~\ref{ax28g:energy}
& Propositions~\ref{prop:transfer} and~\ref{prop:mass}\\
Squarefree indices & \cite[(4.1)--(4.5), Lemma 5.2 and (5.2)]{C},
Lemmas~\ref{ax28h:real}--\ref{ax28h:sieve}
& Proposition~\ref{ax28h:diag}\\
Prime variance and support & \cite[(4.4), Sections 7.2 and 13.2]{C},
the diagonal estimate in the chosen range
& Lemmas~\ref{ax28h:gap} and~\ref{lem:rescale}\\
One frequency (Section~\ref{ax28i:fifth}) & Lemmas~\ref{lem:completion},
\ref{lem:inverse} and~\ref{ax28i:local}
& Proposition~\ref{ax28i:diag}\\
Range for each degree & Sections~\ref{sec:sieve} and~\ref{sec:sum},
\cite[Sections 4.3 and 5.3]{C} & Theorem~\ref{ax28j:end}\\
Two end moduli and the exponent \(3/16\) &
\cite[(7.11)--(7.12), (9.1)--(9.7)]{C},
Lemmas~\ref{ax28k:local}--\ref{lem:short-reciprocal} &
Theorem~\ref{ax28k:main}\\
\bottomrule
\end{tabularx}
\end{papertable}
The diagonal estimates are proved on the geometric side of
the trace formula. They do not use the vanishing of the
prime variance. In each application we first fix a compact
interval of prime exponents, apply Lemma~\ref{ax28h:gap}
on that interval and then use Lemma~\ref{lem:rescale}.

\begin{proof}[Proof of Theorem~\ref{paper:main}]
Theorems~\ref{ax28j:small} and \ref{thm:four} give the bounds
through degree four. Theorem~\ref{ax28j:table} gives the
remaining entries. The estimate for \(\kappa_n^{\rm d}\)
as \(n\to\infty\) follows from Theorem~\ref{ax28k:main}.
The simple-zero estimate follows from \eqref{ax28g:asS}.
\end{proof}

\part{Zeros in degrees two, three and four}

\section{Full-height families in degrees two and three}
\label{ax28:gram}
\sectionopening{In this section, we apply the pair correlation estimates of
\cite[(3.7) and Theorem A.14.1]{B} to a different test function for each count in
Section~\ref{sec:families}. Lemma~\ref{lem:five} estimates
the contribution of five consecutive ordinates to the
trace of a function of the Gram matrix.}

In degree two take the level-one Maa\ss{} basis of both parities with
\(t_F\in[T,2T]\), or all normalized level-one holomorphic eigenforms of
even weight in \([T,2T]\). In degree three take the level-one spherical
basis with \(\mu_F/T\) in a fixed Weyl-invariant compact subset of the
imaginary trace-zero plane, disjoint from the walls, with nonempty
relative interior and null boundary. Use each form once and count a
distinct dual separately when present. In each family let \(N,N_0,N_d\)
count respectively occurrences, simple critical-line zeros and distinct
complex locations of completed standard zeros with \(|\Im\rho|\le T\).
Let \(\kappa_S,\kappa_D\) be the lower limits of \(\sum N_0/\sum N\) and
\(\sum N_d/\sum N\) within the specified family.

\begin{theorem}[Degrees two and three]\label{ax28j:small}
For the three families just defined we have
\begin{equation}\label{ax28j:smallres}
\begin{array}{c|cc}
 n&\kappa_S&\kappa_D\\\hline
 2\ \text{(each family)}&>0.86761819&>0.93435119\\
 3&>0.82633733&>0.91392798
\end{array}
\end{equation}
The bounds also hold upon imposing
\(\mathfrak C_F=\prod_j(1+|\beta_{j,F}|)\le cT^n\)
on the real gamma shifts of \cite{B} for a fixed \(c>0\)
whose limiting sublevel set has positive natural mass.
\end{theorem}

We use \(S\) for the simple critical count and \(D\) for the
distinct count. For each degree and numerator choose a density
\(1+\sum_{j=1}^{10}a_j\cos(2\pi jv)\) on \([-1/2,1/2]\)
and zero elsewhere. In the order \(2S,2D,3S,3D\)
the vectors \(10^4(a_1,\ldots,a_{10})\) are
\[
\begin{gathered}
(2344,-653,157,7,-63,105,-124,-54,40,-31),\\
(2401,-668,169,56,-91,171,-58,-61,42,-32),\\
(2047,-605,139,56,-91,155,-1,-44,32,-24),\\
(2126,-597,158,124,-138,198,46,-46,34,-26).
\end{gathered}
\]
For each density, \(\int f=1\) and \(\sum_j|a_j|<0.7\).
We use the coefficients in Table~\ref{tab:five} in Lemma~\ref{lem:five}.
\begin{papertable}{Coefficients for Lemma~\ref{lem:five}}\label{tab:five}
\begin{tabular}{crrrrr}
\hline
Case&\(10^6g\)&\(10^6h\)&\(10^3w\)&\(10^3z\)&\(10^6x\)\\\hline
\(2S\)&1081&1963&375&518&13429\\
\(2D\)&1657&2683&385&483&17993\\
\(3S\)&1425&2278&381&458&15157\\
\(3D\)&1811&2666&408&659&17995\\\hline
\end{tabular}
\end{papertable}

Use \(J=[-1/2,1/2]\), \(f(v)=\ind_J(v)(1+\sum_{j=1}^{10} a_j\cos(2\pi jv))\),
\(K=\widehat f\) with exponential \(e^{-2\pi itv}\), and set
\begin{equation}\label{ax28:energy}
 C_b(f)=b^{-1}\int f^2+\iint\min(b|v-w|,1) f(v)f(w)\,dv\,dw .
\end{equation}

In each case put \(q_f=2(g+h)\) and \(\theta=9/10\).
\begin{lemma}[Five consecutive ordinates]\label{lem:five}
For a finite set of distinct real points \(Y=\{y_i\}\), put
\(G_{ij}=\sqrt{m_i m_j}K(y_i-y_j)\) and \(\phi_c(t)=t^2-(t-c)_+^2\).
Take \(c=2\) with \(m_i=1\), or \(c=67/20\) with \(m_i\in\{1,2\}\). Then
\begin{equation}\label{ax28:clipped}
 \operatorname{tr}\phi_c(G)\ge
 \sum_i(m_i^2+x)-q_f\operatorname{diam}Y-4x .
\end{equation}
\end{lemma}
\begin{proof}
Here are the finite inequalities used in the proof, with verification
below. Write \(\operatorname{sinc}(u)=\sin(\pi u)/(\pi u)\) by continuity
and
\[
 F_*(u)=0.675\big(\operatorname{sinc}(\theta(u-1/2))
                 +\operatorname{sinc}(\theta(u+1/2))\big)^2 .
\]
Then \(F_*\ge f\), and \(K(t)^2\ge1/40\) on \([0,\theta]\).
For four gaps \(d_i\ge\theta\), \(0\le i\le3\), let
\(D_{ij}=\sum_{i\le k<j}d_k\), \(\gamma=(g,h,h,g)\). In order of increasing
starting index at lags \(1,2,3,4\) the lists \(w_{ij}\) are
\((w,1-w,1-w,w)\), \((z,2-2z,z)\), \((1,1)\) and \((2)\). We use
\begin{equation}\label{ax28:boxes}
 \sum_i\gamma_i d_i+\sum_{0\le i<j\le4}w_{ij}K(D_{ij})^2\ge x.
\end{equation}
On a separated set, comparison of quadratic forms with \(F_*\)
bounds \(G\) above by \(\widehat F_*(0)\operatorname{diag}(m_i)\).
Indeed the sum before squaring has transform
\((2/\theta)\cos(\pi y)\ind_{[-\theta/2,\theta/2]}(y)\), so the
transform of the square vanishes for \(|y|\ge\theta\),
and \(\widehat F_*(0)=1.35(1+\operatorname{sinc}(\theta))/\theta<1.664\).
Hence \(\phi_c(G)=G^2\). Sum \eqref{ax28:boxes} over all groups of five consecutive points. The coefficient of each gap is at most \(q_f\) and that of each \(K(D_{ij})^2\) is at most two, as in the off-diagonal terms of \(\operatorname{tr}G^2\). This proves \eqref{ax28:clipped}
including blocks of fewer than five points. We take the
diameter of the empty set to be zero.

Whenever two remaining points are closer than the separation
threshold, select the pair and delete both points. The procedure
terminates with disjoint pairs and a separated remainder. The trace of a
convex function cannot increase under block pinching, by expressing
the diagonal in an eigenbasis of the blocks as convex combinations
of the original eigenvalues. For each pair the eigenvalue spread
increases with squared overlap at fixed trace, so the least allowed
trace of \(\phi_c\) is bounded below by the value at overlap squared
\(1/40\). At that value both eigenvalues are at most
\(1+1/\sqrt{40}\) or \(2+2/\sqrt{40}\) respectively, below \(c\).
The increment above the diagonal squares is \(2m_i m_j/40>2x\).
The remaining diameter can only decrease. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28j:small}]
Write \(\ell=n\) for the degree. Let \(L=\ell\log T\), \(M=TL/(2\pi)\), \(B_2=3/2\), \(B_3=4/3\) and fix
\(0<b<B_\ell\). Use a fixed smooth spectral weight supported in a
regular compact set and a fixed Hecke polynomial \(P\) as in
\cite[Section 3]{B}, nonnegative on the cuspidal and continuous
spectra with positive limiting harmonic mean, even at each prime
in degree two. Fix a positive length interval \(I\subset[-1,1]\)
for the normalized ordinate \(\Im\rho/T\). On the enlarged
Maa\ss{} support require uniform separation of \(I\) from both
signs of the normalized spectral shifts. In degree two the interior
cutoffs of \cite[Sections 3.5 and 4.1]{B} allow \(I=[-1,1]\).

In degree two the height exponent is \(\tau=1\).
Choose a slightly larger Fourier support \(b<b'<3/2\)
and \(\max(0,2(b'-1))<\Delta<1\) as in \cite[Section 3.2.4, (3.7)]{B}.
In degree three take the prime cutoff \(T^\lambda\) and the support
of the smooth majorant in \([-b',b']\), where
\[
 \max(3b,7/2)<\lambda<4,\qquad b<b'<\lambda/3 .
\]
Thus \cite[Theorem A.14.1]{B} applies directly. Its bound for
the second trace holds for every bounded even probability density
in the specified interval, before the choice of which zeros to count.

Write \(z=(\rho-1/2)/i\), \(v_z(u)=\sqrt{f(u/b)/b}\,e^{iLuz}\).
Take the weights of \cite[Lemma A.1.5]{B} for a smooth \(0\le H\le1\)
supported in the interior of \(I\), equal to one off two end strips
of total length \(2\xi |I|\). The weights at real points in the central interval are one.
On all occurrences with \(\Rea z/T\in I\), form
\(A=\sum_z w_z v_z v_{\bar z}^*\). Write \(\mathbb E_P\) for
the smooth tilted harmonic mean. By \cite[Lemma 3.1, (3.7)
and Theorem A.14.1]{B},
\begin{equation}
 N_I=|I|M+o(M),\quad \operatorname{tr} A=M\int H+o(M),\quad
 \limsup_T\mathbb E_P\frac{\operatorname{tr}A^2}{M}
 \le C_b(f)\int H^2 .
\end{equation}
The count and trace errors are uniform by \cite[Lemma 3.1]{B}.
For the last inequality we use \cite[(3.7)]{B} in degree two
and \cite[(A.14.1)]{B} in degree three. Both estimates hold
for every bounded even probability density on \([-1/2,1/2]\)
in the stated range \(b<B_\ell\).

Let \(A_1\) be the sum over selected real points in the central interval, retaining
multiplicities. Write \(A-A_1=Q_+-Q_-\) for the positive and negative
parts, and let \(p\) be the rank of \(Q_+\). Then
\[
 \operatorname{tr} A^2\ge
 2c\operatorname{tr} A-c^2p-2c\operatorname{tr} A_1+
 \operatorname{tr}\phi_c(G).
\]
Indeed discard \(2\operatorname{tr} A_1Q_+\ge0\) and use
\(\operatorname{tr}Q_+^2\ge2c\operatorname{tr}Q_+-c^2p\).
In an eigenbasis of \(A_1\), dropping off-diagonal squares and
minimizing \((t-u)^2+2cu\) over \(u\ge0\) gives \(\phi_c(t)\).
The nonzero eigenvalues of \(A_1\) agree with those of the Gram
matrix at \(y_i=bLz_i/(2\pi)\), of diameter at most \(b|I|M\).

For \(c=2\) select the \(s\) simple real points in the central interval. Each other real
point in the central interval or conjugate pair contributes at least two zeros with multiplicity and at most one positive eigenvalue. For a conjugate pair the form vanishes
on the orthogonal complement of one of the two vectors, which proves
the index assertion. Thus \(p\le(N_I-s)/2+N_{\rm out}\) where
\(N_{\rm out}\le2\xi|I|M+o(M)\) counts the end strips. Put
\[
 E_c=c^2p+\sum_i(2cm_i-m_i^2-x).
\]
For \(c=2\) this gives \(E_2\le 2N_I+(1-x)N_{0,I}+4N_{\rm out}\).

For \(c=67/20\) select all real points of multiplicity one or
two in the central interval. Their summands equal
\(3.7m_i+2-x\). For each remaining real point or nonreal pair
we use, respectively,
\[
 c^2\le 3(3.7)+2-x,\qquad c^2\le 2(3.7)+2(2-x).
\]
The second estimate counts two distinct locations. Hence
\(E_c\le 3.7N_I+(2-x)N_{d,I}+c^2N_{\rm out}\).

Now use \eqref{ax28:clipped}, divide by \(|I|M\), average and let
\(T\) tend to infinity before \(\xi\downarrow0\). The integral ratios
\(\int H/|I|\) and \(\int H^2/|I|\) tend to one. The resulting lower
bounds for the tilted means of the two local ratios are
\begin{equation}
 \frac{2-C_b(f)-bq_f}{1-x},\qquad
 \frac{3-C_b(f)-bq_f}{2-x}.
\end{equation}

Apply Lemma~\ref{lem:weights} to each local proportion with
the adjoint value \(D_F\) and the nonnegative polynomial \(P\).

The approximants of \cite[Lemmas 3.4--3.5, Proposition A.26.1 and Section A.27.3]{B}
make these errors tend to zero after the height limit, with positive
limiting denominator. Only bounded ratios are transferred.

Exhaust
the sharp sets by smooth interior cells, using the natural mass
estimates for the omitted collars. In degree three remove intervals of
size \(O(\Delta)\) about both signs of each shift in each enlarged cell
of diameter \(O(\Delta)\). At fixed mesh the uniform interval counts
convert local ratios with factor \(|I|/2+o(1)\) to contributions to
the full numerator. The omitted height fraction is \(O(\Delta)+o(1)\),
and the denominator remains the full count. Let the mesh go to zero,
using the null spectral boundary. Use half-open height intervals in
the summation since the count in any endpoint band of length one is
\(O(\log T)\) at fixed mesh. This is the sharp summation of \cite[Lemma 3.9]{B}.

For the conductor restriction use \(u=t_F/T\), \(u=(k-1)/T\), or
\(iu=\mu_F/T\), respectively. Multiplication of the scaled factors
shows that \(\mathfrak C_F/T^\ell\) equals \(u^2\), \(u^2/4\), or
\(|u_1u_2u_3|\), respectively, up to \(O(1/T)\) uniformly. For the
holomorphic family, \(k/T-u=1/T\). The limiting positive level sets are null for the
absolutely continuous spectral measures. Indeed in degree three
fixing \(u_1\ne0\) gives finitely many solutions in \(u_2\) since
\(u_3=-u_1-u_2\). Bracket the numerator from below at level
\(c-\delta\) and the denominator from above at \(c+\delta\). After
the height limit the masses coalesce to the same positive number
as \(\delta\downarrow0\). This proves the restriction without a loss.
Finally take \(b\uparrow B_\ell\) in the constants by
continuity of \eqref{ax28:energy}. The enclosures below prove
\eqref{ax28j:smallres}.
\end{proof}

\proofstep{Numerical evaluation}
Set \(c_0=1\), \(c_{\pm j}=a_j/2\) and
\(h_j=\sum_{|k|\le10,\,k\ne-j}2(-1)^{j+k+1}c_j c_k/(j+k)\).
Integrating the paired exponentials over the overlap of the intervals
gives, for \(0\le t\le1\),
\[
 R(t)=\int f(v)f(v+t)\,dv
 =(1-t)\left(1+\tfrac12\sum_j a_j^2\cos(2\pi jt)\right)
 +\pi^{-1}\sum_j h_j\sin(2\pi jt),
\]
where the two sums run from \(1\) to \(10\). The terms with opposite
indices contribute the length \(1-t\). For the others the endpoint
difference is \((-1)^{j+k}(e^{-2\pi ijt}-e^{2\pi ikt})/(2\pi i(j+k))\).
At \(B\ge1\) add \(1+2\int_0^{1/B}(Bt-1)R(t)\,dt\) to \(R(0)/B\).
For \(k=2\pi j\) the integrals of \((Bt-1)(1-t)\cos(kt)\) and
\((Bt-1)\sin(kt)\) are respectively
\(((B-1)\cos(k/B)-B-1)/k^2+2B\sin(k/B)/k^3\) and
\(-1/k+B\sin(k/B)/k^2\), by integration by parts.

\proofstep{Verification for all spacings}
The majorant comparison on the grid of mesh \(0.001\) has gap
above \(0.0001\). The absolute second derivative of the difference
is bounded by \(16(0.675)\pi^2\theta^2+4\pi^2\sum j^2|a_j|<700\),
using the integral formula for the sinc function.
Thus the interpolation loss is at most \(700/(8\cdot10^6)\).
For \(K^2\) use \(8\pi^2\int v^2 f(v)\,dv<8\) by writing
it as the transform of the difference of two independent
variables with density \(f\).
Take \(H_0=4000\), \(V_0=10^{12}\),
\(E=62500\) and use \(112\)-bit balls to form integer lower bounds
\(F_i\) for \(V_0|\widehat f(i/H_0)|^2\). The second derivative
of \(|\widehat f|^2\) has absolute value less than eight by the same
second moment calculation. On \([0,0.9]\) the least grid bounds
after subtracting \(E\) exceed \(V_0/40\). Start with the closed cube
of indices \([3600,3600+131072]^4\). If a gap exceeds the upper endpoint, its linear term alone is at least \(x\). Use the minimum over each inclusive grid range less
\(E\) and the minimum of the linear terms. Subdivide unresolved boxes into
sixteen congruent subcubes, using also the following affine bound.

For a box of side \(s\le64\) in grid units, a sum of \(\ell\) gaps has
index range \([i,i+L]\), \(L=\ell s\). Set
\[
 c=\left\lfloor\frac{F_{i+L}-F_i}{L}\right\rfloor,\qquad
 d=\min_{0\le j\le L,\ j\in\mathbb Z}(F_{i+j}-cj)-E.
\]
Then \(d+cz\) is a lower bound for the scaled squared transform
at \((i+z)/H_0\) throughout \(0\le z\le L\), by interpolation on
each unit subinterval. Sum these affine functions with the exact
linear terms before minimizing. The minimum occurs at the upper endpoint for a negative slope and at the lower endpoint otherwise.
The total scale is \(1000V_0\). Since \(-1\le F_i\le V_0\),
\(|c|L\le V_0+1+L\), the pair weights sum to eight and the
largest linear coefficient is below \(0.004\), all integer operations fit
within signed \(64\)-bit range.

\proofstep{Numerical bounds for the four densities}
With the parameters of Table~\ref{tab:five}, the interval computation
in \path{degrees23.py} gives the lower bounds in Table~\ref{tab:cubes} for
the difference between the two sides of \eqref{ax28:boxes},
multiplied by \(1000V_0\). We use 112-bit Arb arithmetic and
integer bounds on each cube.

\begin{papertable}{Interval verification of \eqref{ax28:boxes}}\label{tab:cubes}
\begin{tabular}{crrr}
\hline
Case&Cubes&Final cubes&Minimum excess\\\hline
\(2S\)&532193&498931&4910341\\
\(2D\)&474641&444976&12226385\\
\(3S\)&343937&322441&11932168\\
\(3D\)&358273&335881&22809140\\\hline
\end{tabular}
\end{papertable}
The inequalities hold on every final cube.
The Arb lower endpoints of the fractions for the selected
numerators exceed the four displayed thresholds.

\section{A convolution constraint in degree four}
\label{ax28b:fourlaw}

\sectionopening{In this section, we bound the two proportions of
Section~\ref{sec:families} for \(n=4\). The restriction of
\(\mathsf m\) to \([1,2]\) determines \(Z\). Its positivity on
\([2,4)\) imposes a convolution inequality on this restriction.
We prove it in Lemma~\ref{ax28c:eliminate} and combine
the interpolation of Section~\ref{ax28e:ratio} with
Lemma~\ref{ax28f:cos} to prove Theorem~\ref{thm:four}. We use the family and
normalizations of \cite[Theorem 1.1]{C}.}

We use the pair bound \cite[(9.6)]{C} with the fixed local
and prime weights of \cite[Section 7.3]{C}. The Gram and
inertia inequalities \cite[(10.2) and (10.5)]{C} give the
proportion estimates of \cite[(11.2)]{C}. For the passage
to sharp natural counts we use \cite[Section 12.3]{C}.

For any regular smooth spectral cutoff, every subsequence
admits a further subsequence with the limiting law of
\cite[Sections 13.2 and 13.6, (13.5)--(13.7) and
(13.17)--(13.18)]{C}. Write \(\mathbb E=\mathbb E_*\) for the tilted
probability, \(\nu(dt)=dt/t\) on \([1,2]\), \(I(f)=\int f\,d\nu\),
\(m_4=1-\log2\), \(c_S=0.7112542491\) and \(c_D=0.8576228024\).
There are a positive random measure \(\mu_4\) on \([1,2]\) and random
variables \(U_i\) for \(i=S,D\) such that
\begin{equation}\label{ax28b:law}
\begin{gathered}
 \mathbb E \mu_4=\nu,\quad \int t\,d\mu_4\le3,\quad
 0\le U_i\le1,\quad\mathbb E U_i\ge c_i,\\
 d_*=m_4+\int d\mu_4,\qquad
 \text{corresponding natural limit}=\mathbb E(d_*U_i).
\end{gathered}
\end{equation}
With \(\eta_4=\mu_4-\nu\), the additional identity, for \(\Rea s>0\), is
\begin{equation}\label{ax28b:log}
 Z(s)=1+\int_1^2 e^{-st}\,d\eta_4(t)=
 \exp\left(\int_{[1,\infty)} e^{-st}
          (\mathsf m(dt)-dt/t)\right),\qquad \mathsf m\ge0 .
\end{equation}
To see the identity, take \(\alpha=3\) and \(\mathcal L=2\)
in \cite[(13.5)--(13.7)]{C}. In the positive expansion
\(\Phi=\rho_D*\sum_{j\ge0}\mathsf m^{*j}/j!\), \(\rho_D\) denotes
the Dickman function, extended by zero on the negative axis.
The limit is constant \(d_*\) beyond two. Keeping \(j=0,1\) and
letting the argument decrease to two gives
\[
 d_*\ge 1-\log2+\mathsf m([1,2])
       \ge 1-\log2+\mu_4([1,2]).
\]
Indeed \(\mathsf m\) dominates the first prime powers on \((1,2)\),
and the Dickman factor tends to one on \([1,2]\).
Both extremes have expectation one. Hence almost surely
\(\mathsf m|_{[1,2]}=\mu_4\), with no mass at either endpoint.
No second convolution contributes below two. Since
\(\rho_D(x)=1-\log x\) for \(1\le x\le2\), right continuity gives
\[
 \Phi(x)=1+\int_{[1,2]}\ind_{t\le x}\,d\eta_4(t)\quad(x>0).
\]
Multiplication by \(se^{-sx}\) and integration over \(x>0\)
give the left side of \eqref{ax28b:log} by Fubini. The transform
identity in \cite[(13.7)]{C} gives its right side, absolutely
convergent for \(\Rea s\ge\delta>0\) by \cite[(13.4)]{C}.
The first moment bound in \eqref{ax28b:law} is \cite[(13.18)]{C}.

\begin{lemma}[Quadratic restriction]\label{ax28b:early}
Almost surely \(\eta_4*\eta_4\le 2\,dt/t\) on \([2,3)\).
\end{lemma}
\begin{proof}
Choose \(\sigma\) so large that \(\int e^{-\sigma t}\,d|\eta_4|<1\).
In the algebra of measures with this exponentially weighted total
variation norm the logarithmic expansion is absolutely convergent.
Its Laplace transform agrees with the exponent in \eqref{ax28b:log}
since both logarithms tend to zero on the positive real ray.

Uniqueness follows by taking the Fourier transform after exponential
weighting. Thus the exponent measure equals
\(\eta_4-\eta_4*\eta_4/2+\eta_4^{*3}/3-\cdots\).

On \((2,3)\) only the quadratic term survives, so
\begin{equation}\label{ax28b:conv}
             \eta_4*\eta_4\le 2\,dt/t\qquad(2<t<3).
\end{equation}
There is no atom of \(\eta_4*\eta_4\) at \(2\). 
\end{proof}

\begin{lemma}\label{ax28b:frequency}
Let \(A\) be real bounded with \(\int A\,d\mu_4\le1\). Fix \(y,u>0\), and put
\[
\begin{gathered}
 p=-\cos(yt),\qquad v=(t-1)p,\qquad h=(1+u-t)\sin(yt),\\
 G_0=1-I(v),\quad H=I(h),\quad K=1+I(p)+H^2/(4uG_0).
\end{gathered}
\]
If \(G_0,K>0\) and \(v+G_0 A\) has a strictly positive lower bound, then
\begin{equation}\label{ax28b:W}
 W(y,u,A)=\frac1K\left[p-\frac1{4u}
 \left(\frac{(h-HA)^2}{v+G_0 A}-\frac{H^2A}{G_0}\right)\right],
 \qquad \int W(y,u,A)\,d\mu_4\le1.
\end{equation}
\end{lemma}
\begin{proof}
As in \cite[Section 13]{C}, for \(\Rea s>0\) the analytic
function \(e^{-2w}Z(\bar s-w)/Z(s+w)\) is bounded in \(\Rea w>0\)
by the support restriction and \eqref{ax28b:log}. It has boundary
modulus one. The maximum principle and the inward derivative of its
log modulus at \(w=0\) give \(\Rea(Z'/Z)(s)\ge-1\). Multiply by
\(|Z|^2\) before letting \(s\to iy\) to get
\(\Rea((Z+Z')\overline Z)(iy)\ge0\).
Write \(S=\int\sin(yt)\,d\eta_4\), \(R=\int h\,d\mu_4-H\),
\(G=G_0+\int v\,d\mu_4\) and \(e=1-\int A\,d\mu_4\ge0\).
Then \(Z(iy)=1+I(p)-\int p\,d\mu_4-iS\) and
\((Z+Z')(iy)=G+i(uS-R)\). Use the two decompositions
\[
 R=\int(h-HA)\,d\mu_4-He,\qquad
 G=\int(v+G_0 A)\,d\mu_4+G_0e>0.
\]
Completing the square in \(S\) and applying Cauchy's inequality with
the extra mass \(e\) gives
\[
 \int p\,d\mu_4-1-I(p)\le\frac{SR-uS^2}{G}
 \le \frac{R^2}{4uG}
 \le\frac1{4u}\left(\int\frac{(h-HA)^2}{v+G_0A}\,d\mu_4+
                         \frac{H^2 e}{G_0}\right).
\]
Substitute \(e\) and rearrange. This argument permits signed \(A\).
\end{proof}

Put \(T_0(t)=t/3\), so \(\int T_0\,d\mu_4\le1\). For the energy
calculation take \(B_4=17/16\). By \cite[(2.2), (9.6) and (10.4)]{C} the
distinct density yields the limiting energy upper bound
\begin{equation}\label{ax28:C4}
 C_4=\frac{1+\sum a_j^2/2}{B_4}
 +B_4\left(\frac13+\frac1{\pi^2}\sum_{j=1}^6
             \frac{(-1)^j a_j-a_j^2/4}{j^2}\right)+\frac{0.431}{256},
\end{equation}
where here \(10^6(a_j)=(193305,-23105,29166,13952,-21009,41052)\).

\subsection{Eliminating the signed cubic for the fourth degree}
\label{ax28c:cubic}
\sectionopening{In this subsection, we deduce a quadratic inequality for \(\mu_4\)
from the positivity of \(\mathsf m\) in \eqref{ax28b:log}.
It supplies the test functions of Section~\ref{ax28f:osc}.}

We use the identities and notation of \eqref{ax28b:law} and
\eqref{ax28b:log}. Let \(\lambda(dt)=dt/t\) on \([2,3]\) and
\(\lambda_4(dt)=dt/t\) on \([2,4]\). Write powers of measures for
convolution powers in this subsection.
\begin{lemma}[Convolution inequality]\label{ax28c:eliminate}
On \([2,4)\) we have the following comparison of measures.
\begin{equation}\label{ax28c:measure}
 \mu_4^2+\tfrac23 \mu_4^2*\nu\ \le\
 2\lambda_4+2\mu_4*\nu-\nu^2+
 \tfrac43 \mu_4*(\lambda+\nu^2)-\tfrac23\nu^3 .
\end{equation}
\end{lemma}
\begin{proof}
There are no atoms of \(\mu_4\) at the endpoints almost surely.
On \([2,4)\) the logarithmic series in Lemma~\ref{ax28b:early}
therefore gives \(\eta_4^2\le2\lambda_4+\tfrac23\eta_4^3\). The first
power has no contribution there and the fourth cannot yet enter.
Only the restriction to \([2,3)\) of \(\eta_4^2\) contributes to
\(\eta_4^2*\mu_4\) below four. Convolving \eqref{ax28b:conv} with the
positive measure \(\mu_4\) gives \(\eta_4^2*\mu_4\le2\lambda*\mu_4\) there. Hence
\[
 \eta_4^3=\eta_4^2*\mu_4-(\mu_4^2-2\mu_4*\nu+\nu^2)*\nu
 \le 2\lambda*\mu_4-\mu_4^2*\nu+2\mu_4*\nu^2-\nu^3 .
\]
Expansion of \(\eta_4^2\) now gives \eqref{ax28c:measure}.
Convolving an inequality with the signed \(\eta_4\) would be unjustified.
\end{proof}

\begin{lemma}\label{ax28d:invert}
For \(2<a\le4\), \(p,k>0\), put \(g(x)=(a-x)_+^p\) and
\(J_\sigma g(x)=\int g(x+t)\,d\sigma(t)\). Use \(\nu,\lambda,\lambda_4\)
from Section~\ref{ax28c:cubic}, \(L_1=J_\nu g\), \(L_2=J_\lambda g\).
Define
\begin{align}
 C'&=2\int g\,d\lambda_4-I(L_1)-\tfrac43 I(L_2),\notag\\
 J(a,p,k)(t)&=\frac{2k\sqrt{g(2t)}-2L_1(t)-4L_2(t)/3}{C'+k^2}.
 \label{ax28d:J}
\end{align}
If \(C'+k^2>0\), then \(\int J(a,p,k)\,d\mu_4\le1\) almost surely.
\end{lemma}
\begin{proof}
Before expanding the left side, \eqref{ax28c:measure} reads
\[
 \eta_4^2+\tfrac23\eta_4^2*\nu\le2\lambda_4+\tfrac43\lambda*\mu_4
 \qquad(2\le t<4).
\]
Test against \(g-\tfrac23 J_\nu g\ge(1-\tfrac23\log2)g\ge0\).
On this interval \(J_\nu^2g=0\), and on \([3,\infty)\) also
\(J_\nu g=0\). The left pairing is exactly \(\int g\,d\eta_4^2\).
The second part of the test against \(2\lambda_4\) contributes
\(-\tfrac43 I(L_2)\). Hence
\[
 \int g\,d\mu_4^2\le C'+\int (2L_1+\tfrac43L_2)\,d\mu_4.
\]
There is no endpoint correction at four since \(g(4)=0\).
Since \((a-x-t)_+\ge\sqrt{(a-2x)_+(a-2t)_+}\), we have
\[
 \int g\,d\mu_4^2\ge\left(\int\sqrt{g(2t)}\,d\mu_4(t)\right)^2
 \ge 2k\int\sqrt{g(2t)}\,d\mu_4(t)-k^2 .
\]
Combining these bounds gives the assertion.
\end{proof}

\begin{lemma}\label{ax28d:energy}
Put \(B_4=17/16\), \(a_0=3.015083-0.037314B_4\), \(b_0=1.960733\),
\(V=1-U_D\) and use \(C_4\) of \eqref{ax28:C4}. Then
\begin{equation}\label{ax28d:F}
 \mathbb E F(V)\le C_4,\qquad
 F(v)=\max\{a_0-b_0+b_0v,1+2v,6v-1\}.
\end{equation}
\end{lemma}
\begin{proof}
Fix the local weight of \cite{C} and the density \(f_D\) at strict
bandwidth \(b'<B_4\) approaching \(B_4\). Use one and the same operator
\(\mathcal A\) of \cite[Section 10]{C} for the three inequalities.
Write \(N=N(T,F_0)\) and \(D=N_{\rm d}(T,F_0)\) for a form \(F_0\).
In the notation of \cite{C}, let \(\xi\) be the height trim. The distinct-zero
argument of \cite[Section 11.2]{C} before averaging gives
\[
 \operatorname{tr}\mathcal A^2\ge
 \tfrac{67}{10}\operatorname{tr}\mathcal A-3.684917N
 -1.960733D-12\alpha_D b'\mathcal M-O(\xi\mathcal M+T),
 \qquad 6\alpha_D=0.037314 .
\]
Here \(\alpha_D\) denotes the Gram estimate parameter, unrelated
to the exponent of the prime range. For \(k=2,3\) use the inertia inequality \cite[(10.2)]{C}
with \(c=k\) and select every central real point of multiplicity
\(m'<k\) in the rotated zero coordinate. The Gram matrix has
diagonal \(m'\) on these points. Convexity of
\(\phi_k(z)=z^2-(z-k)_+^2\) and spectral decomposition give
\(\operatorname{tr}\phi_k(G)\ge\sum (m')^2\).
For a selected point we have
\[
 2km'-(m')^2\le m'+k(k-1),
 \qquad (m'-k)(m'-k+1)\ge0.
\]
For any remaining real point, \(m'\ge k\) gives
\(k^2\le m'+k(k-1)\). A nonreal conjugate pair contributes
at most one positive eigenvalue and satisfies
\(k^2\le2(m'+k(k-1))\).

The end intervals contain \(O(\xi\mathcal M+T)\)
occurrences. Thus
\[
 \operatorname{tr}\mathcal A^2
 \ge 2k\operatorname{tr}\mathcal A-N-k(k-1)D-O(\xi\mathcal M+T).
\]
Divide all three estimates by \(2\mathcal M\), use the uniform
count and trace estimates \(N/(2\mathcal M)=1+o(1)\) and
\(\operatorname{tr}\mathcal A/(2\mathcal M)=1+O(\xi)+o(1)\).
Take their maximum for each form before averaging. The energy
upper bound of \cite[(9.6)]{C} tends to \(C_4\) upon first taking the height
limit, then removing the trim and sending \(b'\) up to \(B_4\).
The maximum is bounded and continuous in \(D/N\) on \([0,1]\).
Fixed local products and their limit in \(L^1\) therefore give
\eqref{ax28d:F} under the tilted law by the local approximation in \cite[Section 13]{C}.
This step would not follow by taking a maximum of three means.
\end{proof}

\subsection{Interpolation in a quotient of Fourier integrals}
\label{ax28e:ratio}
\sectionopening{In this subsection, we refine Lemma~\ref{ax28b:frequency} by retaining the quotient \(S/G\) in the completion of the square. We interpolate the coefficients as functions of this quotient.
We use the measure \(\mu_4\) of \eqref{ax28b:law}.}

\begin{lemma}\label{ax28e:lp}
Let \(y>0\), \(s(t)=\sin(yt)\), \(p(t)=-\cos(yt)\),
\(v(t)=(t-1)p(t)\) and \(z(t)=(t-1)s(t)\) on \([1,2]\).
Let \(p\ge0\) on \([1,2]\) and \(G_0=1-I(v)>0\). Put
\[
 P=1+I(p),\quad H=I(z),\quad S_0=I(s),\qquad
 r=\frac{\int s\,d\mu_4-S_0}{G_0+\int v\,d\mu_4}.
\]
An array \(A=(a,h,(c_j)_j)\) with \(a,c_j\ge0\), \(h\) real,
and functions \(R_j\) satisfying \(\int R_j\,d\mu_4\le1\) defines
\begin{align*}
 Q(A,x)&=a(p+xz)+h(s-xv)+\sum_j c_j R_j,\\
 C(A,x)&=a(P+xH)+h(S_0+xG_0)+\sum_j c_j .
\end{align*}
Choose nodes \(x_1<\cdots<x_l\) and arrays \(A_i\) for \(1\le i\le l\).
Use two additional arrays \(A_0,A_{l+1}\) with \(a=0\) and
\(h_0\ge0\ge h_{l+1}\). Let \(\mathcal P\) consist of the pairs
\((Q,C)\) evaluated at \((A_i,x_i)\), the two end pairs evaluated at
\((A_0,x_1),(A_{l+1},x_l)\), and the averages
\[
 \tfrac12\left((Q,C)(A_i,x_{i+1})+(Q,C)(A_{i+1},x_i)\right)
 \qquad(1\le i<l).
\]
Put \(B_{\rm env}=\max(0,\max_{\mathcal P} C)\) and
\(\mathcal E(t)=\max(0,\max_{\mathcal P}(1-Q(t)))\). Then
\begin{equation}\label{ax28e:point}
 \int d\mu_4\le B_{\rm env}+\int \mathcal E\,d\mu_4 .
\end{equation}
\end{lemma}
\begin{proof}
At \(iy\) write \(Z=P-\int p\,d\mu_4-i(\int s\,d\mu_4-S_0)\) and
\(Z+Z'=G_0+\int v\,d\mu_4+i(\int z\,d\mu_4-H)\). As in
Lemma~\ref{ax28b:frequency} the real part of their Hermitian
product is nonnegative. Division by the strictly positive real
part of \(Z+Z'\) gives
\[
 \int(p+rz)\,d\mu_4\le P+rH,\qquad
 \int(s-rv)\,d\mu_4=S_0+rG_0.
\]
Thus \(\int Q(A,r)\,d\mu_4\le C(A,r)\). For \(r\le x_1\) use the first
end pair since \(\int(s-x_1 v)\,d\mu_4-S_0-x_1 G_0\le0\).

For \(r\ge x_l\) use the other end pair and the reversed sign.

In an interior interval write \(r=(1-u)x_i+ux_{i+1}\),
\(0\le u\le1\), and use \(A=(1-u)A_i+uA_{i+1}\).
The pair \((Q,C)(A,r)\) is the convex combination of the two
endpoint pairs and the intervening average with weights
\((1-u)^2,u^2,2u(1-u)\). Individual intervening averages need
not satisfy any integral inequality. For the interpolated coefficients, \(Q(A,r)\ge 1-\mathcal E\) and \(C(A,r)\le B_{\rm env}\). Integration proves the lemma.
\end{proof}

\begin{proposition}\label{ax28e:transfer}
Put \(D_0=m_4+B_{\rm env}\), \(a_S=0.2887457509\) and \(a_D=0.1423771976\).
If \(1.5\le B_{\rm env}\le3\) then
\begin{align}
 \kappa_4&\ge 1-a_SD_0-I(\mathcal E),\label{ax28e:S}\\
 \kappa_4^{\rm d}&\ge 1-a_DD_0-\tfrac12 I(\mathcal E).
 \label{ax28e:D}
\end{align}
These hold for any valid upper bound \(B_{\rm env}\) in \eqref{ax28e:point}
and any nonnegative envelope \(\mathcal E\) there.
\end{proposition}
\begin{proof}
For the first statement use \eqref{ax28e:point} against \(1-U_S\),
then \eqref{ax28b:law}. For the second apply it to the fraction
\(\min(V,1/2)\) of \(d_*\), using \(d_*\le m_4+3\) for the rest. Thus
\[
 Vd_*\le D_0 V+\tfrac12\int \mathcal E\,d\mu_4+(3-B_{\rm env})(V-1/2)_+.
\]
With \(a_0,b_0\) as in Lemma~\ref{ax28d:energy}, one has
\(F(V)\ge a_0-b_0+b_0 V+4(V-1/2)_+\) by \eqref{ax28d:F}.
Below \(1/2\) use the first affine function. At \(1/2\) the third
exceeds the first by \(2-a_0+b_0/2>0\), and \(6>b_0+4\).
Since \(4D_0/b_0>3-B_{\rm env}\), the expectation of the two terms other
than the integral is at most
\(D_0(C_4-a_0+b_0)/b_0\le D_0 a_D\), by \eqref{ax28:C4}
and the harmonic constant of \cite[Section 13.6]{C}. Finish as in
Section~\ref{ax28b:fourlaw}.
\end{proof}

\subsection{Trigonometric tests for the cubic comparison}
\label{ax28f:osc}
\sectionopening{In this subsection, we apply the inequality of Section~\ref{ax28c:cubic} to trigonometric functions on the support of the convolution square.}

As in Lemma~\ref{ax28e:lp}, let \(y\)
be the frequency defining \(r\), and write \(s,p,v,G_0\) for its
functions and constant. For any real \(w\) write \(s_w(t)=\sin(wt)\),
\(p_w(t)=-\cos(wt)\). Put \(\eta_4=\mu_4-\nu\). We fix one realization of the limiting measure throughout.

\begin{lemma}\label{ax28f:cos}
For \(d>0\), \(d^2+e^2\le1\) and \(k,h\) real, put
\begin{align*}
 f(u)&=(1+d\cos(wu)+e\sin(wu))\mathbf1_{[2,4)}(u),\\
 R_w(t)&=2k+2dhp_w(t)-2ehs_w(t)-\tfrac43 J_\lambda f(t),\\
 C&=2\int f\,d\lambda_4+k^2+dh^2+I(R_w),\qquad D=d+e^2/d.
\end{align*}
If \(f-\tfrac23 J_\nu f\ge0\) on \([2,3]\), then
\begin{equation}\label{ax28f:base}
 \int R_w\,d\mu_4 \le C+D\left(\int s_w\,d\eta_4\right)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Above three the corrected test is nonnegative by the size
restriction on \((d,e)\). On \([2,4)\) the argument of
Lemma~\ref{ax28d:invert} with this test gives
\[
 \int f\,d\eta_4^2\le 2\int f\,d\lambda_4
                   +\tfrac43\int J_\lambda f\,d\eta_4 .
\]
The terms with \(J_\nu^2f\) vanish, including at the lower
endpoint. There is no mass of \(\eta_4^2\) at four since \(\mu_4\) has no
atom at two. Thus the left side, with \(M=\int d\eta_4\),
\(X=\int p_w\,d\eta_4\), \(Y=\int s_w\,d\eta_4\), is
\[
 M^2+dX^2-2eXY-dY^2=M^2+d(X-eY/d)^2-DY^2.
\]
Use the two tangents at \(k,h\) and rearrange, proving
\eqref{ax28f:base}. This argument uses positivity of the
corrected test throughout the interval. Checking its values
only at the sums of grid midpoints would be insufficient.
\end{proof}

\proofstep{Two frequencies}
We retain the dependence on \(r\) in the quadratic
term of Lemma~\ref{ax28f:cos}. Fix a real number \(q\) and define
\[
 A(t)=t/3,\qquad u(t,x)=s_w(t)-q s(t)+qxv(t),\qquad
 H(x)=-I(s_w-qs)+qxG_0 .
\]
Let
\begin{align}
 Q_x(t)&= R_w(t)-D\left(2H(x)u(t,x)+\frac{u(t,x)^2}{A(t)}\right),
 & C_x&= C+DH(x)^2 . \label{ax28f:pair}
\end{align}
\begin{lemma}[Interpolation at two frequencies]\label{ax28f:chord}
In the array of Lemma~\ref{ax28e:lp} allow additional terms of
the form \(c(Q_x,C_x)\) from \eqref{ax28f:pair}, with \(c\ge0\) and
possibly different \(w,d,e,k,h,q\) in each term. Use these terms
only at interior arrays \(1,\ldots,l\), evaluating the whole array at
the indicated argument \(x\) in each pair, including the reversed
arguments in the cross term. Then \eqref{ax28e:point} still holds.
\end{lemma}
\begin{proof}
By the identity defining \(r\), one has
\(\int s_w\,d\eta_4=H(r)+\int u(t,r)\,d\mu_4(t)\). As
\(\int A\,d\mu_4\le1\), Cauchy's inequality gives
\[
 \left(\int s_w\,d\eta_4\right)^2\le H(r)^2+
 \int(2H(r)u(t,r)+u(t,r)^2/A(t))\,d\mu_4(t).
\]
Hence \(\int Q_r\,d\mu_4\le C_r\).

For fixed coefficients, \(x\mapsto C_x\) is convex and \(x\mapsto Q_x(t)\) is concave for each \(t\).
Indeed the coefficient of \(x^2\) in \(-Q_x\) is
\(Dq^2(2G_0 v+v^2/A)\ge0\), and the coefficient in \(C_x\) is
\(Dq^2G_0^2\ge0\). For \(r=(1-\theta)x_i+\theta x_{i+1}\) take
the mixture with weights \(1-\theta,\theta\) of the two arrays,
both evaluated at \(r\). Bound each component by interpolation
at the endpoints, from below for \(Q_x(t)\) and above for \(C_x\).
This gives exactly the three weights of Lemma~\ref{ax28e:lp}
on the same three pairs. The exterior argument is unchanged.
Thus \(Q(A,r)\ge1-\mathcal E\) pointwise and \(C(A,r)\le B_{\rm env}\), as required.
\end{proof}

\proofstep{Rational coefficients}

For \(y=2.33\), Appendix~\ref{paper:arrays} specifies the
coefficients in Lemmas~\ref{ax28e:lp} and~\ref{ax28f:chord}.
We use the same family \(\mathcal P\) for both proportions.
Its \(21\) nodal pairs, \(20\) averages for consecutive nodes
and two exterior pairs determine \(B_{\rm env}\) and \(\mathcal E\)
in \eqref{ax28e:point}. The interpolation in
Lemma~\ref{ax28f:chord} gives the inequality for every
value of the quotient \(r\).

\subsection{The degree-four bounds}\label{ax28j:four}
\sectionopening{In this subsection, we combine Lemma~\ref{ax28f:chord} with
Proposition~\ref{ax28e:transfer}. The rational coefficients
are given in Appendix~\ref{paper:arrays}.}

\begin{theorem}[Degree four]\label{thm:four}
For the degree-four family in Section~\ref{sec:families} we have
\begin{equation}
 \kappa_4>0.366910,\qquad \kappa_4^{\rm d}>0.687362.
\end{equation}
\end{theorem}
\begin{proof}
Take \(y=2.33\) and use the coefficients of
Appendix~\ref{paper:arrays} as in Section~\ref{ax28f:osc}.

In the notation of Lemma~\ref{ax28e:lp},
the interval calculation gives
\[
 B_{\rm env}\le1.651023421213,\qquad I(\mathcal E)\le0.067761518937,
 \qquad D_0\le1.957876240654 .
\]
Indeed with \(B_{\rm env}\) replaced by its displayed upper bound, the
last inequality follows from
\(\log2>2\sum_{i=0}^{15}3^{-2i-1}/(2i+1)\).
This choice is admissible in Proposition~\ref{ax28e:transfer}. Substitution in \eqref{ax28e:S} and \eqref{ax28e:D} gives
\[
 1-a_SD_0-I(\mathcal E)>0.36691003,\qquad
 1-a_DD_0-\tfrac12 I(\mathcal E)>0.68736230 .
\]
As throughout, the
bounds are uniform in the regular spectral cutoff.
The vanishing relative mass of the wall and boundary
collars \cite[Section 12.3]{C}, with the uniform count
\cite[(9.2)]{C},
permits passage to the sharp natural ratios.

\end{proof}

\proofstep{Verification of the integrals}
We use \path{degree4.py} with \path{paper_chord.json},
6144 subdivisions and 144-bit
Arb arithmetic.

Each integral against \(\nu\) or \(\lambda\)
uses the cell length times a closed interval enclosure
of its density. Power kernels at sums of two cells are
bounded by their range on the sum interval. Ordinary
ball polynomial correlation with the integration weights
encloses the translated integrals. For an oscillatory
kernel with sum of zero-based indices \(j\) the translated
cell is \(3+[j,j+2]/6144\). At \(j=6143\) include zero in
the hull, and set the kernel to zero for larger \(j\)
up to null endpoints. Check the sign of each corrected
test on whole cells, the positive denominators and
\(d>0\), \(d^2+e^2\le1\) for the trigonometric coefficients.
Evaluate the arrays at the nodes and the reversed pairs
in the cross terms of Lemma~\ref{ax28f:chord}, then
integrate the pointwise upper envelope separately on
each cell. These estimates hold on the closed intervals, including
the common endpoints of consecutive intervals.

\part{Natural averages in higher degree}
\section{Rankin--Selberg coefficients in degrees at least five}
\label{ax28g:rank}
\sectionopening{In this section, we express the two proportions of
Section~\ref{sec:families} in terms of the limiting distribution
of the Rankin--Selberg coefficients. The behavior of its Laplace
transform on a half-plane determines the estimates in
Sections~\ref{sec:major} and \ref{sec:energy}.}

We use the trace and sieve estimates of \cite[Sections 3--8]{C},
the energy estimate \cite[(9.8)]{C} before the final majorization,
and the finite Gram, limiting distribution and counting results
of \cite[Sections 10--13]{C}.

The tilted probability is the change of the limiting harmonic
law by the normalized limiting product of the local factors
of the adjoint value. On each further subsequence supplied
by \cite[Section 13]{C} the two natural ratios tend to
\(\mathbb E_*(\mathsf d\mathsf U_i)\) for \(i=S,D\), where
\(0\le\mathsf U_i\le1\) are the limits of the proportions
within forms. In particular,
\[
  Z(z)=1+\int_{[1,L]}e^{-zt}\,d\Phi(t),
  \qquad L=\frac{n(n-1)}{2n-3},
\]
where \(d\Phi\) is a finite real signed measure.
Write \(\alpha=n-3/2\), \(L=n(n-1)/(2n-3)\), \(\rho_D\) for the Dickman
function, and \(\mathbb E_*\) for the limiting tilted probability.
Put
\(H=-Z'/Z\). Recall that for \(\Rea z>0\)
\begin{align}
 \log Z(z)&=\int_1^\infty e^{-zt}(\mathsf m(dt)-dt/t),&
 H(z)&=\int_1^\infty e^{-zt}(t\mathsf m(dt)-dt).
 \label{ax28g:log}
\end{align}
Here the logarithm is normalized at \(+\infty\), \(Z(0)=\mathsf d\),
\(\mathbb E_*\mathsf d=1\), \(\mathsf m\ge0\) and
\(\mathsf m\ge\mathsf b\) on \((1,2)\) with
\(\mathbb E_*\mathsf b(dt)=dt/t\) there. We use the equalities
of \cite[(13.4)--(13.7)]{C} on every further limiting subsequence. The
limiting summatory function is constant beyond \(L\) and need not be constant beyond
two. The identity \(\mathsf d=1-\log2+\int d\mu_4\) and its short
logarithmic expansion in degree four therefore do not follow.
Our replacement for the two degree-four Fourier tests
uses the logarithmic derivative at two heights and integration along horizontal lines. The resulting bound involves the entire measure on \([1,\infty)\).

\begin{proposition}[Dependence on the degree]\label{prop:initial}
Let \(p=2\log(3/2)\) and let
\(z_0\in(1/2,3/5)\) be the unique solution of
\(z/2+\cot(z/\sqrt2)/\sqrt2=2\). Then

\begin{align}
 \liminf_{n\to\infty}\frac{\log\kappa_n^{\rm d}+L/2}{L^{1/3}}
       &\ge-(\pi^2p^2/4)^{1/3},\label{ax28g:asD}\\
 -\log\kappa_n&\le\frac{n}{2(2-z_0)}
     (\log n+2\log\log n)+O(n).\label{ax28g:asS}
\end{align}

\end{proposition}
We prove \eqref{ax28g:asD} in Section~\ref{ax28d:high}
and \eqref{ax28g:asS} in Section~\ref{sec:energy}.

\subsection{A bound for the real part}\label{ax28c:general}
\sectionopening{In this subsection, we use the support of the measure defining
\(Z-1\) to bound its logarithmic derivative. We shall use both
estimates in Lemma~\ref{ax28g:major}.}

\begin{lemma}[Logarithmic derivative]\label{lem:half}
As in the proof of \cite[Lemma 13.2]{C}, let \(H=-Z'/Z\) with \(Z\) as in \eqref{ax28g:log}. Then
\[
 \begin{gathered}
 |q(s)|=\left|\frac{Z'(s)}{LZ(s)+Z'(s)}\right|\le e^{-\Rea s},
 \qquad \Rea H(s)\le L/2 \quad(\Rea s>0),\\
 H(x)\le L/(1+e^x)\quad(x>0).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
For fixed \(\Rea s>0\) put \(F_s(w)=e^{-Lw}Z(\bar s-w)/Z(s+w)\).
The support of the signed measure defining \(Z-1\) and the
absolute convergence of \eqref{ax28g:log} bound \(F_s\) on
\(\Rea w\ge0\). Since \(|F_s(iy)|=1\), the maximum principle gives
\(|F_s|\le1\). Differentiating at zero along the positive real
axis gives
\[
 0\ge\left.\frac{d}{du}\log|F_s(u)|\right|_{u=0}
   =-L+2\Rea H(s).
\]
Consequently \(q=Z'/(LZ+Z')\) satisfies \(|q|\le1\).

The support gap shows \(Z'=O(e^{-\Rea s})\) and
\(Z=1+O(e^{-\Rea s})\) uniformly as \(\Rea s\to\infty\) for the fixed measure. Apply the bounded half-plane maximum principle to
\(e^s q(s)\) on \(\Rea s\ge\delta>0\), then let \(\delta\downarrow0\).
On the real ray this gives
\[
 H(x)\le L/(1+e^x).
\]

\end{proof}

\section{An upper bound from the full positive measure}\label{sec:major}
\sectionopening{In this section, we integrate the bounds in
Lemma~\ref{lem:half} against positive trigonometric polynomials.
The estimate for \(\mathsf d\) gives a lower bound for
\(\kappa_n^{\rm d}\) by Proposition~\ref{prop:transfer}.}

\begin{lemma}[Upper bound for the limiting density]\label{ax28g:major}
Let \(a>0\), \(d\ge0\), \(x=a+d\) and let \(P\) be an even characteristic
function of a probability measure with
\begin{equation}\label{ax28g:constraint}
 tP(t)\ge\exp(-d(t-1))\qquad(t\ge1).
\end{equation}
Then \(\mathsf d\le M=\exp(AL+B)\) almost surely, where
\begin{align}
 A&=\log\frac{2}{1+e^{-x}}+\frac{e^{-x}}{1+e^{-a}},\notag\\
 B&=e^{-x}\int_0^\infty e^{-ar}P(1+r)\,dr-E_1(x),
 &E_1(x)&=\int_x^\infty e^{-v}\frac{dv}{v}.
 \label{ax28g:AB}
\end{align}
\end{lemma}
\begin{proof}
The half-plane bound for \(q=Z'/(LZ+Z')\) in
Lemma~\ref{lem:half} gives \(|q(z)|\le e^{-\Rea z}\).
Since \(H=-Lq/(1-q)\), the maximum of its real part on this
disk is \(L/(1+e^{\Rea z})\). Indeed on a circle of radius
\(r<1\) the expression divided by \(L\) is
\((r^2-r\cos\theta)/(1-2r\cos\theta+r^2)\), decreasing with
\(\cos\theta\). Average \(\Rea H(a+iy)\) in \(y\) against the law
defining \(P\). Absolute convergence of \eqref{ax28g:log}
justifies the interchange and gives
\[
 \int_1^\infty e^{-at}tP(t)\,\mathsf m(dt)
 \le L/(1+e^a)+\int_1^\infty e^{-at}P(t)\,dt.
\]
Multiply by \(e^{-d}\) and use \eqref{ax28g:constraint} and
positivity to bound \(\int e^{-xt}\,\mathsf m(dt)\).

Finally \(\log\mathsf d=\int_0^x H(u)\,du+\log Z(x)\).
Bound the integral by \(L\log(2/(1+e^{-x}))\) and retain the
subtraction of \(E_1(x)\) in \(\log Z(x)\). This proves the lemma.
\end{proof}

\proofstep{Two-frequency specialization}
Take \(P(t)=1-u+u\cos(2\pi t)\) with \(0\le u<1/2\).
The two real parts used are those of \(H(a)\) and \(H(a+2\pi i)\).
In \eqref{ax28g:AB} the integral becomes
\((1-u)/a+ua/(a^2+4\pi^2)\). To compare with the value at the single point \(a\), take \(u=1/10\). For \(t=1+r\) with
\(0\le r\le1/4\) use
\(2\pi^2u r(1+r)\le\pi^2/16<1\) and
\(1-\cos(2\pi r)\le2\pi^2r^2\) to get \(tP(t)\ge1\).
For \(t\ge5/4\) use \(P(t)\ge4/5\). Thus for every \(a>0\)
and \(x\ge a\), \eqref{ax28g:constraint} holds. The coefficient
\(A\) is unchanged and the decrease in \(B\) is exactly
\begin{equation}
 \frac{4\pi^2 e^{-x}}{10a(a^2+4\pi^2)}>0 .
\end{equation}
The second frequency reduces the contribution of \(dt/t\)
while preserving the majorization against \(\mathsf m\).

\begin{proposition}[Distinct zeros with natural weights]\label{prop:transfer}
Suppose \(0<\mathsf U_D\le1\), \(\mathsf d\le M\) almost surely and
\(\mathbb E_*\mathsf d=1\). Let \(0\le m<1\) and suppose
\[
 m\le\rho_D(L),\qquad
 c\le\mathbb E_*\mathsf U_D,\qquad C\ge\mathbb E_*(1/\mathsf U_D).
\]
Then
\begin{equation}\label{ax28g:transfer}
 \kappa_n^{\rm d}\ge mc+\frac{(1-m)^2}
                 {1-m+(M-m)(C-1)} .
\end{equation}
\end{proposition}
\begin{proof}
By \cite[(13.5)]{C} we have \(\mathsf d\ge\rho_D(L)\).
Since \(\mathsf U_D^{-1}-1\ge0\),
\[
 \mathbb E_*\frac{\mathsf d-m}{\mathsf U_D}
 =1-m+\mathbb E_*[(\mathsf d-m)(\mathsf U_D^{-1}-1)]
 \le 1-m+(M-m)(C-1).
\]
Cauchy's inequality applied to \(\mathsf d-m\) proves the assertion.

The right side decreases strictly with \(M\) when \(C>1\).

\end{proof}

\proofstep{Periodic extension}
Let \(r(t)=\min_{j\in\mathbb Z}|t-j|\) and define
\[
 P_d(t)=\frac{\exp(-dr(t))}{1+r(t)}.
\]
This is an even characteristic function. To see this, on
\([0,1/2]\) write \(f(v)=e^{-dv}/(1+v)\), a decreasing convex
function. For \(k\ge1\) and \(u=2\pi k\), integration by parts twice
gives
\[
 u^2\int_0^{1/2} f(v)\cos(uv)\,dv
 =-f'(1/2)(1-(-1)^k)+
       \int_0^{1/2}(1-\cos(uv))f''(v)\,dv\ge0.
\]
These Fourier coefficients are \(O_d(k^{-2})\), so their
two-sided sum is the value one at zero. They are the weights
of a probability on \(2\pi\mathbb Z\). As \(r(t)\le t-1\) for
\(t\ge1\), \eqref{ax28g:constraint} holds. The integral in
\eqref{ax28g:AB} is now
\begin{equation}\label{ax28g:mean}
 \frac1{1-e^{-a}}\int_0^{1/2}
 \frac{e^{-xv}+e^{-a(1-v)-dv}}{1+v}\,dv.
\end{equation}
This follows by summing unit intervals and reflecting their
second halves. For the same \(d\), every even one-periodic
function satisfying \eqref{ax28g:constraint} dominates \(P_d\)
by evaluation at \(1+r(t)\). The periodic choice minimizes this
particular integral within that class.

\subsection{Averaging over the imaginary part}\label{ax28d:high}
\sectionopening{In this subsection, we average Lemma~\ref{lem:half} against
a probability measure on a vertical line. This proves the
distinct-zero estimate of Proposition~\ref{prop:initial}.}

For \(R\ge20\) let \(\epsilon_R=R^{-1/4}\), \(x=10R^{-5/4}\),
\(A_R=(1-\epsilon_R)\pi^2/6+2\epsilon_R\) and \(D_R=1-A_R/R^2\).
In the notation of Section~\ref{ax28c:general}, \(\Rea H(z)\le L/2\)
for \(\Rea z>0\) and
\[
 H(z)=\int_1^\infty e^{-zt}(t\mathsf m(dt)-dt).
\]
Let \(K\) be an integrable nonnegative even characteristic function
of a probability measure. Average the real part at
\(z=\sigma+iy\) against the law in \(y\) with characteristic function
\(K(t/R)\). Fubini applies for each \(\sigma>0\) by exponential
integrability. Let \(\sigma\downarrow0\) by monotone convergence
on each positive term, obtaining
\begin{equation}\label{ax28d:average}
 \int_1^\infty tK(t/R)\,\mathsf m(dt)
 \le L/2+ R\int_0^\infty K(u)\,du .
\end{equation}
Set \(f(u)=(1+\cos(\pi u))\mathbf 1_{[-1,1]}(u)\) and
\[
 K_0(v)=\tfrac13\int_{\mathbb R} f(u+v)f(u)\,du,\qquad
 K(v)=(1-\epsilon_R)K_0(v)+\epsilon_R(1+v^2)^{-2}.
\]
Indeed \(\int f=2\), \(\int f^2=3\) and \(\int |f'|^2=\pi^2\).

By Plancherel the autocorrelation is a characteristic function
after this normalization. The other function is the square of
the characteristic function of the density \(e^{-|y|}/2\).
Their half integrals are \(2/3\) and \(\pi/4\). The squared \(L^2\)
distance to the translate of \(f\) by \(v\) is at most \(\pi^2 v^2\)
by Cauchy's inequality. Thus \(K_0(v)\ge1-\pi^2v^2/6\) and
\(K(v)\ge1-A_Rv^2\).

For \(1\le t\le R/3\) the derivative of \(t(1-A_Rt^2/R^2)\)
is at least \(1/3\), so \(tK(t/R)\ge D_R+(t-1)/3\).

For \(t\ge R/3\) use \(x<1/4\) and
\[
 \frac{e^{-x(t-1)}(1+(t/R)^2)^2}{t}
 \le\frac{100e^x}{R^4}\left(\frac3{ex}\right)^3
 =2.7e^{x-3}\epsilon_R<\epsilon_R/2 .
\]

\begin{proof}[Proof of \eqref{ax28g:asD}]
Use \(K,K_0,A_R,D_R,x\) from Section~\ref{ax28d:high}, so here
\(x=10R^{-5/4}\) and \(D_R=1-A_R/R^2\). Replace the characteristic
function \(K(t/R)\) in \eqref{ax28d:average} by
\(K(t/R)P_\epsilon^*(t)\), where for fixed \(0<\epsilon<1\)
\[
 P_\epsilon^*=(1-\epsilon)P_0+\epsilon,\qquad
 p_\epsilon=(1-\epsilon)p+\epsilon .
\]
This is the characteristic function of a sum of independent
variables, and the periodic factor has mean \(p_\epsilon\).
We verify that for sufficiently large \(R\) the product satisfies
\[
 tK(t/R)P_\epsilon^*(t)\ge D_R e^{-x(t-1)}
 \qquad(t\ge1).
\]
For \(1\le t\le2\), \(tP_\epsilon^*(t)\ge1+\epsilon(t-1)\) and
\(K(t/R)\ge D_R-3A_R(t-1)/R^2\). Their product is at least \(D_R\)
when \(R\) is sufficiently large depending on \(\epsilon\).
For \(2\le t\le R/3\), use \(K(t/R)\ge7/9\) and \(P_\epsilon^*\ge2/3\),
giving at least \(28/27\). Beyond \(R/3\) the tail comparison in
Section~\ref{ax28d:high} gives \(tK(t/R)\ge2e^{-x(t-1)}\).
Also
\[
 \int_0^\infty K(t/R)P_\epsilon^*(t)\,dt
    =\tfrac23 p_\epsilon R+o(R).
\]
The difference upon replacing \(K\) by \(K_0\) is \(O(R^{3/4})\)
by integrability. For \(K_0\) use the bounded primitive of the
zero-mean periodic part and integration by parts, since \(K_0\)
has compact support and bounded variation.

Thus the argument of \eqref{ax28d:average} and the logarithmic
representation give
\[
 \log\mathsf d\le xL/2+\frac{e^{-x}}{D_R}
        (L/2+\tfrac23 p_\epsilon R+o(R)).
\]
Take \(R=(\pi^2 L/(4p_\epsilon))^{1/3}\). Since \(Lx^2=o(R)\),
expansion gives \(L/2+\pi^2 L/(12R^2)+2p_\epsilon R/3+o(R)
=L/2+p_\epsilon R+o(R)\). Apply \eqref{ax28g:transfer} with
\(m=0\) and let \(\epsilon\) decrease to zero after taking the
lower limit. This proves \eqref{ax28g:asD}.
\end{proof}

\section{Energy estimates and simple zeros}\label{sec:energy}
\sectionopening{In this section, we use the pair correlation estimate of
\cite[Section 9]{C} to bound the harmonic means that occur in
Section~\ref{ax28g:rank}. Proposition~\ref{prop:mass}
retains the mean of \(\mathsf U_S\) when passing to natural
weights. We then prove \eqref{ax28g:asS}.}

\begin{lemma}\label{ax28g:energy}
The bounds in Table~\ref{tab:tilted} hold under the tilted law.
\begin{papertable}{Bounds for the three means under the tilted law}\label{tab:tilted}
\(
\begin{array}{c|ccc}
 n&\mathbb E_*\mathsf U_S\ \text{at least}&
 \mathbb E_*\mathsf U_D\ \text{at least}&
 \mathbb E_*(1/\mathsf U_D)\ \text{at most}\\ \hline
 5&0.73737891&0.87087510&1.26553290\\
 \ge6&0.74234772&0.87346621&1.25980440
\end{array}
\)
\end{papertable}
\end{lemma}
\begin{proof}
Use the two cosine densities \(f_i=1+\sum_j a_j\cos(2\pi j t)\)
on \([-1/2,1/2]\) of \cite[Section 10]{C}, extended by zero. The
coefficient vectors in units of \(10^{-6}\) are
\[
\begin{split}
 S:\ & (122290,-45012,16241,1887,2711,3731,-5307,2982,-5153,5358),\\
 D:\ & (193305,-23105,29166,13952,-21009,41052).
\end{split}
\]
Let \(\delta\) approach \(32/255\) in degree five and \(1/7\) for
\(n\ge6\) from below, and write \(b=1+\delta\). Put
\(g(t)=f_i(t/b)/b\), \(W(u)=\int g(v)g(v-u)\,dv\),
\(\mathcal J=[1-\delta/16,b]\), \(J_0=\int_{\mathcal J}W\),
\[
 A_W=\int_{\mathcal J}(u-9\delta/8)W(u)\,du,\qquad
 B_W=\tfrac{99}{128}\delta^2\max_{\mathcal J}W .
\]
Keep the separate terms of the prime estimate in \cite[(9.8)]{C}
through the bound \(2(\sqrt{A_W}+\sqrt{B_W})^2\). After subtracting
\(2\int_{\mathcal J}uW(u)\,du\) the excess is bounded by
\(2(B_W+2\sqrt{A_W B_W}-9\delta J_0/8)\).
For each of the two densities the energy is bounded by
\begin{align}
 C_i={}&\frac{1+\sum a_j^2/2}{b}
 +b\left(\frac13+\frac1{\pi^2}
     \sum_j\frac{(-1)^j a_j-a_j^2/4}{j^2}\right)\notag\\
 &+2(B_W+2\sqrt{A_WB_W}-9\delta J_0/8).
 \label{ax28g:ener}
\end{align}
For the finite Gram inequality we use
\cite[Propositions~3.3 and~5.3]{Kna}, in the form applied
in \cite[Sections 10 and 11]{C}. The two
lower bounds are \((2-0.004389 b-C_S)/0.991278\) and
\((3.015083-0.037314 b-C_D)/1.960733\). The reciprocal upper
bound is \(C_D\). These hold at fixed local weight by the
energy, inertia and rank arguments of \cite[Sections 9--11]{C}.
Every quantity in \eqref{ax28g:ener} is continuous at the
endpoint by rescaling the compact integration interval, including
the maximum. Take the height limit first, remove the height trim,
then let \(\delta\) approach the endpoint. The local product
limit for the bounded proportions and the truncated reciprocal
follow by uniform approximation of fixed local products with
the constant-weight estimate controlling the error. Truncate
\(1/\mathsf U_D\) at \(R\), then apply monotone convergence in \(R\)
and Fatou in the product cutoff as in \cite[Section 13]{C}.

For explicit computation let \(c_0=1\), \(c_j=(-1)^ja_j\),
\(F(v)=\sum_{j\ge0} c_j\cos(2\pi jv)\) and \(h=(b-u)/b\).
Reflection at the two endpoints gives
\(bW(u)=\int_0^h F(v)F(h-v)\,dv\).
For unequal nonnegative frequencies \(A,B\) the corresponding
integral of \(\cos(Av)\cos(B(h-v))\) is
\((A\sin(Ah)-B\sin(Bh))/(A^2-B^2)\) by the product formula.
For \(A=B>0\) it is \((h\cos(Ah)+\sin(Ah)/A)/2\), and for
\(A=B=0\) it is \(h\). This gives the exact trigonometric
evaluation used below and proves the lemma with the indicated
enclosures.
\end{proof}

\proofstep{Verification of the energy bounds}
For each of \(b=287/255,8/7\) partition \(0\le h\le17\delta/(16b)\)
into 16384 equal closed cells. Evaluate the convolution above
by the angle addition recurrence starting with \(\sin(2\pi h)\)
and \(\cos(2\pi h)\) on each whole cell. Use the largest upper
endpoint for the maximum and sum the two integral enclosures
with absolute Jacobian \(b\). No monotonicity of \(W\) is used.
In order the \(C_S\) upper endpoints were below \(1.26411273\) and
\(1.25911104\), and the \(C_D\) upper endpoints were below
\(1.26553290\) and \(1.25980440\). At scale \(10^8\) the floors
for the two proportions were \((73737891,87087510)\) and
\((74234772,87346621)\).

\proofstep{Test functions for primes in a fixed interval}
For \(0<b\le1\) let \(z=b/\sqrt2\) and put
\[
 f_b^*(v)=\frac{z\cos(2zv)}{\sin z}\quad(|v|\le1/2),
 \qquad C^*(b)=b/2+\cot(b/\sqrt2)/\sqrt2,
\]
extending the density by zero. Its mass is one. With
\(T_b f(v)=f(v)/b+b\int|v-w|f(w)\,dw\) on the interval,
the second derivative of \(T_b f_b^*\) vanishes in the interior.
Evenness makes it constant, and evaluation at \(1/2\) gives
\(C^*(b)\). Thus the energy \(\int f_b^* T_b f_b^*\) equals \(C^*(b)\).
For comparison the density and energy in \cite[Sections 9 and 11]{C}
are, on this same unit interval,
\[
 f_b(v)=1+b^2(1/12-v^2),\qquad
 C_b(f_b)=1/b+b/3-b^3/180-b^5/3780.
\]
The cosine gives a strictly smaller energy.
Indeed if \(h\) is their difference and \(H_1\) its primitive
vanishing at both endpoints, the cross term vanishes by zero
mass and the energy difference is
\(\int h^2/b-2b\int H_1^2>0\) by the Dirichlet Poincar\'e
inequality on a unit interval and \(2b^2<\pi^2\).

The coefficient \(5/14\) in \cite[Section 13, proof of Corollary 1.2]{C}
comes from the choice \(t_0=7/5\) in the positive convolution.
There \(j\sim L/t_0\sim5n/14\) and the available bandwidth at
the right endpoint is \(3/5-19/(10n)\) for large \(n\).
Already \(C_{3/5}(f_{3/5})<2\). Thus one can lengthen the
interval. Even the uniform density has energy \(1/b+b/3\) and
crosses two at \(3-\sqrt6\). The main change in the coefficient
comes from moving the endpoint towards the threshold. The cosine
decreases the threshold further, to \(z_0\), by the strict inequality
above (also valid for comparison with the uniform density).

\proofstep{The mixed second moment}
Fix \(n\ge5\), \(\alpha=n-3/2<u<v<2\alpha\), and put
\[
 y=2n-4-v,\qquad X(v)=
 \begin{cases}y&y\ge3,\\1+2y/3&0\le y<3,\\1+y&-1<y<0.\end{cases}
\]
Take \(0<b<b''<X(v)/n<1\). For a fixed admissible local
polynomial \(P\ge0\), \(P_0>0\), use the regular cutoff \(h\)
and the normalized expectation of \cite[Section 7.3]{C} with
\[
 Q_F=P(F)B_F(u,v),\quad B_F(u,v)=
 \sum_{T^u<p\le T^v}\frac{|\lambda_F(p)|^2}{p},\qquad
 \mathbb E_h Q_F\longrightarrow P_0\log(v/u)>0 .
\]
The last limit is \cite[(7.8)]{C}. In particular the extra
weight is within the range of \cite[(7.10)--(7.12)]{C};
\(nb''<u\). Let \(W\) be the autocorrelation of \(f_b^*(\cdot/b)/b\).
It is even, nonnegative, bounded and uniformly continuous by
translation in \(L^2\), and is supported on \([-b,b]\).

Use the explicit formula \cite[(9.7)]{C}, with its height cutoff
\(H_T\) approximating \(H\), and \(\mathcal M=Tn\log T/(2\pi)\).
Measure squared norms by integrating against \(W\), averaging
with \(\mathbb E_{h,Q}\), and dividing by \(\mathcal M\).
By \cite[(9.1)--(9.5)]{C} and Plancherel, the gamma term
contributes \(W(0)\|H\|_2^2+o(1)\). Indeed its main term is
supported at distance \(O(T^{-1+\epsilon})\) from zero, where
\(W=W(0)+o(1)\), and the error estimates need only boundedness
of \(W\). The two prime signs and this main term have disjoint
supports since \(\log 2>0\).

For either sign the factor \(\Theta_{\pm,p^j}\) of \cite[Section 9]{C}
has squared integral \(T\|H_T\|_2^2/(2\pi n\log T)\) and vanishes
unless \(|\pm j\log p-xn\log T|\le4\pi T^{-1+\epsilon}\).
In particular \(p^j\le T^{nb''}\). For \(j\ge2\) there are
\(O(1+pT^{-1+\epsilon})\) possible primes at any \(x\) with
a contributing \(p\). Cauchy's inequality and \cite[(7.12)]{C}
bound the squared norm for this \(j\) by
\[
 \ll\frac1{\log^2T}\sum_{p^j\le T^{nb''}}
       (1+pT^{-1+\epsilon})\frac{\log^2p}{p^j}
 \ll\frac{2^{2-j}}{\log^2T}
       (1+T^{-1+\epsilon}\log^3 T).
\]
The square roots sum to \(o(1)\). The fixed primes of \(P\)
at \(j=1\) have norm \(O(1/\log T)\) by the local bound.

For the other first powers apply \cite[(7.11)]{C} at each \(x\)
with coefficients \((\log p)\Theta_{\pm,p}(x)/\sqrt p\).
The logarithmic interval has length \(O(T^{-1+\epsilon})\);
choose \(\epsilon\) for the strict margins above. Integration
bounds the contribution for one sign by
\[
 \frac{(1+o(1))\|H_T\|_2^2}{(n\log T)^2}
 \sum_{p\le T^{nb''}}\frac{\log^2p}{p}
 \left(W\left(\frac{\log p}{n\log T}\right)+o(1)\right).
\]
The inner error is uniform by continuity. Partial summation
and the prime number theorem give \(\|H\|_2^2\int_0^b xW(x)\,dx+o(1)\).
Thus the coefficient of \(\|H\|_2^2\) in the upper bound is
\(W(0)+\int |x|W(x)\,dx=C^*(b)\).

Apply the inertia and convex trace inequalities of
\cite[Sections 10--11]{C} with \(c=2\). Selecting only central
simple real points gives diagonal one and hence a contribution
at least one per selected point to \(\operatorname{tr}\phi_2(G)\).
The complementary positive rank is at most half the remaining
count up to the discarded end strips. Thus the lower bound
for the second trace is \(2N-N_0+O(\xi\mathcal M+T)\) for trim
\(\xi\). After the height limit let the trim tend to zero, using
the full-height count of \cite[(9.2)]{C}. This gives the lower limit
\(2-C^*(b)\) for the weighted simple proportion.

For continuous nonnegative local weights approximate their square
roots uniformly by character polynomials on the compact local sets
and take absolute squares, as in \cite[Section 11]{C}. The resulting
error in the unnormalized mean is bounded by the uniform error times
\(\mathbb E_h B_F(u,v)=O(1)\), since the proportions lie in \([0,1]\).
First take the limit on the fixed interval with a fixed local product. By \cite[(7.5), (13.6)]{C}, compact masses are uniformly
bounded and the limiting measure has no atom at prescribed interior
endpoints. We may therefore pass to the limiting law and then to
the limiting local product in \(L^1\). Let \(b\uparrow X(v)/n\).
The resulting lower bound on \((u/\alpha,v/\alpha)\) is
\([2-C^*(X(v)/n)]_+\log(v/u)\). Subdivision, continuity and
exhaustion give the measure inequality
\begin{equation}\label{ax28g:mix}
 \mathbb E_*[\mathsf U_S\mathsf b(dt)]\ge
 [2-C^*(X(\alpha t)/n)]_+\,dt/t \quad(1<t<2).
\end{equation}
At zero bandwidth the right hand density is interpreted as zero.

Write \(q(t)\) for the density factor in \eqref{ax28g:mix}.
With \(c=0.73737891\) at five and \(0.74234772\) thereafter we use
\begin{equation}\label{ax28g:simple}
 \kappa_n\ge c\rho_D(L)+\sum_{j=1}^{\lfloor L\rfloor}
 \frac1{j!}\left(\int_1^{\min(2,L/j)}
       \rho_D(L-jt)^{1/j}q(t)\,\frac{dt}{t}\right)^j .
\end{equation}
Indeed the log concavity of \(\rho_D\) in \cite[Section 13]{C}
bounds \(\rho_D(L-\sum t_i)\) below by the product of
\(\rho_D(L-jt_i)^{1/j}\) on this cube. Keep those terms of the
positive convolution expansion at \(L\) by right continuity.
Jensen under the probability tilted by \(\mathsf U_S\) bounds
each resulting weighted \(j\)th power below by the \(j\)th power
of its weighted mean since \(\mathbb E_*\mathsf U_S\le1\).
Use \eqref{ax28g:mix} and Lemma~\ref{ax28g:energy}. This is a
convenient numerical lower bound. In \cite[(13.11)]{C} one can also
keep the denominator \((\mathbb E_*\mathsf U_S)^{j-1}\) in the
individual terms. The new harmonic constant and improved mixed
density apply there as well.

\proofstep{The mean of the simple-zero proportion}
In the preceding argument a mean close to one gives the weakest
denominator in Jensen's inequality. In that case the weighted
measure must itself be close to the full mean measure.
To quantify this, write \(z=\mathbb E_*\mathsf U_S\),
\(v_j=\min(2,L/j)\), \(g_j(t)=\rho_D(L-jt)^{1/j}\) on \([1,v_j]\)
and
\[
 B=2L/3+3/2,\qquad J_j=\int_1^{v_j} g_j(t)q(t)\,\frac{dt}{t}.
\]
For \(1\le s\le v_j\) define
\[
 F_j(s,z)=
 \int_1^s g_j(t)\,\frac{dt}{t}
 +g_j(s)\left(\log(v_j/s)-B(1-z)\right).
\]
\begin{proposition}[Simple critical zeros with natural weights]\label{prop:mass} With the preceding notation and \(0<c\le\mathbb E_*\mathsf U_S\), we have
\begin{equation}\label{ax28g:refined}
 \kappa_n\ge\inf_{c\le z\le1}
 \left\{z\rho_D(L)+\sum_{j=1}^{\lfloor L\rfloor}
 \frac{\max\{J_j,\sup_{1\le s\le v_j}F_j(s,z)\}^j}
 {j!\,z^{j-1}}\right\}.
\end{equation}
\end{proposition}
\begin{proof}
Use the triangular function \(K(t)=[1-|t|/4]_+\),
the normalized autocorrelation of the indicator of \([0,4]\).
By averaging \(\Rea H\le L/2\) as in \eqref{ax28d:average} with the original lower integration limit one, its weighted mass is at
most \(L/2+\int_1^4(1-t/4)\,dt=L/2+9/8\). On \([1,2]\) one has
\(tK(t)\ge3/4\), whence \(\mathsf b((1,2))\le B\) almost surely.
Consequently the nonnegative measure
\(dt/t-\mathbb E_*[\mathsf U_S\mathsf b(dt)]\) on \((1,2)\)
has total mass at most \(B(1-z)\). Integrate
\(\min(g_j(t),g_j(s))\) against the weighted measure on \((1,v_j)\).
Since \(g_j\) increases weakly, the result is at least \(F_j(s,z)\).
The full integral of \(g_j\) is also at least \(J_j\) by
\eqref{ax28g:mix}. Applying Jensen with the actual \(z\) gives
\eqref{ax28g:refined}. For \(z\) sufficiently close to one, \(F_j(s,z)\) can be positive even where \(q(s)=0\).

\end{proof}

\begin{proof}[Proof of \eqref{ax28g:asS}]
The derivative of \(C^*\) is \(-\cot^2(b/\sqrt2)/2\), and
\(C^*(1/2)>2>C^*(3/5)\) by the alternating series for sine
and cosine. Put \(\ell=\log n\), \(r=2-z_0-2/\ell\),
\(s=r-1/\ell\) and \(j=\lfloor L/r\rfloor\). On \((s,r)\) the
available bandwidth is greater than \(z_0+1/\ell\) for large \(n\),
so \eqref{ax28g:mix} has integral \(\gg\ell^{-2}\) there.

Since \(L-js<r+j/\ell\), the elementary bound
\(\rho_D(u)\ge(2u)^{-2u}\) for \(u\ge1\) gives
\(\rho_D(L-js)\ge\exp(-O(n))\). Indeed
\(u\rho_D(u)=\int_{u-1}^u\rho_D(v)\,dv\ge\rho_D(u-1/2)/2\),
and iteration reaches \(u\le1\) in at most \(2u\) steps.
Retain this one cube in \eqref{ax28g:simple}. Its
contribution is at least \(\exp(-O(n))(c_0/\ell^2)^j/j!\)
for some fixed \(c_0>0\). Since \(j=n/(2(2-z_0))+O(n/\ell)\),
this proves \eqref{ax28g:asS}.

\end{proof}
\part{The prime variance and the Kuznetsov formula}
\section{A squarefree diagonal estimate for the variance}
\label{ax28h:quarter}
\sectionopening{In this section, we improve the leading coefficient in the
distinct-zero bound of Section~\ref{ax28g:rank} from \(1/4\) to
\(3/14\). We sum over one end modulus in the Kuznetsov formula
before taking absolute values.}

For \(n\ge9\) the prime exponents lie in compact subintervals
of the range in Theorem~\ref{ax28h:main},

\[
 n-\tfrac32<\frac{\log p}{\log T}<\frac{7n}{6}-\frac52.
\]

\proofstep{Estimates from the trace formula}
We retain the family and counting conventions of
Section~\ref{sec:families}. We use the following results of
Axiom Math.
\begin{itemize}
\item The normalizations and the positive identity are given in
\cite[(3.6)--(3.9) and (4.1)]{C}. For localization and the
restrictions on the moduli we use \cite[(4.2)--(4.5)]{C}.
The estimates for \(w_*\) are in \cite[Sections 4.2--4.3]{C}.
The real integral and the count of local classes use
\cite[Lemma 5.2 and Section 5.3, (5.2)]{C}.
\item For the spectral majorant, prime sums and higher prime
powers we use \cite[Sections 7.1--7.3, (7.5)--(7.12)]{C}.
The reciprocal estimate \cite[(13.8)]{C} follows from
\cite[(11.1) and Section 13.3]{C}. The transfer to natural
weights uses \cite[Section 12.3, Lemma 13.1 and (13.5)--(13.7)]{C}.
The estimate for long prime sums in \cite[Section 8.1]{C}
uses the Dirichlet zero theorem of Section~\ref{sec:notation}.
\end{itemize}
We extend only the diagonal estimate with no prescribed
local factors. The earlier range suffices for the other
indices, as we explain in Section~\ref{sec:transport}.

\begin{theorem}[One end modulus]\label{ax28h:main}
For \(n\ge9\) put
\begin{equation}
 s=n/3-1,\quad W=2(n-2)+s,\quad
 \beta=W/2,\quad L'=\frac{n(n-1)}{2\beta}.
\end{equation}
Then
\begin{align}
 \kappa_n^{\rm d}
 &\ge\left(1+0.262958\exp(L'/2+\sqrt{2L'})\right)^{-1},
 \label{ax28h:finite}\\
 \liminf_{n\to\infty}\frac{\log\kappa_n^{\rm d}}{n}
 &\ge -\frac3{14}.\label{ax28h:rate}
\end{align}
In fact the square-root loss in the logarithm can be
replaced by \(O((L')^{1/3})\).
\end{theorem}

\proofstep{Notation from the trace formula}
Use \(M=N=(m,1,\ldots,1)\) in \cite[(3.8) and (4.1)]{C}, writing \(N\) also for a
trace index when the meaning is clear. All constants below
may depend on \(n\) and the fixed multiplier \(g\). Put
\(e(z)=\exp(2\pi iz)\) and \(e_c(z)=e(z/c)\).
Write \(\ll_*\) for a bound with loss \(T^\epsilon\) for every
\(\epsilon>0\) upon making the localization exponent \(\delta\)
sufficiently small. Thus fixed powers of \(\log T\), divisor
bounds on polynomial ranges and \(T^{O_n(\delta)}\) are absorbed.
The positive localized identity has off-diagonal
\(\mathcal O_m=\mathcal O_{M,M}(\mathcal K_g)\), a sum of
\begin{equation}\label{ax28h:terms}
 \pm I_c(m)\frac{S_w(M,M;c)}{\prod_{i=1}^{n-1}c_i},
 \qquad
 B=\iota(M)c^* w\iota(M)^{-1}w^{-1},
\end{equation}
over the nonidentity cells, signs and moduli.
Here \(c_0=c_n=1\) and
\[
 (c^*)_{jj}=c_{n-j+1}/c_{n-j},\quad
 \iota(M)=\operatorname{diag}(m,\ldots,m,1),\quad
 \mathfrak d(B)=\prod_{i<j}|B_i/B_j|^{1/2}.
\]
The integral \(I_c\) includes the factor \(\mathfrak d(B)^{-1}\)
of \cite[Section 3]{C}. Fix the signs of the diagonal and of
the characters in each sum. We write \(w_{j,w(j)}=1\).
The Weyl element reverses the order of consecutive increasing
blocks. A cut at \(i\) means
\[
 \{w(n-i+1),\ldots,w(n)\}=\{1,\ldots,i\}.
\]

For fixed \(n\ge5\) let \(\mathcal D_n(W)\) denote the
following estimate for some \(\eta>0\) and sufficiently small
localization exponent.
\[
 T^{1-n}\sum_{\substack{m\le T^W\\m\ {\rm squarefree}}}
       \frac{|\mathcal O_m|}{m}\ll T^{-\eta}.
\]
Here the absolute value is taken \emph{after} the modulus sum.
By positivity \(\mathcal D_n(W)\) implies \(\mathcal D_n(W')\)
for \(W'\le W\).

\begin{proposition}\label{ax28h:diag}
For \(n\ge9\) one has \(\mathcal D_n(W)\) whenever \(W\le7n/3-5\).
\end{proposition}

\subsection{Bruhat cells and the real integral}\label{sec:cells}
\sectionopening{In this subsection, we determine the Weyl elements contributing
to Proposition~\ref{ax28h:diag}. We then estimate the variation
of the real integral required in Section~\ref{sec:sieve}.}

Write \(e_j\) for the \(j\)th standard basis vector and
\(r_j(G)=e_j^tG\). For index sets \(I,J\) we denote the
corresponding submatrix by \(G_{I,J}\).

We prove Proposition~\ref{ax28h:diag} at \(W=7n/3-5\).
The real estimates, the absolute local counts and the
large sieve below apply for \(n\ge5\) on polynomial ranges.
The saving at primes of \(P\) in Lemma~\ref{ax28h:local}
requires \(n\ge6\). In degree five we take \(P=1\) here
and treat the single active ray in Section~\ref{ax28j:merged}. For the estimates with two interior cuts
the cut set is exactly \(\{1,2,n-2,n-1\}\), unless otherwise
specified. The restriction \(n\ge9\) enters the summation
in \eqref{ax28h:sum}. The part \(m\le T^{2(n-2)}\) follows from the squarefree
estimate of \cite[Section 5]{C} with extension parameter \(1/2\).
On a dyadic interval \(X\le m<2X\) above this range write
\begin{equation}\label{ax28h:Q}
 Q=X/T^{n-1},\quad H=X/T^{2(n-2)},\quad q=n-3+s.
\end{equation}
Thus \(1\ll H\ll T^s\) and \(Q\ll T^q\). We can truncate the last
interval. By \cite[(4.5)]{C},
\(c_i\ll_* X/T^{i(n-i)}\) at cuts. Since \(W<3(n-3)\),
only \(1,2,n-2,n-1\) can occur.
Both end cuts must occur. Indeed if the bottom block has
size \(t>1\), for \(p\mid m\) the compatibility recurrence gives
\(r_i=ir_1-(i-1)\) for \(1\le i\le t\), where \(r_i=v_p(c_i)\).
This follows since the matching indices on the other side
avoid the entry \(m\) inside the block. Thus \(r_2\ge0\) gives
\(r_1\ge1\) and \(m\mid c_t\) by squarefreeness, contrary to
the cut bound. Inversion gives the other end. The cell \(w_*\) with only the two end cuts contributes
\(\ll_* T^{1-n}\) after normalization and summation with weight
\(1/m\). We detail the uniformity in \(W\), as in the last
paragraph of \cite[Section 5.1]{C}. The minor bound of
\cite[(4.5)]{C} and its noncut variant put all moduli below
\(T^A\) for some fixed \(A=A(n,W)\). In the real calculation of
\cite[Section 4.2]{C} the targets \(R_j\) for the volumes
\(F_j=R_je^{\xi_j}\) have \(|\log R_j|\ll_{n,W}\log T\).
Each possible singularity after integration in the ray variables
is bounded by a constant times
\[
 1+\log T+\log^+(1/|c+\xi_{j+1}-\xi_j|).
\]
For any translate \(c\) its integral over \(|\xi_j|\ll1/T\)
is \(O(T^{-1}\log T)\), by centering the logarithm at zero.
Successive integration leaves a final interval of length
\(O(T^{-1})\). The \(n-1\) factors \(T^{-1}\) cancel the kernel
factor \(T^{n-1}\), leaving \(\ll_*1\) for the normalized integral.
The arithmetic sum \cite[(4.6)]{C} is stated for every fixed
polynomial cutoff. The primes of the indices contribute
\(\ll_*1\) there since \(m\) is polynomially bounded. Finally
\(\sum_{m\le T^W}1/m\ll_W\log T\).

Henceforth there is an interior cut. With both end cuts
present, \(m\) does not occur in the compatibility conditions:
\(w(n-1)\) and \(w(n)\) belong to different blocks and \(w(1)=n\) is a singleton. The valuations interpolate
linearly between successive cuts. We may therefore sum the
same tuples over the whole dyadic interval, using uniform
outer cutoffs and leaving the exact support in \(I_c(m)\).
When both interior cuts occur put
\[
 a=c_1,\quad h=c_2,\quad k=c_{n-2},\quad b=c_{n-1}.
\]
We have \(a,b\ll_*Q\) and \(h,k\ll_*H\). The intermediate
moduli are determined by \(h,k\). The number of possible pairs
\((h,k)\) is \(\ll_* H\). Indeed \(k/h\) is a rational \((n-4)\)th
power. Writing \(h=g_0 u^{n-4}\), \(k=g_0 v^{n-4}\) with
\((u,v)=1\) and summing \(H/\max(u,v)^{n-4}\) proves the claim.

\begin{lemma}[Variation in the trace index]\label{ax28h:real}
For any of these cells \(|I_c(m)|\ll_*1\).
For both interior cuts, \(a\asymp R\), \(b\asymp S\), the integral
extended to real \(m\asymp X\) satisfies
\begin{equation}\label{ax28h:variation}
 |m I_c'(m)|\ll_* Y,\qquad Y=1+TQ/\min(R,S).
\end{equation}
\end{lemma}
\begin{proof}
The first assertion holds with the absolute value inside
the integral by the two disjoint spanning trees in the
real ray calculation of \cite[Section 5]{C}. In particular it also
applies with the kernel replaced by its absolute majorant
on the same enlarged support.
Write \(D=\iota(y)\), \(D_j=\prod_{i\le n-j}y_i\),
\(x=D V D^{-1}\), \(V\in U_w(\mathbb R)\), and
\(G=BwD V\). Put \(F_i=\|r_{n-i+1}(wV)\wedge\cdots\wedge r_n(wV)\|\). Comparing the bottom volumes of \(G\) with
those of \(D\) on the kernel support gives
\[
 F_1\ll_* Q/a,\qquad F_{n-1}\ll_* Q/b .
\]
For example \(F_1\) is within a factor \(\exp(O(1/T))\) of
\(m/(aD_1)\), and the ratio for \(F_{n-1}\) is \(m/(bD_1)\).
Here \(\det B\) has absolute value one and \((w(1),w(n))=(n,1)\).

In the integral for \(\lambda m\) change variables from \(D\)
to \(D_\lambda=\operatorname{diag}(\lambda,1,\ldots,1)D\)
and keep \(V\) fixed, for \(\lambda\) near one. Since
\(B(\lambda m)=\operatorname{diag}(\lambda,1,\ldots,1,\lambda^{-1})B(m)\),
the new \(G\) is \(\operatorname{diag}(\lambda,1,\ldots,1)G\).
Both diagonal arguments of the kernel undergo exactly the
same scaling. The powers in the measures, the conjugation
Jacobian and the normalization have bounded logarithmic
derivatives. For the kernel use its convolution formula in
\cite[Section 4]{C}, scaling the intermediate diagonal by the
same matrix and conjugating its two unipotent variables.
The radial arguments stay fixed. Differentiating the characters introduces a factor
\(O(\max y_i/T)\) on their support and the cutoff may be chosen
with bounded logarithmic derivatives in the sense of bounds
on the derivatives in \(\log y_i\). Thus its derivative has
the same \(T^{n-1+O_n(\delta)}y^{2\eta}\) majorant, where here
\(\eta\) is the vector of half-sums in \cite{C}.

In the two external characters only the \((1,2)\) coordinates
are differentiated. For the input,
\(|x_{12}|=(D_1/D_2)|V_{12}|\ll_* TF_1\) since \(r_n(wV)=r_1(V)\).

For the output let \(J\) reverse
the coordinates. The map \(G\mapsto JG^{-t}J\) sends the
top simple unipotent coordinate to the negative of the
bottom one and reverses the diagonal ratios. Put \(V^\vee=JV^{-t}J\). The cut \(n-2\) gives \(v_i=r_{n+1-i}(JwV^{-t}J)=r_i(V^\vee)\) for \(i=1,2\). By the cofactor identity \(\|v_1\|=F_{n-1}\), and
\(\|v_1\wedge v_2\|\ge\|v_2\|\) from the minors using the
first column. The absolute normalized bottom projection is
\[
 \frac{|\langle v_1,v_2\rangle|}{\|v_1\wedge v_2\|}
 \le \|v_1\| .
\]
Indeed the simple unipotent entry is this quotient up to sign
times the ratio of successive orthogonalized lengths, by
Gram--Schmidt from below. Left multiplication by a positive diagonal leaves this quotient unchanged. The ratio on the support is \(\ll_*T\).
This proves the bound \(\ll_*TF_{n-1}\) for the output.
Differentiation is justified on each fixed compact range
of the parameter by the compact supports and bounds for minors of \cite{C}. The absolute real estimate now proves
\eqref{ax28h:variation}.
\end{proof}

\subsection{The local phases and their denominators}\label{sec:phases}
\sectionopening{In this subsection, we separate the local characters according
to the denominators of their coefficients of \(m\). This gives
the additive frequencies used in Section~\ref{sec:sieve}.}

\begin{lemma}[Local Fourier expansion]\label{ax28h:local}
Suppose both interior cuts occur. Factor
\(g_0=g_1g_2\), where \((g_1,uv)=1\) and each prime of
\(g_2\) divides \(uv\). Write \(a=dA\), \(b=fB_0\),
where \(d,f\) are supported on the primes
of \(hk\) and \((AB_0,hk)=1\). Put
\[
 P=\prod_{\substack{p\mid g_1\\p\nmid df}}p
 \quad(n\ge6),\qquad P=1\quad(n=5).
\]
For fixed signs the normalized arithmetic factor in
\eqref{ax28h:terms} is of the form
\begin{equation}\label{ax28h:factor}
 K_A(m)\widetilde K_{B_0}(m)
 \sum_{\ell\mid[d,f]}\ \sum_{j\bmod\ell}^{*}
     z_{A,B_0,\ell,j} e_\ell(jm),\qquad
 |z_{A,B_0,\ell,j}|\ll_*\frac1{P\ell}.
\end{equation}
Here \([d,f]\) is the least common multiple, stars mean reduced
residues, and modulus one has one residue. Each \(K_D\) is
a sum of \(e_D(um)\) over the units \(u\) with coefficients
of modulus \(1/D\). At fixed \(h,k,d,f\), the coefficients for
\(A\) are independent of \(B_0\), and conversely. No coprimality
of \(A\) and \(B_0\) is required.
\end{lemma}
\begin{proof}
Use the local factorization of \cite[Section 5]{C} for the actual
signed diagonal, keeping its units. In a local representative
\(U c^* w x\) the dependence on \(m\) is through the two simple
coordinates \(U_{n-1,n}\) and \(x_{n-1,n}\) with fixed signs.
The former has denominator dividing \(a\) locally by taking
the \((n-1,1)\) entry. For the latter take the
minor with index sets \(\{2,\ldots,n\}\) and \(\{1,\ldots,n-2,n\}\).
It is \(\pm b x_{n-1,n}\) by triangularity.
The local count divided by \(p^{\sum r_i}\) is bounded by
\((1+\sum r_i)^{O_n(1)}\) by \cite[(5.2)]{C}. Products of these losses
over all primes are \(\ll_*1\) by the divisor bound.

\emph{Outside \(hk\).}
Here all intermediate valuations vanish. Only the two
disjoint end rays can occur in the local class count.
For \(p^r\Vert a\) with \(r>0\), take \(x_{12}=t/p^r\) with \(t\)
a unit modulo \(p^r\). The bottom block before correction is,
up to fixed signs,
\[
 \begin{pmatrix}0&h/a\\a&a t/p^r\end{pmatrix}.
\]
The correcting coordinate modulo \(\mathbb Z_p\) is
\(-h(a/p^r)^{-2}t^{-1}/p^r\) up to sign.
Similarly for \(p^v\Vert b\) take \(x_{n-1,n}=t'/p^v\) and
correct on the left at \((1,2)\) using \(k\) and \(b\) in place
of \(h\) and \(a\). For exponent zero use the trivial choice.
Both pairs of index sets are disjoint. Their
representatives are integral after correction and distinct
modulo the integral subgroups. They exhaust the classes:
each active end contributes exactly \(p^r(1-1/p)\) or
\(p^v(1-1/p)\) by the local ray formula. In the bottom block
\(m\) multiplies the inverse term and in the top block the
linear term. Each coefficient of \(m\) therefore runs once
over all primitive fractions of the corresponding prime-power
denominator. Neither block uses the opposite end modulus,
even when both valuations are positive. Chinese remaindering
proves the two asserted expansions.

\emph{Primes of \(P\).}
At such a prime the two end valuations vanish. The local
representatives reduce to those of the middle block, the
transposition of the ends in dimension \(n-2\). To see this,
embed its representatives using identity unipotents on
the two outside coordinates. The other pivots are units.

The representatives remain distinct by restriction to the
middle coordinates. The local ray formula gives the same
count, since a ray touching either outside coordinate
would contribute to a vanishing end valuation.

The middle
diagonal differs from the standard local diagonal with
moduli \(c_2,\ldots,c_{n-2}\) only by units at the ends.
They may be removed by left multiplication by a diagonal unit, conjugating the left
unipotent and giving unit twists of the characters.
All simple coefficients there are units: the two \(m\) terms
are outside this block. In particular this remains true
when \(p\mid m\). All middle valuations equal \(v_p(g_1)>0\)
since \(p\nmid uv\). Here \(n-2\ge4\). For the transposition of the two ends, the formula of
Blomer and Man \cite[Theorem~2 and (1.8)]{BM} is used in \cite[Section 4.3]{C}.
The estimate at good primes in the proof of
\cite[Section 4, summation for \(w_*\)]{C}, uniform in unit twists,
is \(O_n((1+\sum r_i)^{O_n(1)}/p)\) after normalization.
This is the only local cancellation used at these primes.
Their product contributes \(\ll_*1/P\). At the other primes
of \(hk\) outside \(df\), both end pivots are units and we use
only the absolute count. No denominator of \(m\) occurs there.

\emph{Primes of \(df\).}
Retain absolute counts but group by the reduced denominator
of the combined coefficient of \(m\).

For a diagonal unit
matrix \(D_0\), left multiplication by \(D_0\) and
right multiplication by \(w^{-1}D_0^{-1}w\) preserves the
signed diagonal, the integral condition and the local
equivalence classes. This conjugates \(U\) by \(D_0\) and \(x\)
by \(w^{-1}D_0w\). In particular the two coefficients are
multiplied by the respective unit ratios
\((D_0)_{n-1}/(D_0)_n\) and \((D_0)_2/(D_0)_1\).
We can prescribe both ratios to be the same arbitrary
unit. Hence among the classes giving exact denominator
\(p^j\), each primitive numerator occurs equally often.
The remaining phases may change and are bounded by one
in absolute value. This gives a factor \(1/\varphi(p^j)\)
in the coefficient bound, also for \(j=0\) with
\(\varphi(1)=1\). Combining the primes, all denominators
divide \([d,f]\) and \(\ell/\varphi(\ell)\ll_*1\).
This proves \eqref{ax28h:factor}.
\end{proof}

\proofstep{Exactly one interior cut}
By inversion it suffices to take the cuts \(1,2,n-1\).
Write \(h=c_2\) and \(b=c_{n-1}\). At fixed \(h\) there are
\(\ll_* Q^{1/(n-3)}\) choices for \(b\): the ratio \(b/h\) is a
rational \((n-3)\)rd power, its reduced denominator divides
\(h\) and the numerator of the root is \(\ll_* Q^{1/(n-3)}\).
For each such pair split \(a=dA\) with \(d\) supported on \(hb\)
and \((A,hb)=1\). All intermediate moduli are supported on
\(hb\). The isolated bottom block in Lemma~\ref{ax28h:local}
applies at \(p\mid A\), since the bottom two columns selected
are one and two. At other primes use the absolute counts.
Thus the normalized arithmetic factor is \(\ll_*|K_A(m)|\).
Orthogonality on a period gives
\[
 X^{-1}\sum_{m\asymp X}|K_A(m)|^2\ll 1/A
\]
since \(A\ll_*Q<X\). For any fixed polynomial-size integer \(D\),
the number of polynomial-size integers supported on \(D\)
is \(\ll_*1\): insert the weight \(d^{-\epsilon'}\) and use
\(\prod_{p\mid D}(1-p^{-\epsilon'})^{-1}\ll_{\epsilon',\epsilon} T^\epsilon\)
by separating the bounded primes. Sum \(A^{-1/2}\) and use
Lemma~\ref{ax28h:real}. The mean absolute contribution,
including \(T^{1-n}\), is
\begin{equation}\label{ax28h:single}
 \ll_* T^{1-n}H Q^{1/(n-3)+1/2}\ll T^{-2/3}
\end{equation}
before the losses in \(\ll_*\), since \(q=4(n-3)/3\).
Taking the total loss below \(1/3\) gives a power saving.
The same proof with the roles interchanged
applies to \(1,n-2,n-1\).

\subsection{A large sieve for one end modulus}\label{sec:sieve}
\sectionopening{In this subsection, we combine the derivative bound of
Section~\ref{sec:cells} with the local expansion of
Section~\ref{sec:phases} to prove Proposition~\ref{ax28h:diag}.}

\begin{lemma}[Averaging one modulus]\label{ax28h:sieve}
In the notation of Lemma~\ref{ax28h:local} fix \(h,k,d,f\)
and dyadic boxes \(a\asymp R\), \(b\asymp S\). The mean over
\(m\asymp X\) of the absolute value of the part of
\eqref{ax28h:terms} summed over \(A,B_0\) in this box, before
multiplication by \(T^{1-n}\), is
\begin{equation}\label{ax28h:box}
 \ll_* \frac1P\left(\sqrt Q+
          \frac{Q}{T^{(n-2)/2}\sqrt{df}}\right).
\end{equation}
The mean may be restricted to squarefree \(m\) with the same
normalizer \(X\).
\end{lemma}
\begin{proof}
We recall the elementary form of the large sieve needed
here. For frequencies \(\theta_i\) separated by \(\Delta\) on
the circle and any interval of length at most \(J\),
\[
 \sum_m\left|\sum_i b_i e(m\theta_i)\right|^2
 \ll (1+J+\Delta^{-1}\log(2/\Delta))\sum_i|b_i|^2 .
\]
Expand the square and bound the off-diagonal geometric sums
by \(1/(2\|\theta_i-\theta_j\|)\). In each direction the
\(k\)th neighbor up to distance \(1/2\) is at distance at least
\(k\Delta\). Use \(2|b_i b_j|\le |b_i|^2+|b_j|^2\) and sum.

Fix \(B_0\) and \(\ell\) and write \(D_A=R/d\).
Remove the common factor \(\widetilde K_{B_0}(m)\).
The resulting frequencies are
\[
 u/A+j/\ell\pmod1,\qquad (u,A)=(j,\ell)=1 .
\]
They have exact denominator \(A\ell\), since \((A,\ell)=1\).
They are distinct, including across \(A\), and separated by
\(\gg 1/(\ell D_A^2)\) using the common factor \(\ell\)
in their denominators. By \eqref{ax28h:factor} the sum
of squares of the coefficients before the real integrals
is bounded by
\[
 \ll_* \sum_{A\asymp D_A}\frac{A\ell}{A^2P^2\ell^2}
 \ll_* \frac1{P^2\ell}.
\]
The unit modulus case uses the same estimate with harmless
absolute constants.

Divide the dyadic \(m\) interval into \(O(Y)\) intervals of
length \(\ll X/Y\), where \(Y\) is as in \eqref{ax28h:variation};
\(X/Y\gg_* T^{n-2}\) up to constants. On one such interval
with left endpoint \(m_0\) write \(I_c(m)=I_c(m_0)+
\int_{m_0}^{m}I_c'(v)\,dv\). For fixed \(v\) apply the sieve
to the suffix \(m\ge v\) and use the triangle inequality in
\(\ell^2\) for the integral. The bound on the supremum of
\(|I_c'(v)|\) over the whole box integrates to \(\ll_*1\) by
Lemma~\ref{ax28h:real}. Squaring, adding the intervals and
dividing by \(X\) gives a mean square
\[
 \ll_* P^{-2}\big(\ell^{-1}+Y D_A^2/X\big).
\]
The number of \(\ell\) is \(\ll_*1\).

The removed factor has
mean square \(\ll1/B_0\) by complete periods. By
Cauchy--Schwarz in \(m\) and summation over \(B_0\) the required
mean is bounded by
\[
 \ll_* P^{-1}(S/f)^{1/2}
        \left(1+\frac{Y R^2}{Xd^2}\right)^{1/2}.
\]
Now \(Y/X\ll_* 1/(T^{n-2}\min(R,S))\) and
\(S R^2/\min(R,S)\ll_* Q^2\), whether \(S\le R\) or \(R<S\).
Use \(d\ge1\) to obtain \eqref{ax28h:box}. The sums of
squares used for the upper bounds were extended over all
integers only after restricting the original identity to
its valid indices. More precisely the phases and real
integrals for the fixed cells define the extended sums on
all integers, with no need for any assertion about the
other cells there.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ax28h:diag}]
The contribution of the first term of \eqref{ax28h:box} is \(\ll_*H\sqrt Q\)
by pair counting and the bound on the number of \(d,f\).

For the second term we claim
\begin{equation}\label{ax28h:sum}
 \sum_{h,k}\ \sum_{d,f}\frac1{P\sqrt{df}}\ll_* H^{1/2}.
\end{equation}
In fact each prime \(p\mid g_1\) gives at most \(p^{-1/2}\):
it either divides \(P\) or divides \(df\). The number of
choices of \(d,f\) for fixed \(h,k\) is \(\ll_*1\). Write
\(\operatorname{rad}(j)=\prod_{p\mid j}p\). For \(V\ge1\),
\[
 \sum_{j\le V}\operatorname{rad}(j)^{-1/2}
 \ll_\epsilon V^{1/2+\epsilon},
\]
by inserting \((V/j)^{1/2+\epsilon}\) and taking the Euler
product, whose local increments are \(O_\epsilon(p^{-1-\epsilon})\).
For fixed \(u,v\), the number of \(g_2\) is \(\ll_*1\):
for every \(\epsilon>0\) it is at most
\(T^{O_n(\epsilon)}\prod_{p\mid uv}(1-p^{-\epsilon})^{-1}\),
and the product is \(O_{\epsilon}((uv)^\epsilon)\).
Now \(g_1\ll_* H/\max(u,v)^{n-4}\), so the total is
\[
 \ll_* H^{1/2}\sum_{u,v\ge1}\max(u,v)^{-(n-4)/2}
 \ll_* H^{1/2},
\]
since \((n-4)/2>2\). This proves \eqref{ax28h:sum}.

Consequently the two contributions after normalization are
\begin{align}
 T^{1-n}H\sqrt Q &\ll_* T^{-2},\notag\\
 T^{1-n}H^{1/2}Q T^{-(n-2)/2}&\ll_* T^{-5/2}.
 \label{ax28h:powers}
\end{align}
In \eqref{ax28h:powers}, \(H\ll T^s\), \(Q\ll T^q\) and \(s=n/3-1\). In combination
with \eqref{ax28h:single} these bounds give a power saving
after the logarithmically many boxes, finitely many signs
and cells, and replacement of the mean by the reciprocal
weight on each dyadic interval. Choose the losses smaller
than the strict margins. This proves the proposition.
\end{proof}

\subsection{Passage to natural counts}\label{sec:transport}
\sectionopening{In this subsection, we apply Proposition~\ref{ax28h:diag} to
the variance of a prime sum. Its vanishing in the limit
shortens the support of the signed measure in
Section~\ref{ax28g:rank}.}

\begin{lemma}[Vanishing of the prime variance]\label{ax28h:gap}
Let \(n\ge5\), \(\alpha=n-3/2\) and
\(\alpha<\beta<2(n-2)\). Suppose that for every
\(\alpha<b<\beta\) one has \(\mathcal D_n(2b)\),
where \(\eta>0\) may depend on \(b\).
In the limiting law of \cite[Section 13]{C} at the original
\(\alpha\), the omitted Euler measure satisfies
\[
 \mathsf m(dt)=dt/t\qquad(1<t<\beta/\alpha)
 \quad\text{almost surely}.
\]
\end{lemma}
\begin{proof}
We detail why a bare diagonal estimate suffices. In the
harmonic law \(\mathbb E_h\) with any fixed regular spectral
weight, take a bounded continuous \(\phi\) supported on a
compact subinterval of \((\alpha,\beta)\). Choose \(b<\beta\) strictly above
the support of \(\phi\). The squared modulus of
\[
 D_T=\sum_p\frac{\phi(\log p/\log T)}p
                      (|\lambda_F(p)|^2-1)
\]
is nonnegative. Use the same polynomial on the full spectrum.
By the estimates of \cite[Sections 4 and 7]{C} on regular support,
\[
 \mathbb E_h|D_T|^2\ll_h
 \int |D_T|^2 |g(\mu/T)|^2\,d\nu_T,\qquad
 d\nu_T=T^{1-n}|A_\pi(\mathbf1)|^2 J_T(\mu)\,d\pi .
\]
Here \(g\) is chosen bounded away from zero on the scaled support.
For distinct primes \(p,r\),
\(|\lambda_\pi(p)\lambda_\pi(r)|^2=|\lambda_\pi(pr)|^2\).
The four identity contributions for \(pr,p,r,1\) cancel
exactly by the localized identity. Write
\(E(m)=T^{1-n}\mathcal O_m\). For the products the total error
is bounded by
\[
 \sum_{p\ne r}\frac{|\phi_p\phi_r|}{pr}|E(pr)|
 \le 2\|\phi\|_\infty^2
 \sum_{\substack{m\le T^{2b}\\m\ {\rm squarefree}}}
       \frac{|E(m)|}{m}\ll_\phi T^{-\eta},
 \qquad \phi_p=\phi(\log p/\log T).
\]
Each product occurs at most twice. For either single-prime
term the same sum bounds the error up to a factor
\(\ll_\phi\sum_{T^\alpha<p\le T^b}1/p\ll_{\alpha,b,\phi}1\). The identity index has no other cells.
All these estimates use the absolute value of the complete
off-diagonal for each index. At equal primes the full second
moment of \(\lambda_\pi(p)\) is \(O(1)\) by the pointwise
estimate \cite[(4.4), first class of indices]{C} with both
indices \((p,1,\ldots,1)\) and \(L=L'=\mathbf1\). Indeed
\(p\le T^b\) with \(b<\beta<2(n-2)\). The identity term is
bounded by \cite[(4.1) and (4.3)]{C} and the normalized error
is \(\ll_*T^{1-n}\).
The local bound \(|\lambda_\pi(p)|\le n p^{1/2-\theta_n}\)
with \(\theta_n>0\) on the full spectrum bounds the weighted
fourth-power contribution by a constant times
\(\sum_{p>T^\alpha}p^{-1-2\theta_n}=o(1)\).
Thus \(\mathbb E_h |D_T|^2=o(1)\).

The prime reciprocal sum converges to the integral of
\(\phi(v)\,dv/v\). Consequently the limiting first-power
measure equals \(dv/v\) almost surely on this open interval, by a
countable dense family of tests and compact mass bounds.
Absolute continuity gives the same assertion under the weighted
limiting measure. This step requires no local factors in the
extended variance estimate.

\proofstep{Higher prime powers}
The required range follows directly from the second class of
indices in \cite[Section 4.1, (4.4), second class]{C}.
Set \(\epsilon_0=2(n-2)-b>0\). If \(j\ge2\) and \(p^j\le T^b\),
each hook \((j-k,1^k)\) occurring in the power sum satisfies
\(p^j\le T^{2(n-2)-\epsilon_0}\). Remove a column of height
\(n\) when necessary, since the determinant is one. Write
\(s_\lambda\) for the Schur character evaluated at the Satake
parameter of \(F\) at \(p\). The localized diagonal identity
applied to each hook, with the full spectral majorant of
\cite[Section 7]{C}, gives
\[
 \mathbb E_h |s_{(j-k,1^k)}|^2
 \ll_h 1+T^{1-n+O_n(\delta)+\epsilon}\ll_h 1 .
\]
Here the identity contribution is the same as at index one.
There is no extra prime weight. By the Murnaghan--Nakayama
identity in \cite[Section 7.3, proof of (7.12)]{C},
\[
 \mathbb E_h\left|\sum_{\ell=1}^n\alpha_{\ell,F}(p)^j\right|^2
 \le n\sum_{k=0}^{\min(j-1,n-1)}
       \mathbb E_h |s_{(j-k,1^k)}|^2\ll_{h,n}1.
\]
In the omitted measure the expected
mass here from powers is bounded by a constant times
\(\sum_{p>y,j\ge2}p^{-j}/j=o(1)\) as the local cutoff \(y\)
tends to infinity. The omitted first powers agree with
the full prime sum on every compact subinterval in question.
Change variables \(v=\alpha t\). This proves the assertion.
\end{proof}

\begin{lemma}[Rescaling the limiting law]\label{lem:rescale}
Suppose \(1<c<L\), \(Z-1\) is the Laplace transform of
a finite signed measure \(d\Phi\) on \([1,L]\), and
\eqref{ax28g:log} holds with
\(\mathsf m(\{1\})=0\) and \(\mathsf m(dt)=dt/t\) on \((1,c)\).
Then \(d\Phi\) vanishes on \([1,c)\). For \(Z_1(z)=Z(z/c)\)
we have \(Z_1(0)=Z(0)\) and
\[
 Z_1(z)-1=\int_{[1,L/c]} e^{-zt}\,d\Phi_1(t),\qquad
 \log Z_1(z)=\int_{[1,\infty)}e^{-zt}
                \bigl(\mathsf m_1(dt)-dt/t\bigr)
 \quad(\Rea z>0),
\]
where \(d\Phi_1,\mathsf m_1\) are the images of
\(d\Phi,\mathsf m\) restricted to \([c,\infty)\) under \(t\mapsto t/c\).
\end{lemma}
\begin{proof}
Put \(\sigma=\mathsf m-dt/t\) on \([1,\infty)\).
The hypotheses give \(\operatorname{supp}\sigma\subset[c,\infty)\).
For \(a>0\), let \(\sigma_a=e^{-at}\sigma\). Then
\[
 \sum_{j\ge1}\frac{\|\sigma_a^{*j}\|_{\rm TV}}{j!}
 \le \exp(\|\sigma_a\|_{\rm TV})-1<\infty,
\]
where \(\|\cdot\|_{\rm TV}\) denotes total variation.
The Laplace transform of the sum of these convolution powers
with coefficients \(1/j!\) at \(x>0\) equals
\(\exp(\log Z(a+x))-1=Z(a+x)-1\).
Uniqueness for finite signed measures gives
\[
 e^{-at}\,d\Phi(t)=\sum_{j\ge1}\frac{\sigma_a^{*j}(dt)}{j!}.
\]
Each summand is supported on \([jc,\infty)\), which proves
the vanishing. The two formulas follow by substitution since
\(dt/t\) is invariant under dilation. A possible atom at \(c\)
is retained at \(1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28h:main}]
By \cite[Section 13.2, (13.4)--(13.7)]{C}, along every
further subsequence in the construction of the limiting law, with
\(L=n(n-1)/(2\alpha)\), one has
\[
 Z(z)=1+\int_{[1,L]}e^{-zt}\,d\Phi(t),\qquad
 \log Z(z)=\int_1^\infty e^{-zt}(\mathsf m(dt)-dt/t)
       \quad(\Rea z>0).
\]
Here \(d\Phi\) is a finite real signed measure,
\(\mathsf m\ge0\) has all positive exponential dampings
integrable, \(Z(0)=\mathsf d>0\), and the law of \cite[(13.5)--(13.8)]{C} satisfies
\[
 \mathbb E_*\mathsf d=1,\qquad 0<\mathsf U_D\le1,\qquad
 \mathbb E_*(1/\mathsf U_D)\le1.262958 .
\]
The natural distinct proportion on this subsequence tends
to \(\mathbb E_*(\mathsf d\mathsf U_D)\).

By \cite[Section 13.2, following (13.4)]{C}
there is no atom at one. Proposition~\ref{ax28h:diag} gives
the hypothesis of Lemma~\ref{ax28h:gap} by restriction to
\(m\le T^{2b}\) for each \(b<\beta\). Apply
Lemma~\ref{lem:rescale} with \(c=\beta/\alpha\). This gives
\(L'=L/c\) without changing the probability law or \(\mathsf d\).

Set \(H_1=-Z_1'/Z_1\). For fixed \(\Rea z>0\) the function of \(w\)
\[
 e^{-L'w} Z_1(\bar z-w)/Z_1(z+w)
\]
is bounded analytic on the right half-plane by the support
and logarithm formulas, with modulus one on its boundary.
The maximum principle and inward logarithmic derivative at
zero give \(\Rea H_1(z)\le L'/2\). For \(x>0\) we obtain
\begin{align}
 \log\mathsf d
 &=\int_0^x H_1(u)\,du+\log Z_1(x)\notag\\
 &\le xL'/2+\int_1^\infty e^{-xt}\,\mathsf m_1(dt)
 \le xL'/2+L'/2+1/x .
 \label{ax28h:point}
\end{align}
Indeed \(t\ge1\) and the integral with factor \(t\) equals
\(H_1(x)+e^{-x}/x\). Choose \(x=\sqrt{2/L'}\).

For any almost sure upper bound \(M\) on \(\mathsf d\),
Cauchy's inequality gives
\[
 \mathbb E_*(\mathsf d\mathsf U_D)
 \ge\frac{1}{\mathbb E_*(\mathsf d/\mathsf U_D)}
 \ge\frac{1}{1+0.262958 M},
\]
using \(\mathbb E_*\mathsf d=1\) and nonnegativity of
\(1/\mathsf U_D-1\). This proves \eqref{ax28h:finite}
after passage to sharp counts: the bounds are independent
of the regular cutoff and subsequence, the boundary and
wall collars have vanishing natural mass, and the uniform
zero count of \cite[(9.2)]{C} controls the same collars in the denominator.
Pooling the reflection sectors preserves the bound.
Since \(L'=3n(n-1)/(7n-15)\), we get \eqref{ax28h:rate}.

For the last assertion take \(R=(L')^{1/3}\) and
\(K(t)=1/(1+(t/R)^2)\), the characteristic function of the
probability density \(R e^{-R|v|}/2\). Average
\(\Rea H_1(\sigma+iv)\le L'/2\) against this density.
Fubini holds for \(\sigma>0\), and monotone convergence
on the two nonnegative integrals as \(\sigma\downarrow0\) gives
\[
 \int_1^\infty tK(t)\,\mathsf m_1(dt)\le L'/2+\pi R/2.
\]
The logarithmic derivative of \(tK(t)e^{(t-1)/R}\)
is \(1/t-2t/(R^2+t^2)+1/R>0\).
Thus at \(x=1/R\) the middle bound of \eqref{ax28h:point} gives
\[
 \log\mathsf d\le L'/(2R)
    +e^{-1/R}(1+R^{-2})(L'/2+\pi R/2)
    = L'/2+O((L')^{1/3}).
\]
This proves the theorem.
\end{proof}

\section{A local calculation with one prescribed frequency}
\label{ax28i:fifth}

\sectionopening{In this section, we improve the coefficient \(3/14\) in
Theorem~\ref{ax28h:main} to \(1/5\). We use the trace estimates of
Section~\ref{ax28h:quarter} and the reciprocal bound
\cite[(13.8)]{C}, which incorporates the estimate for long
prime sums in \cite[Section 8]{C}. The additional ingredient is
Lemma~\ref{ax28i:local}, in which one fixes the coefficient
of the trace index before estimating the local character sum.}

\begin{theorem}[One prescribed frequency]\label{ax28i:main}
For \(n\ge9\) put
\begin{equation}\label{ax28i:param}
 s=\frac n2-2,\qquad W=\frac{5n}2-6,\qquad
 \beta=\frac W2,\qquad L'=\frac{n(n-1)}W.
\end{equation}
With the height limit taken first,
\begin{align}
 \kappa_n^{\rm d}
 &\ge \left(1+0.262958\exp(L'/2+\sqrt{2L'})\right)^{-1},
 \label{ax28i:finite}\\
 \liminf_{n\to\infty}n^{-1}\log\kappa_n^{\rm d}
 &\ge -1/5 .\label{ax28i:rate}
\end{align}
The logarithmic loss \(\sqrt{2L'}\) may also be replaced by
\(O((L')^{1/3})\).
\end{theorem}

The index \(W\) in this theorem exceeds the earlier \(7n/3-5\)
by \((n-6)/6\). The main issue is the sum over the common
factor of the two interior moduli. At a prime of \(g_1\) in Lemma~\ref{ax28h:local},
an exponent one at exactly one end gave only a square-root
saving in \eqref{ax28h:sum}. We obtain cancellation even
after fixing the frequency of the varying trace index.
\subsection{Inversion and the range of the trace estimates}
\label{sec:inversion}
\sectionopening{In this subsection, we justify inversion on the local
unipotent quotients and specify the ranges needed in
Section~\ref{sec:transport}. These arguments apply to both
Theorems~\ref{ax28h:main} and \ref{ax28i:main}.}

\begin{lemma}[Inversion of the local character sum]\label{lem:inverse}
Fix a prime \(p\), compatible signs and \(M=N=(m,1,\ldots,1)\).
Suppose that both end cuts occur. Inversion replaces \(w\)
by \(w^{-1}\), takes a cut \(i\) to \(n-i\) with the same
modulus, and interchanges the two local characters up to
inversion and the corresponding signs. The assertion also
holds for a prescribed coefficient of \(m\) modulo
\(\mathbb Z_p\), with the corresponding change of sign.
\end{lemma}
\begin{proof}
The normalization in \eqref{ax28h:terms} agrees with
\cite[(3.8)--(3.9)]{C}. On the middle increasing block the
adjacent pivot ratios have absolute value one once both
end cuts are present and \(M=N=(m,1,\ldots,1)\). The matching
of signs on this block is independent of \(m\). One must
use compatible signs throughout. The inverse permutation
reverses the cut set under \(i\mapsto n-i\) and replaces
\(c_i\) at a cut by \(c_{n-i}\) in the new list. Indeed the
pivot products at the bottom of the inverse are inverse
products of the first pivots of the original matrix at such a cut, and the
total determinant is a unit. The other valuations follow
by interpolation.

The inversion also applies to the local sums in
Section~\ref{sec:local}. The argument forcing the two end cuts
is that of \cite[Section 5.1]{C}, using only the cut
bound and squarefreeness. For both ranges \(W<3(n-3)\).
The pointwise estimate in \cite[Proposition 5.1]{C} is restricted
to \(0<s<1\). Here we estimate the sum over \(m\) directly.

We justify inversion for the restricted unipotent subgroup
on the right. At a prime
write the pivot matrix as \(C=c^*w\) with its signs.
Put \(N_w=U_w\) and let \(V\) be the upper unitriangular group
within the increasing blocks. The off-block unipotent
radical on the left is \(N_{w^{-1}}\). The local sum
equals the integral over \(U\times N_w\) of the characters
times the indicator that \(U_0 C x\) is integral unimodular,
with integral subgroups of mass one. This follows by
partition into left and right integral cosets as in
\cite[Section 5.3, (5.2)]{C}.

Write \(U_0=yv\) with
\(y\in N_{w^{-1}}\), \(v\in V\). Inversion gives
\[
 (U_0 C x)^{-1}=x^{-1}(C^{-1}v^{-1}C)\, C^{-1}y^{-1}.
\]
The new left variable runs over the full upper unipotent
group by its off-block and block decomposition. The new
right variable runs over \(N_{w^{-1}}\). Block conjugation
has unit Jacobian by the middle pivot ratios, and the
other changes are triangular or group inversions with
absolute Jacobian one. The two characters interchange up
to inversion and the compatible signs, by the common-block
matching. In particular their \(m\) coordinates interchange
with fixed signs since neither belongs to the common block.
The same argument works with the coefficient of \(m\)
specified modulo \(\mathbb Z_p\), allowing its sign to change.
\end{proof}

Lemma~\ref{lem:inverse} applies at the level of local integrals.
The real estimate for one interior cut is uniform in the two
permutations separately.

\proofstep{Smooth variation}
For Lemma~\ref{ax28h:real} take \(0\le\chi\le1\) smooth,
supported in \([-1,1]\) and equal to one on \([-1/2,1/2]\).
The choice
\[
 \chi_T(y)=\prod_{i=1}^{n-1}
 \chi\left(\frac{\log(y_i/T)}{\delta\log T}\right)
\]
has the two localization boxes of \cite[Section 4]{C} and
\(y_i\partial_{y_i}\chi_T=O_\chi((\delta\log T)^{-1})\).
The Jacobian of
\(x=D V D^{-1}\) is \(\mathfrak d(D)/\mathfrak d(wDw^{-1})\)
as in \cite[Section 5.2, after Lemma 5.2]{C}. All measure changes under
\(D\mapsto E D\), \(E=\operatorname{diag}(\lambda,1,\ldots,1)\),
are fixed powers of \(\lambda\). In each radial factor
replace the intermediate diagonal by \(E\iota(z)\) and the
unipotent by \(E x E^{-1}\). The argument of the radial
function is unchanged, and the differentiated character is \(O(T^{O_n(\delta)})\) by \cite[(4.1)--(4.2)]{C}.

For the external phase we have
\(F_1\asymp m/(aD_1)\) and the complementary volume is
\(F_{n-1}\asymp m/(bD_1)\). In the dual matrix, the projection uses \(r_1(JV^{-t}J)\) and \(r_2(JV^{-t}J)\) since \((w(1),w(2))=(n,n-1)\). This last fact uses both interior cuts.
The resulting derivative bound is needed only there.
The two-tree estimate of \cite[Section 5.2]{C} uses an interior inversion
and applies to the absolute majorant. The phase variation
therefore does not require differentiating an oscillatory
estimate that holds only after integration.

\proofstep{Separation and the transfer of measures}
For \(p^v\Vert b\) the upper block, in columns \(n-1,n\)
and up to signs, is
\(\left(\begin{smallmatrix}0&1/b\\ b/k&(b/k)t'/p^v\end{smallmatrix}\right)\).
Its correcting coordinate is
\(-k(b/p^v)^{-2}\overline{t'}/p^v\) modulo \(\mathbb Z_p\).
Thus a prime common to the two exterior moduli outside
\(hk\) causes no coupling of the two primitive expansions.

At fixed \(\ell\), multiplying a frequency difference by
\(\ell A A'\) gives an integer. The reduced denominator
\(A\ell\) determines \(A\) and then both residues, which
justifies separation also at modulus one. Here \(\sum_{A\asymp R/d}1/A\ll1\). The suffix large sieve
in Lemma~\ref{ax28h:sieve} may be applied before
integrating the derivative, since its bound is uniform
on each suffix. For the shorter range the exponents for
one interior cut and the two terms for both cuts are
\(-2/3,-2,-5/2\), respectively, before arbitrarily small
losses.

The exponent tending to
\(\alpha=n-3/2\) in \cite[Section 13]{C} is distinct from the
new endpoint \(\beta\). The four-term identity is the one
in \cite[Section 7.2, proof of (7.9)]{C} with a bounded test supported
strictly between \(\alpha\) and \(\beta\).

For hooks and equal primes we use the two classes of indices
in \cite[(4.4)]{C} exactly as in Lemma~\ref{ax28h:gap}.
We do not require \cite[(7.12)]{C} above its stated range.
No extra local tilt is inserted into this
variance. The limiting statement is almost sure before
the absolutely continuous change of measure. The absence
of an atom at one uses \cite[Section 13.2, following (13.4)]{C}.

The signed Laplace measure then has no mass below
\(c=\beta/\alpha\), so the replacement is \(Z(z/c)\),
with upper endpoint \(L/c\). The numerator and denominator
in the maximum-principle argument are uniformly bounded
after the indicated exponential correction and inversion
of the denominator, respectively, by the finite support
and the damped logarithm at \(\Rea z>0\). The bounded
half-plane maximum principle follows also by dividing
by \(1+\epsilon w\) on large semicircles and then letting
\(\epsilon\) decrease to zero. The reciprocal constant
is that of \cite[(13.8)]{C} for \(n\ge6\).

\subsection{Local cancellation with one prescribed frequency}
\label{sec:local}
\sectionopening{In this subsection, we estimate the local sums that occur
when exactly one end modulus has valuation one. Inversion
as in Section~\ref{sec:inversion} allows us to place this
modulus at the lower end.}

Let \(\mathcal R=\mathbb Z_p\), with additive character on
\(\mathbb Q_p\) of kernel \(\mathcal R\). We say a coordinate
is integral when it belongs to \(\mathcal R\). Use the local
classes of \cite[Section 5.3]{C}, with upper unipotents on the left and the
inversion subgroup on the right. All fixed character
coefficients below are units.

\begin{lemma}[Local character sum]\label{ax28i:local}
Let \(l\ge3\), \(e\ge1\) and \(b_0=1\) or \(2\). Let \(N=l+b_0+1\). Consider a pivot matrix with
\[
 (w(1),\ldots,w(N))=(N,b_0+1,\ldots,b_0+l,b_0,\ldots,1).
\]

The top pivot has
valuation \(-e\), all middle pivots are units, and the
bottom pivot block is
\[
 (p^e\epsilon_0)\quad\text{or}\quad
 \begin{pmatrix}0&p^{e-1}\epsilon_1\\p\epsilon_2&0\end{pmatrix}
 \qquad(\epsilon_i\in\mathcal R^\times)
\]
respectively. Put \(J_0=e(l+1)+b_0-1\).
For \(b_0=1\) the absolute value of the character sum divided
by \(p^{J_0}\) is \(\ll_l (1+e)^{O_l(1)}/p\).
For \(b_0=2\) omit the left bottom simple character and
fix its coordinate \(u\) modulo \(\mathcal R\). Then the
normalized sum for this class of \(u\) is
\begin{equation}\label{ax28i:prescribed}
 \ll_l (1+e)^{O_l(1)}
 \begin{cases}
  p^{-1},&u=0\bmod\mathcal R,\\
  p^{-2},&u\ne0\bmod\mathcal R .
 \end{cases}
\end{equation}
Only \(u\in p^{-1}\mathcal R\) can occur.
\end{lemma}

\begin{proof}
In the second case write \(v=x_{12}\) on the right.
With \(a_0=p\epsilon_2\) and \(b_1=p^{e-1}\epsilon_1\)
the lower left block is
\[
 H=\begin{pmatrix}a_0u& b_1+a_0uv\\a_0&a_0v\end{pmatrix}.
\]
Thus \(u,v\in p^{-1}\mathcal R\) and at most one can
be nonintegral. If \(v\) is nonintegral, \(u\) is integral.
Multiply on the left by \(\operatorname{diag}(1,\ldots,1,t)\) and on the right by \(\operatorname{diag}(t^{-1},1,\ldots,1)\), where \(t\in\mathcal R^\times\). Only the \(v\) phase varies,
and its average is \(-1/(p-1)\).

The absolute count from
\cite[Section 5.3, derivation of (5.2)]{C} gives the
required estimate. We may now set \(v=0\) by integral
operations, and fix a representative for \(u\), taking zero
in the integral case. For \(b_0=1\) let \(H\) be the stated
one by one block.

\proofstep{Unit averages}
For independent \(d_j,d_\pm\in\mathcal R^\times\), consider
\[
 D_0=\operatorname{diag}(d_+,d_1,\ldots,d_l,d_-I_{b_0}),
 \qquad G\longmapsto D_0G w^{-1}D_0^{-1}w.
\] This preserves the specified residues and
permutes the classes. If \(u\) is nonintegral the number
of classes in its fixed residue is
\(\ll_l (1+e)^{O_l(1)}p^{J_0}/(p-1)\), by the full
diagonal action, which is transitive on the \(p-1\) possible nonzero
residues and the same absolute count.

Write \(A_0,C_0\) for the top and bottom vertices and
\(1,\ldots,l\) for the middle vertices. An arrow \(i\to j\)
means that the corresponding phase coefficient is
multiplied by \(d_i/d_j\) for the chosen units. The arrows are
\[
 A_0\to1,\quad C_0\to1,\quad
 i\to i+1\ (1\le i<l),\quad l\to C_0,\quad l\to A_0 .
\]
Indeed the middle simple entries on the right vanish by
the definition of the inversion subgroup. The two other
right entries are at the first and last interfaces with
the middle columns. Retain only arrows with nonintegral
coefficient. If there is at least one, the unit average
is \(O_l(1/p)\). To prove this, a vertex of degree one
gives a Ramanujan average of absolute value at most
\(1/(p-1)\). If all active degrees are at least two,
there are two nonadjacent active vertices, since this
simple graph has no triangles. Fix all remaining units.

For fixed remaining units the two averages factor.
Each factor is a normalized sum of the form
\[
 \frac{1}{\varphi(p^j)}
 \sum_{t\bmod p^j}^{*} e_{p^j}(a't+b'\bar t),
 \qquad \bar t t\equiv1\pmod {p^j}.
\] At either vertex clear the largest
denominator \(p^j\) of its incident terms. Except on a set
of relative size \(O_l(1/p)\) at least one of the two
numerators is a unit. In fact the term of maximal order
uses a neighboring variable appearing just once in its
numerator sum, so at most one residue of that variable
cancels it modulo \(p\) after fixing the others.

The two
selected vertices do not neighbor one another. A union
bound suffices even if they share neighbors.

For \(j=1\) Weil's bound for Kloosterman sums
\cite{Weil}, or the linear unit sum, gives \(O(p^{-1/2})\) in
each normalized sum. For \(j\ge2\) write \(t=t_0+p^{j-1}v\).
The sum over \(v\bmod p\) is
\[
 \sum_{v\bmod p}e_p\big(v(a'-b'\bar t_0^2)\big)
 =p\,\ind_{a't_0^2\equiv b'\bmod p}.
\]
Outside the exceptional set, at most two unit classes
\(t_0\bmod p\) satisfy this congruence. These bounds include \(p=2\) by enlarging the
constant. This proves the claim. Thus only classes on
which all arrow entries are integral need to be counted.

\proofstep{Counting the central submatrix}
Put \(I=\{2,\ldots,N\}\), \(J=\{1,\ldots,N-1\}\).
For the integral matrix \(G\) write \(D_*=G_{I,J}\). Then
\begin{equation}\label{ax28i:block}
 D_*=\begin{pmatrix}Y&L+YH^{-1}X\\H&X\end{pmatrix},
 \qquad |\det D_*|_p=p^{-e}.
\end{equation}
Here \(L\) is upper triangular with the prescribed middle
pivots on its diagonal. This is block elimination over
\(\mathbb Q_p\). The right middle block is the identity,
so \(L\) is the middle left unipotent times the diagonal
of pivots. Write
\[
 B_*=\mathcal R^{b_0}/H\mathcal R^{b_0},\qquad
 B_*^\vee=\mathcal R^{1\times b_0}/\mathcal R^{1\times b_0}H .
\]
They have order \(N_*=p^e\) and the pairing
\(\langle y,x\rangle=yH^{-1}x\bmod\mathcal R\) is perfect
by the definitions. Denote the columns of \(X\) modulo
\(H\) by \(X_i\) and the classes of \(r_i(Y)\) in \(B_*^\vee\) by \(Y_i\).

We explain why these data give an upper bound on the
number of central matrices modulo the allowed operations.
Reduce \(X\) by adding integral combinations of the first
\(b_0\) columns, which are all allowed at the middle columns.
Reduce \(L_{ij}\), \(j>i\), to fixed representatives modulo
\(\mathcal R\) by integral upper unipotent operations on the left, in decreasing order of \(i\) and then increasing order of \(j\). The pivot in column \(j\) is a unit. This may change
\(Y\), which we then reduce modulo \(\mathcal R^{1\times b_0}H\),
without changing \(L\). These operations preserve the
integrality of the simple phases.

Given the final \(Y,X\),
the upper entries of \(L\) are uniquely determined by
integrality of \eqref{ax28i:block} and the chosen section.
Consequently we need count only the possible data.
Put \(B_i=\langle X_1,\ldots,X_i\rangle\subseteq B_*\).
Integrality on and below the diagonal requires
\[
 Y_i\in B_i^\perp.
\]
Moreover integrality of the simple middle left entries
requires \(Y_i\in B_{i+1}^\perp\) for \(i<l\), since
\(L_{i,i+1}\) is a unit times that entry. For a fixed
subgroup chain, ignoring the extra requirements, there
are at most
\[
 \prod_{i=1}^l |B_i|\, |B_i^\perp|=N_*^l
\]
choices. A strict increase \(B_i\subsetneq B_{i+1}\)
saves at least \(p\) by the extra requirement on \(Y_i\).

\proofstep{Bordering the matrix}
Write \(N=l+b_0+1\). At fixed \(D_*\) the two borders lie in
\[
 \mathcal R^{N-1}/D_*\mathcal R^{N-1},\qquad
 \mathcal R^{1\times(N-1)}/\mathcal R^{1\times(N-1)}D_* .
\]
Both reductions are permitted since \(w(1)=N\) is a singleton.
Moving the first line to the bottom changes the prescribed
determinant by a fixed sign. Lemma~\ref{lem:completion} with
\(D=D_*\) gives at most \(\varphi(p^e)\le N_*\) pairs of
border classes and a unique corner for fixed lifts. The changes
of bases in that lemma count quotient classes only. All
reductions of representatives here use the integral unipotent
operations described above.

\proofstep{Constant chains}
If \(b_0=1\) or \(u\) is nonintegral, \(B_*\) is cyclic.
The first right interface coordinate is the last component
of \(H^{-1}X_1\) modulo \(\mathcal R\), since \(v=0\) in
the case \(b_0=2\). This functional has order \(p^e\):
for \(b_0=2\) the \((2,2)\) entry of \(H^{-1}\) is
\(-a_0u/(a_0 b_1)\) with unit numerator \(a_0u\).
Hence integrality forces \(X_1=0\) in \(B_*\).
There are at most \((e+1)^l\) chains. A chain with no
strict increase now has all \(X_i=0\). Take their lifts
to be zero. If \(X_+\) is the bottom part of the last
column, its class must generate \(B_*\), by projecting the columns of the unimodular completion onto the last \(b_0\) coordinates. The \((l+1,l+b_0+1)\) entry is the sum of \(Y_l H^{-1}X_+\) and the
last middle pivot times the last right simple entry.
This follows by the same elimination as
\eqref{ax28i:block}. Integrality of this simple entry
therefore forces \(Y_l=0\) in the dual, saving \(N_*\ge p\).
Together the central and border counts are
\(\ll_l(1+e)^{O_l(1)}N_*^{l+1}/p\) in these cyclic cases.

If \(b_0=2\) and \(u=0\), then
\(B_*\simeq\mathcal R/p^{e-1}\oplus\mathcal R/p\).
There are \(\ll_l(1+e)^{O_l(1)}p\) nested chains.
Indeed record the projections to the first summand and
the intersections with the second. A subgroup containing
the second summand is determined by its projection. Before
this happens the subgroups are graphs of homomorphisms
from their projections into the second summand. The last
such graph determines all earlier graphs by restriction
and admits at most \(p\) choices. The saving from a strict
increase cancels this factor \(p\). For a constant chain,
integrality of the first right interface forces \(X_1\)
into the second summand, by the displayed anti-diagonal
\(H\). Thus \(B_1\) is either zero or that summand. Only
two constant chains are possible, also when \(e=1\).
Here the total is \(\ll_l(1+e)^{O_l(1)}N_*^{l+1}\).

Finally \(p^{J_0}=N_*^{l+1}p^{b_0-1}\). These counts and
the unit averages prove the lemma.
\end{proof}

\subsection{Summing the moduli}\label{sec:sum}
\sectionopening{In this subsection, we combine Lemma~\ref{ax28i:local} with
the large sieve of Section~\ref{sec:sieve}. We first prove
the estimate for squarefree indices and then apply
Lemma~\ref{ax28h:gap}.}

\begin{proposition}\label{ax28i:diag}
For \(n\ge9\), \(\mathcal D_n(W)\) holds whenever
\(W\le5n/2-6\).
\end{proposition}
\begin{proof}
It suffices to take \(W=5n/2-6\), as in \eqref{ax28i:param}.
We use the decomposition of Proposition~\ref{ax28h:diag}
and the dyadic notation in \eqref{ax28h:Q}. At any prime
a vanishing end valuation allows removal of the corresponding exterior pivot and its two indices. Indeed the block representatives
extended by the unit pivot remain distinct, and the local
ray count is unchanged, since any ray meeting that index would contribute to that vanishing valuation. At the
bottom remove the first column, and at the top the last.
The remaining unit twists are harmless.

The product of the local polynomial factors is \(\ll_*1\) as before.

\proofstep{One interior cut}
For cuts \(1,2,n-1\) the permutation is
\((n,3,4,\ldots,n-1,2,1)\). Write
\[
 h=g_0 u^{n-3},\qquad b=g_0 v^{n-3},\qquad
 (u,v)=1,\qquad a=dA,\quad (A,hb)=1,
\]
with \(d\) supported on \(hb\). Split \(g_0=g_1g_2\) where
\((g_1,uv)=1\) and \(g_2\) is supported on \(uv\).
Put \(P_1=\prod_{p\mid g_1,\ p\nmid d}p\).
At such a prime delete the indices \((n,1)\).
The remaining permutation interchanges the ends in
dimension \(n-1\), with all remaining valuations
\(e=v_p(g_1)\). The only possible nonunit character
coefficient comes from \(m\) on the right. Hence
Lemma~\ref{ax28i:local} with \(b_0=1\) applies for \(p\nmid m\).
At \(p\mid m\) use the absolute count. Including the isolated
bottom block at primes of \(A\), the normalized arithmetic
factor is bounded by
\[
 \ll_* |K_A(m)|\,\frac{(m,P_1)}{P_1}.
\]
Since \(r\) divides at most \(2X/r\) positive integers below
\(2X\), even if \(r>2X\),
\[
 X^{-1}\sum_{m\asymp X}\frac{(m,P_1)^2}{P_1^2}
 \le \frac2{P_1^2}\sum_{r\mid P_1}r\ll_*1/P_1.
\]
Cauchy's inequality and the complete periods of \(K_A\)
give a total over \(A\) of \(\ll_* \sqrt{Q/(dP_1)}\),
including the uniform real bound. Now
\(dP_1\ge\operatorname{rad}(g_1)\). At fixed \(u,v\)
there are \(\ll_*1\) possible \(g_2\) and for each tuple
\(\ll_*1\) choices of \(d\). Sum the radical weight of \(g_1\)
up to \(\ll_*H/u^{n-3}\) as in \eqref{ax28h:sum}.
The sum over \(u\) converges and
\(v\ll_* Q^{1/(n-3)}\). With the normalization this yields
\begin{equation}\label{ax28i:one}
 \ll_* T^{1-n}H^{1/2}Q^{1/2+1/(n-3)} .
\end{equation}
The other permutation follows from Lemma~\ref{lem:inverse}.

\proofstep{Both interior cuts}
Use \(h=g_0u^{n-4}\), \(k=g_0v^{n-4}\), \((u,v)=1\),
and split \(g_0=g_1g_2\) by the same rule. Use
\(a=dA,b=fB_0\) as in Lemma~\ref{ax28h:local}. Define
\[
 P_2=\prod_{\substack{p\mid g_1\\v_p(df)\le1}}p .
\]
We claim that \eqref{ax28h:factor} holds with \(P_2\)
in place of \(P\). At \(p\mid g_1\) the valuations from
\(c_2\) through \(c_{n-2}\) are all \(e=v_p(g_1)\).
If \(p\nmid df\) remove the two exterior pivots and use
Lemma~\ref{ax28i:local} with \(b_0=1\) in dimension
\(n-2\), with both \(m\) terms absent. If \(v_p(d)=1\)
and \(p\nmid f\), delete the indices \((1,n)\).
The remaining permutation has the lower \(2\times2\) block
of Lemma~\ref{ax28i:local} with \(l=n-4\).
The right \(m\) term has disappeared. The coefficient of
\(m\) is the left bottom coordinate up to a unit. For a
fixed frequency of denominator \(1\) or \(p\) the bound
\eqref{ax28i:prescribed} gives \(p^{-1}\) or \(p^{-2}\),
respectively, up to polynomial factors.

Inversion
interchanges this case with \(v_p(f)=1\), \(p\nmid d\).
This proves the extra factor \(1/p\) in every case of
\(P_2\), in addition to the reciprocal frequency denominator.

At all other primes of \(hk\) use just the equal distribution
of numerators in Lemma~\ref{ax28h:local} and the absolute
count. As in Lemma~\ref{ax28h:local}, we discard any
further cancellation at primes of \(uv\) in this proposition. The expansions outside \(hk\) are unchanged.

The proof of Lemma~\ref{ax28h:sieve} before its final
relaxation bounds each box by
\[
 \ll_*\frac1{P_2}\left(
       \sqrt{Q/f}+\frac{Q}{T^{(n-2)/2}d\sqrt f}\right).
\]
One may interchange \(d\) and \(f\) here by summing the
\(B_0\) frequencies first. The opposite factor is then
common, the separation uses \(S/f\) in place of \(R/d\),
and \(R S^2/\min(R,S)\ll_* Q^2\). Choose the orientation
with the larger of \(d,f\) under the first square root.
Relax the second term only after this choice. The result is
\begin{equation}\label{ax28i:box}
 \ll_* \frac{\sqrt Q}{P_2\sqrt{\max(d,f)}}
       +\frac{Q}{T^{(n-2)/2}P_2\sqrt{df}} .
\end{equation}
For the first denominator, use
\(\sqrt{\max(d,f)}\ge(df)^{1/4}\). For each \(p\mid g_1\)
either \(p\mid P_2\) or \(p^2\mid df\). Thus the two
denominators after removing the power of \(T\) are at least
\(\operatorname{rad}(g_1)^{1/2}\) and
\(\operatorname{rad}(g_1)\), respectively.

We have \(g_1\ll_*H/\max(u,v)^{n-4}\). In the first
term the double sum over \(u,v\) converges after summing over
\(g_1\) because \((n-4)/2>2\). In the second use
\[
 \sum_{j\le V}\operatorname{rad}(j)^{-1}
 \le V^\epsilon
 \prod_p\left(1+\frac{p^{-1-\epsilon}}{1-p^{-\epsilon}}\right)
 \ll_\epsilon V^\epsilon .
\]
Count all \(u,v\ll_* H^{1/(n-4)}\) in this term.
The number of choices of \(g_2,d,f\) is \(\ll_*1\) by the supported
integer estimate of Section~\ref{ax28h:quarter}.
Consequently the two normalized contributions are at most
\begin{equation}
 \ll_* T^{1-n}\sqrt{QH}
       +T^{1-n-(n-2)/2}QH^{2/(n-4)} .
\end{equation}
With \(q=n-3+s=3n/2-5\) their exponents are \(-5/2\) and
\(-2\). The exponent in \eqref{ax28i:one} is
\(-5/2+q/(n-3)=-1-1/(2(n-3))\). These are strict
savings. The shorter dyadic ranges and the cell with
only the end cuts are treated exactly as in
Proposition~\ref{ax28h:diag}. Summing the boxes proves
the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ax28i:main}]
Since \(n-3/2<\beta<2(n-2)\), restricting the nonnegative
sum of Proposition~\ref{ax28i:diag} to \(m\le T^{2b}\)
for \(n-3/2<b<\beta\) gives the hypothesis of
Lemma~\ref{ax28h:gap}. Apply Lemma~\ref{lem:rescale}
with \(c=\beta/(n-3/2)\). The checks in
Section~\ref{sec:inversion} cover the other terms and
passage to the tilted measure. The support reduction,
pointwise bound \eqref{ax28h:point} and Cauchy inequality
in Theorem~\ref{ax28h:main} therefore give
\eqref{ax28i:finite} and the stated smaller loss.
Now \(L'/(2n)=(n-1)/(5n-12)\to1/5\), which proves
\eqref{ax28i:rate}.
\end{proof}

\section{The variance estimate for each degree above four}\label{ax28j:merged}
\sectionopening{In this section, we retain the dependence on the prime divisors
of the interior moduli in Section~\ref{sec:sum}. The cases
\(n=5,6\) require a separate analysis of the possible cuts.
We also give the convolution formula used to obtain the
numerical bounds in Theorem~\ref{ax28j:table}.}

We use the localized trace estimates of
\cite[(4.1)--(4.5), Lemma 5.2 and Section 5.3]{C} as in
Section~\ref{ax28h:quarter}. The spectral estimates of
\cite[Sections 7.1--7.3]{C} enter through
Lemma~\ref{ax28h:gap}. We apply Lemma~\ref{lem:rescale}
to the measure in \cite[(13.5)--(13.7)]{C}.

\begin{theorem}[The range in each degree]\label{ax28j:end}
For \(n\ge5\) put
\begin{equation}\label{ax28j:params}
 s_n=
 \begin{cases}
  3/2&n=5,\\
  5/4&n=6,\\
  \min\{n-5,(n+2)(n-4)/(2(n-3))\}&n\ge7,
 \end{cases}
 \qquad \beta_n=n-2+s_n/2 .
\end{equation}
The estimate \(\mathcal D_n(2(n-2)+s)\) holds
for every fixed \(0<s<s_n\). For the limiting law at
\(\alpha=n-3/2\) the signed logarithmic measure vanishes
on \([1,\beta_n/\alpha)\) almost surely. In particular one
may replace \(L\) by \(L_n=n(n-1)/(2\beta_n)\) in
Lemma~\ref{ax28g:major} and in the distinct bound
\eqref{ax28g:transfer}, using \(\rho_D(L_n)\) for the lower
bound on \(\mathsf d\).
\end{theorem}
\begin{proof}
We use the notation of Proposition~\ref{ax28i:diag}.
For \(n\ge7\) the strict inequality \(s<n-5\) excludes
the cuts from \(3\) to \(n-3\). With one interior cut we
strengthen \eqref{ax28i:one}. At \(p\mid g_1\) with
\(v_p(d)=1\) the permutation itself has the form of
Lemma~\ref{ax28i:local} with \(b_0=2\) and \(l=n-3\).

If \(p\nmid m\), the rightmost simple coefficient is a unit.
Sum \eqref{ax28i:prescribed} over the one integral
frequency and the \(p-1\) nonintegral ones after restoring
the omitted character. The normalized bound is
\(\ll_*1/p\) locally, with the polynomial losses of the
lemma. If \(p\nmid d\) the same saving holds by removing
the pivot at \((n,1)\) as before. Put
\(P_3=\prod_{p\mid g_1,\,v_p(d)\le1}p\). At \(p\mid m\)
we allow the absolute count. For the remaining factor
\(K_A(m)\) use the Kloosterman sum estimate
\cite[Corollary~11.12]{IK} with a unit coefficient, as in
\cite[Section 4]{C}.
Indeed at each prime power of \(A\) the bottom block has
a unit linear coefficient and a unit times \(m\) in the
inverse term. Thus \(|K_A(m)|\ll_* A^{-1/2}\) pointwise.
The mean of \((m,P_3)/P_3\) is \(\ll_*1/P_3\) by summing over
divisors. Now \(\sqrt d\,P_3\ge\operatorname{rad}(g_1)\),
so the sum over \(g_1\) is \(\ll_*1\). Counting \(u\) and
\(v\) trivially would lose an extra factor. Instead retain
the restriction \(u\ll_* H^{1/(n-3)}\) as well as
\(v\ll_*Q^{1/(n-3)}\). This gives
\begin{equation}\label{ax28j:one}
 \ll_* T^{1-n} Q^{1/2}(HQ)^{1/(n-3)} .
\end{equation}
Its exponent \(1-n+q/2+(s+q)/(n-3)\) is negative:
for \(7\le n\le10\) substitution of \(s=n-5\) gives
\(-4/(n-3)\), and for \(n\ge11\) substitution of
\(s=(n+2)(n-4)/(2(n-3))\) gives a strictly negative value
since that endpoint is smaller than \(n-5\).

For two interior cuts retain also the primes of \(uv\).
If \(p\mid uv\) and \(p\nmid df\), the residual permutation
after both removals interchanges the ends in dimension
\(n-2\), with a possibly nonconstant arithmetic progression
of valuations. Both characters have unit coefficients.
We recall why the proof of \cite[(4.6)]{C} saves \(p\)
also in this case. In dimension \(N\ge4\) reverse the progression
by inverse transpose and reversal if necessary, so its difference
is \(\delta_0\ge0\). In the notation of \cite[Theorem 2 and (1.8)]{BM}
used in \cite[Section 4.3]{C} the exponents satisfy
\[
 r_j=\sum_{i\ge j}a_i+\sum_{2\le i\le j}b_i,\qquad
 b_j=a_{j-1}+\delta_0\quad(2\le j<N).
\]
There are polynomially many choices in \(1+\sum r_j\). For
\(\delta_0=0\) use the constant case in Lemma~\ref{ax28h:local}.
Suppose \(\delta_0>0\). If \(a_1>0\), the complete sum in
\(u_1\) has an inverse term of order \(a_1\) and a linear term
of order \(a_2\) when \(a_2>0\). At least one coefficient is
primitive at order \(\max(a_1,a_2)\). For order at least two
the Weil bound saves \(p\) up to a divisor factor. At order one
sum also over \(v_2\), independently with the other variables
fixed. Its linear term is primitive of order \(1+\delta_0\),
and the inverse term has order at most \(a_2+\delta_0\).
Each sum saves at least \(\sqrt p\) up to constants.

If the first positive \(a_j\) has \(j>1\), the unrestricted
sum in \(u_{j-1}\) vanishes by its primitive linear coefficient.
When \(j=N-1\) the additional numerator is divisible by
\(p^{\delta_0}\), so primitivity persists. If every \(a_j=0\)
the phase, with unit coefficients and \(v_N=1\), is
\[
 p^{-\delta_0}\left(\psi'_1v_2+
       \sum_{j=2}^{N-1}\psi_j v_{j+1}\bar v_j\right).
\]
Sum in \(v_2\) for \(\delta_0\ge2\). At order one the two
nonadjacent variables \(v_2,v_{N-1}\) suffice for \(N\ge5\).
For \(N=4\), needed below, the substitution
\(x=\psi'_1v_2,\ y=\psi_2v_3/v_2\) gives
\(x+y+\psi'_1\psi_2\psi_3/(xy)\) modulo \(p\), with complete
sum bounded by \(3p\) as in \cite[Section 4.3]{C}.
All savings are relative to the unrestricted count, including
repetitions. This proves the required uniform estimate.

Thus in \eqref{ax28i:box} we
may include these primes in \(P_2\). At a prime of \(uv\)
dividing \(df\) we use just the absolute count grouped
by denominator, so the two denominators in that estimate
are now bounded below by
\[
 \operatorname{rad}(g_1)^{1/2}\operatorname{rad}(uv)^{1/4},
 \qquad\operatorname{rad}(g_1)\operatorname{rad}(uv)^{1/2}.
\]
For \(0<a<1\), \(\sum_{j\le V}\operatorname{rad}(j)^{-a}
\ll_\epsilon V^{1-a+\epsilon}\) by the Euler product
used for \eqref{ax28h:sum}. Since \((u,v)=1\), on a dyadic
range \(\max(u,v)\asymp D\) the first sum after summing \(g_1\)
is \(\ll_*H^{1/2}D^{3/2-(n-4)/2}\). The exponent of \(D\)
is nonpositive for \(n\ge7\). The second is \(\ll_*D\).
Together they give
\begin{equation}
 \ll_* T^{1-n}\sqrt{QH}
       +T^{1-n-(n-2)/2} Q H^{1/(n-4)} .
\end{equation}
Their exponents are \(s-(n+1)/2\) and
\(s(1+1/(n-4))-n/2-1\), both negative. The second
vanishes at the rational endpoint in \eqref{ax28j:params}.

\proofstep{Degrees five and six}
With both cuts \(2,n-2\) present the same derivative
and sieve proof holds even if cut three in degree six
is also present. The end rays are still disjoint and
\((w(1),w(2))=(n,n-1)\). Fix the entire
interior tuple before summing either end. Write \(D_*'\)
for the product of the moduli at the interior cuts only.
Noncut valuations are determined by interpolation.
Factor the ends as before, with \(d,f\) supported on \(D_*'\).

When \(v_p(D_*')=1\) and \(p\nmid df\), linear interpolation
forces the active cut to have adjacent neighbors among
the cuts. Hence there is one active ray of order one.
After removing the two unit ends both characters are
primitive there even for \(p\mid m\). The rank-two
calculation in \cite[Section 5.3, following (5.2)]{C} saves
\(p^{1/2}\) up to a constant, with no frequency of \(m\).
Use this factor in place of \(p\) in \(P_2\). At all other
primes take absolute counts grouped by denominator.
If \(v_p(D_*')=1\) and \(p\mid df\) then \((df)^{1/4}\)
and \((df)^{1/2}\) save \(p^{1/4}\) and \(p^{1/2}\) in the
two terms. Thus the two weights in \eqref{ax28i:box}
are at most \(\ll_* \prod_{p\Vert D_*'}p^{-a}\), with
\(a=1/4,1/2\) respectively.

If the interior cut bounds are \(H_i\) with product \(V\),
the sum of this weight is \(\ll_* V^{1-a}\). Indeed insert
\((V/D_*')^{1-a+\epsilon}\) with the harmless localization
loss and enlarge to all tuples. The local terms of total
order one are \(O_n(p^{-1-\epsilon})\), and the higher
orders contribute \(O_{n,\epsilon}(p^{-2(1-a+\epsilon)})\).
The number of admissible pairs \(d,f\) is again \(\ll_*1\).
Consequently the bound is
\[
 \ll_* T^{1-n}\left(Q^{1/2} V^{3/4}
                +T^{-(n-2)/2}Q V^{1/2}\right).
\]
For \(n=5\) use \(V\ll_*T^{2s}\), giving exponents
\(-3+2s,-7/2+2s\). For \(n=6\) use
\(V\ll_*T^{2s+\max(0,s-1)}\) since the possible third
cut modulus is \(\ll_* X/T^9\). Both powers are strictly
negative even at \(s=5/4\).

With only one interior cut in degree five take \(h=g_0u^2\),
\(b=g_0v^2\). At primes of \(hb\) not dividing \(d\) remove
the bottom end. The four-dimensional middle transposition
has linearly interpolated valuations. Use \cite[Section 4]{C}
at \(p\nmid m\), as above. The Cauchy estimate of
\eqref{ax28i:one} now has
\(P_1=\prod_{p\mid hb,\,p\nmid d}p\). We can keep
\(\operatorname{rad}(g_1v)^{-1/2}\) since \((g_1,v)=1\).
The sum over \(g_1\) is \(\ll_* H^{1/2}/u\),
the sum over \(u\) is logarithmic and the sum over \(v\) is \(\ll_*Q^{1/4}\). The result
\(T^{1-n}H^{1/2}Q^{3/4}\) has negative exponent.
In degree six with at least one of \(2,4\) absent, we apply
the summation argument of \cite[Section 5.3, after (5.2)]{C}.
For fixed \(m\) insert \(\prod_{i\ {\rm cut}}c_i^{-1/2-\epsilon}\)
in the absolute arithmetic sum. At \(p\nmid m\) let \(R\)
be the sum of valuations at the cuts. For \(R=1\) integrality
of interpolation forces adjacent neighbors on both sides of the
unique positive cut. The single ray contributes a normalized
\(O(p^{-1/2})\) by the inverse phase calculation above. For
\(R\ge2\) the normalized absolute count is polynomial in \(1+R\)
by \cite[(5.2)]{C}, and the number of choices is polynomial as
well. The weighted local factor is \(1+O_\epsilon(p^{-1-\epsilon})\).
For \(p\mid m\), the absolute estimate alone gives a bounded
local series by interpolation, and these factors have product
\(\ll_*1\). Removing the weights takes the square root of the
product of the cut bounds, up to the losses in \(\ll_*\).
The two ends give \(Q\), at most one of cuts \(2,4\) gives
\(T^{s/2}\), and cut three gives at most \(T^{\max(0,s-1)/2}\).
The two spanning trees in \cite[Section 5.2]{C} still apply:
the end cuts and an interior cut suffice, and the targets have
logarithms \(O_n(\log T)\). Hence the bound is
\(\ll_* T^{-5}Q T^{(s+\max(0,s-1))/2}\) with exponent at
most \(-5/2+2s\) when \(s\ge1\), and \(-2+3s/2\) otherwise.
The cell with no interior cut is already covered.
This proves the required mean estimate in all cases.

For \(\alpha<b<\beta_n\) choose \(s=2b-2(n-2)<s_n\).
The diagonal estimate just proved has \(W=2b\).
As \(\beta_n<2(n-2)\), Lemma~\ref{ax28h:gap} applies.
The absence of an atom at one in \cite[Section 13]{C}
allows us to apply Lemma~\ref{lem:rescale} with
\(c_n=\beta_n/\alpha\).
For completeness the positive expansion of the rescaled summatory function follows by multiplying the Laplace transform of
the Dickman function by the exponential of the transform
of the rescaled positive measure \(\mathsf m_1\).
Indeed \(t\rho_D'(t)=-\rho_D(t-1)\) for \(t>1\), with
\(\rho_D=1\) on \([0,1]\) and zero to the left, gives
\[
 \int_0^\infty e^{-xt}\rho_D(t)\,dt
 =x^{-1}\exp\left(-\int_1^\infty e^{-xt}\frac{dt}t\right)
 \quad(x>0)
\]
by differentiation and the normalization at infinity.
The product is \(Z(x/c_n)/x\). By uniqueness and right
continuity, at \(L_n\) the summatory function therefore gives
\begin{equation}\label{eq:rescaled}
 \mathsf d=\sum_{j\ge0}\frac1{j!}
     \int \rho_D(L_n-t)\,\mathsf m_1^{*j}(dt)
 \ge\rho_D(L_n),
\end{equation}
where the zeroth convolution is the unit atom at zero.
Only finitely many terms contribute on any compact set.
The upper majorant uses the same support and logarithm,
hence applies with \(L_n\). This proves the theorem.
\end{proof}

\section{Averaging both end moduli}
\label{ax28k:both}

\sectionopening{In this section, we improve the coefficient \(1/5\) in
Theorem~\ref{ax28i:main} to \(3/16\). The additional estimate
comes from summing both end moduli before taking absolute values.}

We separate the estimate for the variance from the estimate for
the zeros. Section~\ref{sec:short-rate} uses only frequencies
\(|u|<1\) in the explicit formula. Section~\ref{ax28j:finite}
retains the longer range of Lemma~\ref{ax28g:energy} for the
explicit percentages. For the distinct count alone,
Sections~\ref{un:analytic} and~\ref{un:moment} give a stronger
asymptotic bound without any variance estimate.

For \(h=k=d=f=1\) the second term in \eqref{ax28i:box},
after normalization, is

\[
 T^{1-n-(n-2)/2}Q=T^{s-n/2-1}
 \quad\text{at }X=T^{2(n-2)+s}.
\]
Thus an improvement in the summation over common prime
divisors alone does not suffice. Lemma~\ref{ax28k:sieve}
applies the large sieve to both end moduli.

For the geometric estimate we use the localized identity
\cite[(4.1)]{C}, the real integral of \cite[Lemma 5.2]{C}
and the local classes of \cite[Section 5.3]{C}, as in
Sections~\ref{ax28h:quarter}--\ref{ax28j:merged}.
The proof for zeros uses the spectral majorization of
\cite[Section 7.1]{C}, the prime and hook bounds
\cite[(7.11)--(7.12)]{C}, and the zero count and explicit
formula \cite[(9.2) and (9.7)]{C}. For the change of
weights we use the convergence and measure identities of
\cite[Section 12.3, Lemma 13.1 and (13.5)--(13.7)]{C}.

\begin{theorem}[Two end moduli]\label{ax28k:main}
For \(n\ge11\) put
\begin{equation}
 s_*=\min\left\{n-5,\frac{2n(n-4)}{3n-8}\right\},\quad
 W=2(n-2)+s,\quad L_*=\frac{n(n-1)}{2(n-2)+s_*}.
\end{equation}
For each fixed \(0<s<s_*\), sufficiently small localization exponent and
some \(\eta>0\) one has
\begin{equation}\label{ax28k:target}
 T^{1-n}\sum_{\substack{m\le T^W\\m\ {\rm squarefree}}}
 \frac{|\mathcal O_m|}{m}\ll T^{-\eta}.
\end{equation}
The conclusions of Theorem~\ref{ax28j:end} hold with
\(s_*\) in place of \(s_n\). Consequently, as \(n\to\infty\) after the height limit,
\begin{equation}\label{ax28k:rate}
 -\log\kappa_n^{\rm d}\le \frac{L_*}{2}
       +O(L_*^{1/3})=\frac{3n}{16}+O(n^{1/3}).
\end{equation}
\end{theorem}

We keep \(Q=X/T^{n-1}\), \(H=X/T^{2(n-2)}\), \(X\le T^W\)
on the long dyadic ranges, with \(H\ge1\). Since \(W<3(n-3)\),
the cut analysis in Section~\ref{ax28h:quarter} applies.
The only new case is that of both interior cuts.
For \(n=11\), the earlier endpoint in Theorem~\ref{ax28j:end} is \(91/16\).
The second large sieve gives the constraint \(154/25\),
so the restriction \(s<6\) from the cuts now determines the range.
Use the notation
\[
 h=g_0u^{n-4},\quad k=g_0v^{n-4},\quad (u,v)=1,\quad
 g_0=g_1g_2,\quad (g_1,uv)=1,\quad
 p\mid g_2\ \Longrightarrow\ p\mid uv .
\]
Write the end moduli as \(a=dA\asymp R\), \(b=fB_0\asymp S\),
where \(d,f\) are supported on \(hk\) and \((AB_0,hk)=1\).
We leave the order of the two ends open.
Put
\[
 P=\prod_{\substack{p\mid g_1\\v_p(df)\le1}}p,\qquad
 J=\prod_{\substack{p\mid g_1\\v_p(df)\ge2}}p .
\]
In particular \(J^2\mid df\) and \(PJ=\operatorname{rad}(g_1)\).
For fixed \(h,k,d,f\), the middle moduli are
\[
 c_{2+i}=g_0u^{n-4-i}v^i \qquad(0\le i\le n-4).
\]
The compatibility equations \cite[(3.9)]{C} involve only this list
and the fixed signs. Hence, once a sign choice is admissible, the
two sets of integers \(A,B_0\) in a box are independent of each
other and of \(m\). We take the outer bounds for the whole dyadic
interval as in Section~\ref{sec:cells}, leaving the exact real
support in \(I_c(m)\).

\subsection{Dependence on units and the zero frequency}\label{sec:units}
\sectionopening{In this subsection, we refine Lemma~\ref{ax28h:local} at the
primes dividing \(J\). We distinguish cancellation between two
nonintegral residues from the case of two integral residues.
The distinction is needed in Section~\ref{sec:double}.}

\begin{lemma}[The zero frequency]\label{ax28k:local}
In \eqref{ax28h:factor}, for \(\ell\mid[d,f]\), put
\[
 E_\ell=\prod_{\substack{p\mid J,\ p\Vert g_1\\p\nmid\ell}}p .
\]
One may take
\begin{equation}\label{ax28k:coeff}
 |z_{A,B_0,\ell,j}|\ll_*\frac1{P E_\ell\ell},
 \qquad E_\ell\sqrt{\ell}\gg_* J/\sqrt H .
\end{equation}
At fixed \(A\) these coefficients depend on \(B_0\) only
modulo \([k,f]\). At fixed \(B_0\) they depend on \(A\) only
modulo \([h,d]\).
\end{lemma}
\begin{proof}
\proofstep{The individual Fourier coefficients}
For \(p\mid hk\) let \(\mathscr C_p\) be the set of local classes with
the actual signed pivots. Write their phases as
\(\psi_p(m\gamma_p+\theta_p)\), where \(\psi_p\) has kernel
\(\mathcal R=\mathbb Z_p\) and \(\gamma_p\) is the signed sum of
\(U_{n-1,n}\) and \(x_{n-1,n}\), modulo \(\mathcal R\). Choose the
local characters so that their product on rational arguments is
\(e(\cdot)\). Put \(N_p=\sum_i v_p(c_i)\). We take
\[
 z_{A,B_0,\ell,j}
 =\prod_{p\mid hk}\left(
 p^{-N_p}\!\!\sum_{\substack{C\in\mathscr C_p\\
                \gamma_p(C)\equiv j/\ell\bmod\mathcal R}}\psi_p(\theta_p(C))
                   \right).
\]
Indeed the denominator of \(\gamma_p\) divides the local part
of \([d,f]\). For fixed \(\ell\) the primary components of
\(j/\ell\) prescribe these residues uniquely. The primitive
expansions at the other primes have already been taken out in
\eqref{ax28h:factor}. This choice is made before any restriction
to squarefree \(m\).

\proofstep{Changes of unit}
At a prime of \(hk\), multiplying
\(b\) by a unit \(\lambda\) multiplies the first two pivots by \(\lambda^{-1},\lambda\). Left multiplication by
this diagonal change gives an isomorphism on local classes,
conjugating the left unipotent and leaving the right one
unchanged. In fact
\[
 (U_{12},U_{23})\longmapsto(\lambda^{-2}U_{12},\lambda U_{23}),
\]
with all other simple entries fixed. Their denominators divide \(b,k\) locally.
To see this, at any cut \(i\) let \(I=\{n-i,n-i+2,\ldots,n\}\)
and \(J'=\{1,\ldots,i\}\). For \(G=Uc^*wx\) expansion along
the pivots gives
\[
 \det G_{I,J'}=\pm c_i U_{n-i,n-i+1}.
\]

Integrality proves the claim. If \(B'_0\equiv B_0\bmod[k,f]\),
then \(\lambda=B'_0/B_0\) is a local unit with
\(v_p(\lambda-1)\ge\max(v_p(k),v_p(f))\). This also bounds
\(v_p(\lambda^{-2}-1)\) from below, so the differences of both
entries are integral. At the other end multiplication of \(a\)
by \(\lambda\) gives the last two pivot multipliers
\(\lambda^{-1},\lambda\), hence
\[
 (U_{n-1,n},U_{n-2,n-1})\longmapsto
 (\lambda^{-2}U_{n-1,n},\lambda U_{n-2,n-1}).
\]
Their denominators divide \(a,h\), so the same proof uses \([h,d]\).
Thus changing either factor coprime to \(hk\) within its indicated
residue class preserves the phases, including the
coefficient of \(m\) modulo \(\mathbb Z_p\). Outside \(hk\)
we have already extracted the two independent sums.
This proves the residue assertions.

\proofstep{The local saving}
For \(p\mid P\), the two cases in the proof of
Proposition~\ref{ax28i:diag} give a factor \(p^{-1-v_p(\ell)}\)
up to a polynomial in \(1+N_p\). At the other primes the
unit action of Lemma~\ref{ax28h:local} gives
\(1/\varphi(p^{v_p(\ell)})\) times the normalized absolute count.
These bounds multiply to \(\ll_*1/(P\ell)\).
For the extra factor take \(p\mid E_\ell\). All intermediate
valuations equal one and \(\gamma_p=0\bmod\mathcal R\).

Suppose one of the two coordinates of \(\gamma_p\) is nonintegral.
The two then have a common exact denominator \(p^t\), \(t>0\).
On the set of all classes with these two orders fixed, the
two unit ratios in Lemma~\ref{ax28h:local} act independently
on the numerators. In particular, fixing the second numerator,
exactly \(1/\varphi(p^t)\) of the classes in any nonempty such
set have cancelling residues. Summing the absolute counts over
the orders therefore gives the additional factor
\(1/(p-1)\ll1/p\) by \cite[(5.2)]{C}.

Suppose both coordinates are integral. Put \(r=v_p(d)\)
and \(r'=v_p(f)\). The bottom left block in the proof
of Lemma~\ref{ax28i:local} now has \(v_p(a_0)=r\),
\(v_p(b_1)=1-r\), since \(v_p(h)=1\). In that notation
\(a_0v\) and \(u\) are integral, so \(b_1+a_0uv\) integral
forces \(r\le1\). Apply the same argument to the inverse
as in Section~\ref{sec:inversion}, using \(v_p(k)=1\).
Thus \(r'\le1\). Since \(p\mid J\), necessarily \(r=r'=1\).
In the unit action of Lemma~\ref{ax28h:local}, take only
the last diagonal entry equal to a variable unit \(t\), with
all others one. It sends
\((U_{n-1,n},x_{12})\) to \((t^{-1}U_{n-1,n},t x_{12})\).
Varying only the first entry instead sends
\((U_{12},x_{n-1,n})\) to \((tU_{12},t^{-1}x_{n-1,n})\).
These follow from \(w(n)=1,w(1)=n\), and each action fixes
all other simple entries. Both preserve the integral conditions
on the two \(m\) coordinates. If \(x_{12}\) is nonintegral,
average by the first action. Its order is exactly one since the
\((n,2)\) entry of \(G\) equals \(\pm a x_{12}\) and \(v_p(a)=1\). The
other affected entry is integral. Thus the average of the
varying phase is \(-1/(p-1)\) by summing a nontrivial character
over \(\mathbb F_p^\times\). If \(x_{12}\) is integral and
\(U_{12}\) is not, the second action works identically with
\(v_p(b)=1\). The subsets being averaged are invariant under
their respective actions.

It remains to bound the count when the four exterior
simple entries are integral. Set all four equal to zero
by integral elementary additions on the left and on the right.
Indeed simple entries add under multiplication in the upper
unipotent group, and both exterior simple roots on the right
are inversions of \(w\). Let \(l=n-4\)
and restrict to the index sets \(\{3,\ldots,n\}\) and \(\{1,\ldots,n-2\}\). The
resulting \((n-2)\) by \((n-2)\) matrix \(D_*\) has exactly
the form \eqref{ax28i:block}, with \(H\) there an
anti-diagonal two by two matrix of determinant of
valuation one. We give a direct count here, since no condition on the
middle simple characters is available. Denote this bottom block by
\(H_p=\left(\begin{smallmatrix}0&\epsilon\\p\epsilon'&0
\end{smallmatrix}\right)\), where \(\epsilon,\epsilon'\in\mathcal R^\times\).
As in \eqref{ax28i:block} write
\[
 D_*=\begin{pmatrix}Y&L+YH_p^{-1}X\\ H_p&X\end{pmatrix}.
\]
Here \(L\) is upper triangular with fixed unit diagonal entries.
By adding integral multiples of the first two columns to the
middle columns, reduce each column of \(X\) to \((0,x_j)^t\)
with \(x_j\) in a fixed set of lifts of \(\mathbb F_p\).
Reduce the strict upper entries of \(L\) modulo \(\mathcal R\)
by the middle left operations of Lemma~\ref{ax28i:local}.
Finally left multiplication permits \(Y\mapsto Y+CH_p\)
for arbitrary \(C\in M_{l,2}(\mathcal R)\). Reduce \(r_i(Y)\) to \((y_i,0)\)
with the same choice of lifts. This last operation leaves \(L\)
unchanged. The right operations are inversions, and all these
operations preserve the four zero entries of the unipotents.

The correction in position \((i,j)\) is \(y_i x_j/(p\epsilon')\).
Thus integrality determines the reduced entries of \(L\) above
the diagonal and requires
\[
 y_i x_j=0\quad\text{in }\mathbb F_p\qquad(i\ge j).
\]
If all \(x_j=0\) there are at most \(p^l\) choices. If the first
nonzero \(x_j\) is at \(j=t\), then \(y_i=0\) for \(i\ge t\).
There are at most \((p-1)p^{l-t}p^{t-1}\) choices in this case.
This gives at most \(p^l+l(p-1)p^{l-1}\) reduced central matrices.

For each central matrix reduce the columns of \(X_+\) modulo \(D_*\mathcal R^{n-2}\) and the components \(r_i(Y_+)\) modulo \(\mathcal R^{1\times(n-2)}D_*\) independently. These operations are available
because the top two indices can receive arbitrary integral
multiples of the lower ones on the left, and each of the last
two columns can receive arbitrary multiples of the earlier
ones on the right. All these right roots are inversions, and
none of the operations uses an exterior simple root. In block notation
write the full matrix as
\[
 \begin{pmatrix}Y_+&C_++Y_+D_*^{-1}X_+\\D_*&X_+\end{pmatrix}.
\]
The Schur complement \(C_+\) is exactly the top-right
pivot block, since the two simple entries within this
block have been set to zero. Its nonzero entries are,
up to signs, \(1/b,b/k\). Thus \(p C_+\) has rank one
modulo \(p\). The determinant of \(D_*\) has valuation one.
In Smith coordinates only its one nonunit elementary
divisor contributes to \(pY_+D_*^{-1}X_+\) modulo \(p\).

To make the count explicit, choose
\(U,V\in\mathrm{GL}_{n-2}(\mathcal R)\) with
\(UD_*V=\operatorname{diag}(1,\ldots,1,p)\).
Let \(\xi\) be the last column of \(Y_+V\) and \(\zeta\)
the last line of \(UX_+\), both reduced modulo \(p\).
These are coordinates on the two border quotients since
all other elementary divisors are units. In particular
\[
 pY_+D_*^{-1}X_+\equiv\xi\zeta\pmod p,\qquad
 \xi\zeta=-pC_+\bmod p.
\]
The second equality is equivalent to integrality of the
corner, since its entries lie in \(p^{-1}\mathcal R\).
Choose one factorization \(\xi_0\zeta_0=-pC_+\bmod p\).
Its column space is the line generated by \(\xi_0\), so
\(\xi=t\xi_0\) for a unique \(t\in\mathbb F_p^\times\).
Then \(\zeta=t^{-1}\zeta_0\). This gives exactly \(p-1\)
solutions of the residue equation, hence at most \(p-1\)
admissible borders for fixed \(D_*\). Once the reduced
lifts are chosen, the corner is forced.
Here \(N_p=1+(n-3)+1=l+3\), so the normalized count is at most
\[
 p^{-l-3}(p-1)\big(p^l+l(p-1)p^{l-1}\big)\ll_l p^{-2}
\]
in this case. Together the three cases give \(O_n(1/p)\)
up to the polynomial in \(1+N_p\). The product of all the
polynomial factors and fixed constants at the active primes
is \(\ll_*1\) by the divisor bound. This proves the first
inequality in \eqref{ax28k:coeff}.

Finally \(J_2=\prod_{p\mid J,\ p^2\mid g_1}p\) satisfies
\(JJ_2\mid g_1\). Since \(J/J_2\mid E_\ell\ell\),
\(E_\ell\sqrt\ell\ge\sqrt{J/J_2}\ge J/\sqrt{g_1}\).
Use \(g_1\ll_*H\).
\end{proof}

\subsection{Variation in the end moduli}\label{sec:variation}
\sectionopening{In this subsection, we extend Lemma~\ref{ax28h:real} to mixed
derivatives in \(m\) and one end modulus. The estimate permits
partial summation in Section~\ref{sec:double}.}

Write \(\partial_t^*=t\,\partial/\partial t\). For the real
integral alone, extend \(a,b\) to positive real variables,
holding the other moduli fixed. This preserves the matching
conditions since each end consists of singleton blocks.
\begin{lemma}[Mixed derivatives]\label{ax28k:real}
For \(w=(n,n-1,3,\ldots,n-2,2,1)\) set
\[
 Z_a=T(1+Q/R+H/h),\qquad Z_b=T(1+Q/S+H/k).
\]
For \(t=a,b\) and \(i,j\in\{0,1\}\) one has, uniformly on the indicated intervals,
\begin{equation}\label{ax28k:var}
 |(\partial_m^*)^i(\partial_t^*)^j I_c(m)|
 \ll_* Y^i Z_t^j ,
 \qquad Y=1+TQ/\min(R,S).
\end{equation}
\end{lemma}
\begin{proof}
Use \(G=BwDV\) and the volumes \(F_i\) of
Lemma~\ref{ax28h:real}. Comparison of the bottom products
at the four cuts gives
\[
 F_1\ll_*Q/R,\quad F_2\ll_*H/h,\qquad
 F_{n-1}\ll_*Q/S,\quad F_{n-2}\ll_*H/k .
\]
Indeed for a cut \(i\) the target volume is
\(m(D_{n-i+1}\cdots D_n)/(c_iD_1\cdots D_i)\).
All \(y_j\) lie between \(T^{1-O_n(\delta)}\) and
\(T^{1+O_n(\delta)}\) on the enlarged support.

The change \(a\mapsto\lambda a\) sends \(G\) to \(\operatorname{diag}(I_{n-2},\lambda^{-1},\lambda)G\) and preserves the input character. The two affected coordinates of
the output character are the last two simple entries.
Put \(v_j=r_{n+1-j}(wV)\) for \(1\le j\le3\). Thus \((v_1,v_2,v_3)=(r_1(V),r_2(V),r_{n-2}(V))\). For \(i=1,2\) let \(v_{i+1}^\perp\)
be the residual after orthogonal projection away from the
span of \(v_1,\ldots,v_i\). The absolute value of the corresponding
simple entry divided by the ratio of the new Iwasawa
length to the preceding length is at most
\[
 \frac{\|v_{i+1}\|}{\|v_{i+1}^\perp\|}
 =\frac{\|v_{i+1}\|F_i}{F_{i+1}}\le F_i .
\]
The first bound follows by taking the component along the
preceding unit vector. Diagonal factors cancel. The last bound
uses the minors with columns \(1,\ldots,i\) and one further
column, since \((v_{i+1})_j=0\) for \(1\le j\le i\).
In detail, the minor using columns \(1,\ldots,i,j\)
for \(j>i\) equals \((v_{i+1})_j\) up to sign, since the first
\(i\) columns of the first \(i\) vectors form a unitriangular
matrix. Summing their squares proves \(F_{i+1}\ge\|v_{i+1}\|\).
Each ratio of lengths is \(\ll_*T\). Thus the derivative of
the character is \(\ll_*Z_a\). For \(b\) use the reversed
inverse transpose as in Lemma~\ref{ax28h:real}. Its unscaled
matrix is \(w(J_0V^{-t}J_0)\), with \(J_0\) the reversal matrix,
since \(J_0wJ_0=w\). The first two bottom volumes are now
\(F_{n-1},F_{n-2}\) by complementary minors, giving \(Z_b\).
Indeed the bottom \(i\) indices after reversal correspond to
the first \(i\) before reversal. Each minor on these indices
of \((wV)^{-t}\) is, up to sign, the complementary minor of
\(wV\), since \(|\det(wV)|=1\). Sum squares over the column
sets and use Cauchy--Binet.

In the convolution in \cite[Section 4]{C} the change in an end
modulus acts only on the output diagonal argument of the
kernel. One logarithmic derivative of the radial function
\(k_g\) introduces at most a factor \(T\) in the absolute bound, with the same support. In fact on a fixed compact
set a first invariant derivative of a spherical function
with parameter \(i\xi\) is \(O_n(1+\|\xi\|)\), with the
constant also depending on the compact set. This follows
by differentiating the compact integral of the exponential
of the Iwasawa projection, whose first derivatives are
bounded there. See for instance
\cite[Section~6]{Comtat}.
Put \(r=n-1\), \(N=n(n-1)/2\), and denote this invariant
derivative by \(D_0\). The Plancherel bound in
\cite[(4.1)--(4.2)]{C} gives
\[
 \|D_0 k_g\|_\infty\ll_g
 \int_{\mathbb R^r}|g(i\xi/T)|(1+\|\xi\|)^{N+1}\,d\xi
 \ll_g T^{r+N+1}.
\]
Indeed \(g\) is rapidly decreasing on the imaginary axis.
In \(k_g^\psi(y',z)\) the change of the output diagonal
acts by left translation on the radial argument.
After conjugation by \(\iota(y')\) the \(N\) unipotent
coordinates have volume \(O_g(T^{-N})\), with Jacobian
\((y')^{2\eta}\). The differentiated factor is therefore
\(\ll_g T^{r+1}(y')^{2\eta}\). The other kernel factor is
\(\ll_g T^r y^{2\eta}\). Since the intermediate diagonal
has volume \(O_g(T^{-r}y^{-2\eta})\), and
\((y')^{2\eta}\asymp y^{2\eta}\) on the support, the derivative
of the convolution is
\[
 \ll_g T^{r+1+O_n(\delta)}y^{2\eta}.
\]
Here \(V_T^2\ll T^{O_n(\delta)}\), and the support is unchanged
because the derivative of a smooth compactly supported function
vanishes off its support.

For the mixed derivative write \(E_\lambda=\operatorname{diag}
(\lambda,1,\ldots,1)\), and let \(A_t(\tau)\) have entries
\(\tau^{-1},\tau\) at the last two places for \(t=a\), at
the first two for \(t=b\), and ones elsewhere. With \(V\) fixed,
\[
 (m,t,D)\mapsto(\lambda m,\tau t,E_\lambda D),
 \qquad G\mapsto E_\lambda A_t(\tau)G .
\]
Thus the two kernel arguments \(y',y\), viewed as diagonal
matrices modulo scalars, become \(E_\lambda A_t(\tau)y'\)
and \(E_\lambda y\). Scale the intermediate diagonal \(z\)
by \(E_\lambda\) and conjugate both unipotents by \(E_\lambda\).
For example, a radial argument then satisfies
\[
 (E_\lambda A_t(\tau)y')^{-1}
 (E_\lambda uE_\lambda^{-1})(E_\lambda z)
 =(y')^{-1} A_t(\tau)^{-1}u z .
\]
The other has the same cancellation with \(A_t=1\), also
for the inverse argument. Consequently the radial functions
are independent of \(\lambda\) for every \(\tau\). At most
one radial derivative occurs. Conjugation differentiates a
simple character at size \(\ll_* \max y_i/T\) on its support,
and the logarithmic derivatives of the cutoff and the powers
in the measure satisfy the same bounds as in
Lemma~\ref{ax28h:real}. These estimates are uniform on the
differentiated support.
To verify the mixed bound on the external phase, let
\(x_i^+\) be the \(i\)-th simple coordinate of the output
unipotent and \(x_i^-\) the one of the input. Suppressing
fixed signs, the only changing entries are as follows, with
each entry in the array denoting its multiplier.
\[
 \begin{array}{c|ccccc}
 t&x_1^-&x_1^+&x_2^+&x_{n-2}^+&x_{n-1}^+\\ \hline
 a&\lambda&\lambda&1&\tau&\tau^{-2}\\
 b&\lambda&\lambda\tau^{-2}&\tau&1&1
 \end{array}
\]
Indeed \(x=DVD^{-1}\) on the input side, and positive diagonal
multiplication conjugates the output unipotent. If \(\phi\)
is the signed phase, the only possibly nonzero mixed logarithmic
derivative of \(\phi\) at \((1,1)\) comes from \(x_1^+\) for
\(t=b\). It is bounded by \(2|x_1^+|\ll_* TQ/S\).
The first derivatives are \(\ll_*Y,\ll_*Z_t\), respectively.
The product rule for \(e(\phi)\) thus gives \(\ll_*YZ_t\)
for its mixed derivative.

Finally, on the support of the absolute kernel majorant,
\[
 \frac{dx}{\mathfrak d(B)}
 \asymp \mathfrak d(a(wV))\,dV ,
\]
where \(a(wV)\) denotes the Iwasawa diagonal. This follows
from the Jacobian in Section~\ref{sec:inversion} and the comparison
of \(a(G)\) with \(D\) up to scalars.
The two disjoint spanning trees of \cite[Section 5.2]{C} give
mass \(\ll_*T^{1-n}\) under this measure in the prescribed
intervals of logarithmic length \(O(1/T)\), uniformly in the
centers. For this permutation the interior inversion may be
taken to be \((2,3)\). This cancels \(T^{n-1}\) in the kernel
majorant. The remaining \(y^{2\eta}\) cancels the density of
\(d^*y\), leaving only logarithmic volume. For fixed \(T\)
and a compact neighborhood of the scaling parameters, the
cutoffs bound \(D\) and its inverse, and the bottom minors
bound the coordinates of \(V\) as in \cite[Section 4]{C}.
Thus the differentiated integrals have a common compact
domain locally. The preceding absolute estimates at
\((1,1)\) prove \eqref{ax28k:var}.
\end{proof}

\subsection{Two applications of the large sieve}\label{sec:double}
\sectionopening{In this subsection, we partition the second end modulus into
the residue classes of Section~\ref{sec:units} and the real
intervals allowed by Section~\ref{sec:variation}. We apply
the large sieve to each of the two sums separately.}

\begin{lemma}[Two large sieves]\label{ax28k:sieve}
Fix \(h,k,d,f\), a compatible choice of signs and
\(\ell\mid[d,f]\). Put
\[
 \mathcal B_\ell=\frac1X\sum_{\substack{m\in\mathcal I\\m\ {\rm squarefree}}}
 \left|\sum_{A,B_0}K_A(m)\widetilde K_{B_0}(m) I_{a,b}(m)
       \sum_{j\bmod\ell}^{*}z_{A,B_0,\ell,j}e_\ell(jm)\right|,
\]
where \(\mathcal I\subset[X,2X]\) is an interval, and the
two sums are over the box and coprimality conditions above.
Put
\(D_A=R/d\), \(D_B=S/f\). Then
\begin{equation}\label{ax28k:sizing}
 \mathcal B_\ell\ll_*
 \frac{\ell^{-1/2}+D_A\sqrt{Y/X}}{P E_\ell}
 \min\left\{\sqrt{D_B},\
 \sqrt{[k,f] Z_b}\,(1+D_B/\sqrt X)\right\}.
\end{equation}
The bound also holds on exchanging
\((a,h,d,R)\) with \((b,k,f,S)\).
\end{lemma}
\begin{proof}
Write \(\|F\|_X^2=X^{-1}\sum_{m\in\mathcal I}|F(m)|^2\)
over all integers. For fixed \(B_0\) set
\[
 L[W](m)=\sum_A K_A(m)W_A(m)
      \sum_{j\bmod\ell}^{*}z_{A,B_0,\ell,j}e_\ell(jm).
\]
Whenever \(|W_A|\ll_*1\) and \(|\partial_m^* W_A|\ll_*Y\),
we have
\[
 \|L[W]\|_X\ll_* U_\ell,\qquad
 U_\ell=\frac{\ell^{-1/2}+D_A\sqrt{Y/X}}{P E_\ell}.
\]
Indeed the frequencies \(u/A+j/\ell\) have exact denominator
\(A\ell\) and spacing \(\gg1/(\ell D_A^2)\) by
Lemma~\ref{ax28h:sieve}. Before inserting \(W_A\), the squared
coefficients sum to \(\ll_*1/(P^2 E_\ell^2\ell)\) by
\eqref{ax28k:coeff}. Partition \(\mathcal I\) into \(O(Y)\)
intervals of length \(\le X/Y\), where \(X/Y\gg_*T^{n-2}\).
On each interval partial summation applies the large sieve to
the initial value and each suffix. In taking the norm the
integral of \(\sup_A |W'_A|\) is \(\ll_*1\). Thus
\[
 \|L[W]\|_X^2\ll_*
 \frac{Y}{X}\frac{X/Y+\ell D_A^2}{P^2 E_\ell^2\ell}.
\]
For \(W_A=I_{a,b}\) this yields the first alternative in
\eqref{ax28k:sizing} by Cauchy's inequality, since
\(\|\widetilde K_{B_0}\|_X\ll B_0^{-1/2}\) by complete periods
and \(\sum_{B_0\asymp D_B}B_0^{-1/2}\ll\sqrt{D_B}\).

For the second, partition the \(b\) interval into \(O(Z_b)\)
intervals of length at most \(S/Z_b\) and group \(B_0\) in
each by its residue modulo \([k,f]\). For one nonempty group
\(\mathcal G\) choose the left endpoint \(b'\) of its interval.
At fixed \(A\) the coefficients \(z\) are common to this group
by Lemma~\ref{ax28k:local}. Write the real weight as
\[
 I_{a,b}(m)= I_{a,b'}(m)+
 \int_{b'}^{b}\frac{\partial}{\partial v} I_{a,v}(m)\,dv ,
\]
suppressing the fixed moduli.

Let \(L_v=L[(I_{a,v})_A]\), using the coefficients of any
one member of \(\mathcal G\) for every \(v\). We vary only the
real weight. Set
\[
 R_v(m)=\sum_{\substack{B_0\in\mathcal G\\fB_0\ge v}}
          \widetilde K_{B_0}(m).
\]
Writing \(b''\) for the right endpoint, interchange the finite
sum and the integral. The contribution of this group before
absolute values is exactly
\[
 L_{b'}(m)R_{b'}(m)+
 \int_{b'}^{b''}(\partial_v L_v(m))R_v(m)\,dv .
\]
By \eqref{ax28k:var}, both \(I_{a,b'}\) and
\((S/Z_b)\partial_v I_{a,v}\) satisfy the two hypotheses on
the weights, including the bound in \(m\). Hence
\[
 \|L_{b'}\|_X+\int_{b'}^{b''}\|\partial_v L_v\|_X\,dv
 \ll_*U_\ell\big(1+(b''-b')Z_b/S\big)\ll_* U_\ell .
\]

Uniformly for every suffix the second large sieve gives
\[
 \|R_v\|_X\ll_* \sqrt{|\mathcal G|/D_B}\,(1+D_B/\sqrt X).
\]
Indeed its primitive frequencies have separation
\(\gg D_B^{-2}\) and the squared coefficients sum to
\(O(|\mathcal G|/D_B)\). Cauchy's inequality in \(m\) bounds
the mean absolute product by the two root mean squares
even if the moduli on opposite sides share primes.
Here one may enlarge the nonnegative sum of absolute values
to all integers of the dyadic interval before applying Cauchy's
inequality. No coprimality between the two variables is imposed.
Thus the group's contribution to the mean is
\(\ll_*U_\ell\sup_v\|R_v\|_X\). Here the supremum is taken
after the norm, so no maximal large sieve is needed.
Finally \(\sum_{\mathcal G}|\mathcal G|\ll D_B\) and there
are \(O([k,f]Z_b)\) groups. Cauchy's inequality over the
groups proves the second bound. The two residue assertions
and the two real estimates give the exchanged version.
\end{proof}

\begin{proof}[Proof of the diagonal and support assertions of Theorem~\ref{ax28k:main}]
Choose the orientation \(D_A\le D_B\). Since \(J^2\mid df\),
\[
 D_A\le\sqrt{RS}/J,\qquad
 D_A\sqrt{Y/X}\ll_*\frac{\sqrt{Q/T^{n-2}}}{J}
 =\frac{\sqrt{H/T}}{J}.
\]
Use \(\ell^{-1/2}/E_\ell\le\sqrt{g_1}/J\) from the
proof of Lemma~\ref{ax28k:local}, keeping \(g_1\) here.

The other factor of \eqref{ax28k:sizing} admits a uniform
estimate. For \(k\ll_*H\) and \(S\ll_*Q\), we have
\[
 [k,f]Z_b\le Tf\big(k+kQ/S+H\big)\ll_*THfQ/S .
\]
Thus the minimum is
\begin{align*}
 &\ll_*\min\{\sqrt{S/f},\sqrt{TH fQ/S}\}
       +\sqrt{TH fQ/S}\,\frac{S}{f\sqrt X}\\
 &\ll_* (THQ)^{1/4}+H/\sqrt T .
\end{align*}
Indeed use the geometric mean in the minimum and
\(S\ll_* Q\), \(Q^2/X=H/T^2\) in the last term.
As \(PJ=\operatorname{rad}(g_1)\), this gives
\begin{equation}
 \mathcal B_\ell\ll_*
 \frac{\sqrt{g_1}+\sqrt{H/T}}{\operatorname{rad}(g_1)}
 \left((THQ)^{1/4}+H/\sqrt T\right).
\end{equation}

At fixed \(u,v\) the number of admissible \(g_2\) is \(\ll_*1\),
by the prime support bound used in
Proposition~\ref{ax28i:diag}. The same holds for \(d,f\)
once \(h,k\) are fixed, and for \(\ell\) once \(d,f\) are
fixed. Write \(V=\max(u,v)\). Summing \(1/\operatorname{rad}(g_1)\)
up to \(g_1\ll_* H/V^{n-4}\) gives \(\ll_*1\) as before.
For the first numerator use \(\sqrt H/V^{(n-4)/2}\)
and sum the convergent series over \(u,v\). For the second
use the count \(\ll_*H^{2/(n-4)}\). Thus the normalized
contribution from both interior cuts is
\begin{equation}
 \ll_* T^{1-n}
 \left(\sqrt H+\sqrt{H/T}\,H^{2/(n-4)}\right)
 \left((THQ)^{1/4}+H/\sqrt T\right).
\end{equation}
Dyadic subdivisions and the bounded number of signs are
absorbed here. The absolute value in \eqref{ax28k:target}
is taken after the sums over moduli, as required for
Lemma~\ref{ax28k:sieve}.

\proofstep{The four exponents}
Since \(Q=T^{n-3}H\) and \(H\ll T^s\), the four products in
the preceding bound have exponents at most
\begin{equation}\label{ax28k:exponents}
 \begin{pmatrix}
  1-n+(n-2)/4+s & 1/2-n+3s/2\\
  -3n/4+(1+2/(n-4))s & -n+(3/2+2/(n-4))s
 \end{pmatrix}.
\end{equation}
Let \(\sigma=2n(n-4)/(3n-8)\). At \(s=\sigma\) the two lower
entries of \eqref{ax28k:exponents} are respectively
\[
 -\frac{n(n-8)}{4(3n-8)},\qquad 0 .
\]
Each upper entry is smaller than the one below it by
\(2\sigma/(n-4)-1/2>0\). All four slopes are at least one,
so every exponent is \(\le-(\sigma-s)\) for \(s<\sigma\).
For a single interior cut \eqref{ax28j:one} gives
\[
 1-n+\frac{n-3+s}{2}+\frac{n-3+2s}{n-3}
 =-\frac4{n-3}-\left(\frac12+\frac2{n-3}\right)(n-5-s).
\]
The short ranges and the cell with only the end cuts are
unchanged. For each fixed \(s<s_*\), choose the localization
and divisor losses smaller in total than half the least of
\(\sigma-s,\ n-5-s,\ 4/(n-3)\) and the saving on the short
ranges. In particular the cut bound excludes all cuts from
\(3\) through \(n-3\) with this choice.
This proves \eqref{ax28k:target}.

\proofstep{The support of the limiting law}
Put \(\alpha=n-3/2\), \(\beta_*=n-2+s_*/2\).
For every \(\alpha<b<\beta_*\), choose \(s=2b-2(n-2)\).
Then \(1<s<s_*\), and \eqref{ax28k:target} is exactly
\(\mathcal D_n(2b)\). Since \(\beta_*<2(n-2)\), equal primes
and higher powers remain in the range of \cite[(4.4)]{C}.
Lemma~\ref{ax28h:gap} applies to the original limiting law.
One countable exhaustion and the absence of an atom at one
give, almost surely,
\[
 \left.(\mathsf m(dt)-dt/t)\right|_{[1,\beta_*/\alpha)}=0 .
\]
The localization may depend on the compact interval in this
argument, since each variance estimate concerns the same
harmonic law. Lemma~\ref{lem:rescale} retains any atom at
\(\beta_*/\alpha\) and leaves \(\mathsf d=Z(0)\) unchanged.
The new support endpoint is
\(L\alpha/\beta_*=L_*\), and \eqref{eq:rescaled} gives
\(\mathsf d\ge\rho_D(L_*)\).
The hypotheses of Lemma~\ref{ax28g:major} are unchanged with
\(L_*\) in place of \(L\).
\end{proof}

\subsection{The exponential bound with Fourier support below one}
\label{sec:short-rate}
\sectionopening{In this subsection, we prove \eqref{ax28k:rate}
using the rank of the operator in \cite[Section 10.1]{C}.
We need neither the estimate for long prime sums in
\cite[Section 8]{C} nor the finite inequalities of \cite{Kna}.
In particular the Dirichlet zero theorem of Section~\ref{sec:notation}
does not enter this proof.}

\begin{lemma}[Reciprocal mean with short support]\label{lem:short-reciprocal}
Let \(n\ge11\), let \(h\)
be a fixed regular spectral weight and let \(P\) be a fixed nonnegative
local character polynomial as in \cite[Section 7.1]{C}, with
constant coefficient \(P_0>0\). Write
\(\mathbb E_{h,P}X=\mathbb E_h(PX)/\mathbb E_hP\).
For \(0<b<1\) we have
\begin{equation}\label{eq:short-reciprocal}
 \limsup_{T\to\infty}\mathbb E_{h,P}\frac{N}{N_d}
 \le \frac1b+\frac b3,\qquad
 \mathbb E_*\frac1{\mathsf U_D}\le\frac43
\end{equation}
on every limiting subsequence of Section~\ref{ax28g:rank}.
\end{lemma}
\begin{proof}
Fix \(b<b'<1\), put \(L_T=n\log T\), \(\mathcal M=TL_T/(2\pi)\)
and take
\[
 g(u)=b^{-1}\ind_{[-b/2,b/2]}(u),\qquad
 W(u)=\int g(v)g(v-u)\,dv=\frac{(b-|u|)_+}{b^2}.
\]
For \(0<\xi<1/4\) choose \(H\in C_c^\infty((-1,1))\),
\(0\le H\le1\), equal to one on \([-1+2\xi,1-2\xi]\).
Use the entire function \(H_T\) of \cite[Section 9.2]{C},
with \(\widehat H_T(v)=\widehat H(v)\chi(v/T^\epsilon)\),
where \(\chi\) is smooth, real, even, supported in \([-2,2]\)
and equal to one near zero. For each occurrence
\(z=(\rho-1/2)/i\), \(|\Rea z|\le T\), put
\[
 w_z=H_T(z/T),\quad v_z(u)=\sqrt{g(u)}e^{iL_Tuz},
 \qquad A=\sum_z w_z v_zv_{\bar z}^* .
\]
The functional equation pairs \(z\) with \(\bar z\) and
\(w_{\bar z}=\overline{w_z}\). Thus \(A=A^*\), and repeated
locations contribute at most one dimension each. By the kernel
identity of \cite[Section 10.1]{C},
\begin{equation}\label{eq:short-rank}
 (\operatorname{tr}A)^2\le N_d\operatorname{tr}(A^2),\qquad
 \operatorname{tr}(A^2)=\int W(u)
     \left|\sum_z w_z e^{iL_Tuz}\right|^2du .
\end{equation}
No restriction on the signs of the real weights is needed.
By \cite[(9.1)--(9.5)]{C}, uniformly on the spectral support,
\[
 N/\mathcal M=2+o(1),\qquad
 \operatorname{tr}A/\mathcal M=\mathcal M^{-1}\sum_z w_z
 =\int H+o(1).
\]
Indeed at real points the change from the clipped weights
of \cite[Section 9.2]{C} is \(O_{H,D}(T^{-D})\) for every \(D>0\).
For \(|\Rea z|>T\) the Taylor estimate in \cite[(9.3)]{C}
has only its remainder. The unit interval count and
\(|e^{iL_Tuz}|\le T^{nb/2}\) therefore allow the sum in
\eqref{eq:short-rank} to be extended to all zeros with
an error \(O_{H,D}(T^{-D})\) for \(|u|\le b\).

Apply \cite[(9.7)]{C} to this sum. We measure squared norms
with \(W(u)\,du\), averaging with \(\mathbb E_{h,P}\) and
dividing by \(\mathcal M\). By Plancherel and \cite[(9.1)]{C}
the gamma term differs from
\(\mathcal M\widehat H_T(-\mathcal M u)\) by \(O_H(1/\log T)\)
in norm. The latter has squared norm
\(W(0)\|H\|_2^2+o(1)\) and its support and those of the two
prime signs are pairwise disjoint for large \(T\), since
\(\log p\ge\log 2\).

For either sign the transform at \(p^j\) vanishes unless
\(|\pm j\log p-uL_T|\le4\pi T^{-1+\epsilon}\), so
\(p^j\le T^{nb'}\). As \(nb'<2(n-2)\), the hook estimate
in the proof of Lemma~\ref{ax28h:gap} applies also with the
bounded factor \(P\), since \(\mathbb E_h P\to P_0>0\).
For \(j\ge2\), Cauchy's inequality over the
\(O(1+pT^{-1+\epsilon})\) possible primes at a given \(u\)
bounds the squared norm for this \(j\) by
\[
 \ll_{h,P,H,b}\frac{1}{\log^2 T}\sum_{p^j\le T^{nb'}}
       (1+pT^{-1+\epsilon})\frac{\log^2p}{p^j}
 \ll_{h,P,H,b}\frac{2^{2-j}}{\log^2 T}
       (1+T^{-1+\epsilon}\log^3T).
\]
Here the term with \(j=2\) uses
\(\sum_{p\le T^{nb'}}(\log p)^2/p\ll_n\log^3T\).
The square roots sum to \(o(1)\). The fixed primes of \(P\)
at exponent one contribute \(O_{P,H,b}(1/\log T)\) in norm.

For the remaining first powers apply \cite[(7.11)]{C} with
\(Q=P\), \(B=1\), choosing \(\epsilon\) sufficiently small
for \(b'<1\). The logarithmic interval at each \(u\) has
length \(O(T^{-1+\epsilon})\). The transform
\(T\widehat H_T(T(\pm\log p-uL_T)/(2\pi))/(2\pi)\)
has squared integral \(T\|H_T\|_2^2/(2\pi L_T)\).
Hence uniform continuity of \(W\) and partial summation give,
for one sign, an upper bound
\[
 \frac{(1+o(1))\|H_T\|_2^2}{L_T^2}
 \sum_{p\le T^{nb'}}\frac{\log^2p}{p}
 \left(W\left(\frac{\log p}{L_T}\right)+o(1)\right)
 =\|H\|_2^2\int_0^b uW(u)\,du+o(1).
\]
Combining the two signs and the gamma term gives
\[
 \limsup_T\mathbb E_{h,P}\frac{\operatorname{tr}(A^2)}{\mathcal M}
 \le\|H\|_2^2\left(W(0)+\int |u|W(u)\,du\right)
 =\|H\|_2^2(1/b+b/3).
\]
By \eqref{eq:short-rank} the additional factor for \(N/N_d\)
is \(2/(\int H)^2\) in the upper limit. Letting \(\xi\downarrow0\)
gives the first assertion since both \(\int H\) and
\(\|H\|_2^2\) tend to two.

For the local products \(P_y\) of \cite[Section 12.2]{C}, approximate
\(\sqrt{P_y}\) uniformly on the fixed compact local sets by
character polynomials and take absolute squares. The estimate
with \(P=1\) controls the error in the unnormalized mean.
For \(K\ge1\) put \(r_K(t)=\min(K,1/t)\) on \((0,1]\) and
\(r_K(0)=K\). In the joint harmonic limit of \cite[Section 13]{C}
with expectation \(\mathbb E\), continuity gives
\[
 \mathbb E[P_y r_K(\mathsf U_D)]
 \le (1/b+b/3)\mathbb E P_y .
\]
Let \(y\to\infty\) at fixed \(K\), using \(P_y\to P_\infty\)
in \(L^1\). Dividing by \(\mathbb E P_\infty\) gives the
bound under \(\mathbb E_*\). Monotone convergence as
\(K\to\infty\), followed by \(b\uparrow1\), proves
\eqref{eq:short-reciprocal}.
\end{proof}

\begin{proof}[Proof of \eqref{ax28k:rate}]

Write \(R=L_*^{1/3}\) and \(K_R(t)=(1+(t/R)^2)^{-1}\).
By the half-plane argument preceding \eqref{ax28h:point},
\(\Rea(-Z_1'/Z_1)(\sigma+iv)\le L_*/2\) for \(\sigma>0\).
Average against \(Re^{-R|v|}\,dv/2\), whose characteristic
function is \(K_R\). Absolute convergence at \(\sigma>0\)
gives
\[
 \int_1^\infty e^{-\sigma t}t K_R(t)\,\mathsf m_1(dt)
 \le L_*/2+\int_1^\infty e^{-\sigma t}K_R(t)\,dt .
\]
Monotone convergence on both sides as \(\sigma\downarrow0\)
gives
\[
 \int_1^\infty \frac{t}{1+(t/R)^2}\,\mathsf m_1(dt)
 \le L_*/2+\pi R/2.
\]
Since \(2t/(R^2+t^2)\le1/R\), the logarithmic derivative
of \(tK_R(t)e^{(t-1)/R}\) is at least \(1/t\). Hence
\(e^{-t/R}\le e^{-1/R}(1+R^{-2})tK_R(t)\) for \(t\ge1\).
Evaluating \eqref{ax28h:point} at \(x=1/R\)
with \(L_*\) in place of \(L'\) therefore gives
\[
 \log\mathsf d\le
 \frac{L_*}{2R}
 +e^{-1/R}(1+R^{-2})(L_*/2+\pi R/2)
 =L_*/2+O(L_*^{1/3}).
\]
The terms of order \(L_*/R\) cancel and the constant is absolute.
Denote the exponential of the displayed upper bound by \(M_*\).
The rescaling changes neither \(\mathsf d\) nor \(\mathsf U_D\).
Since \(\mathbb E_*\mathsf d=1\), Lemma~\ref{lem:short-reciprocal}
gives
\[
 \mathbb E_*\frac{\mathsf d}{\mathsf U_D}
 =1+\mathbb E_*\big[\mathsf d(\mathsf U_D^{-1}-1)\big]
 \le 1+M_*/3 .
\]
Cauchy's inequality gives
\(\mathbb E_*(\mathsf d\mathsf U_D)\ge(1+M_*/3)^{-1}\)
on every further limiting subsequence. This bound is independent
of the regular spectral cutoff. The passage to sharp counts in
the proof of Theorem~\ref{ax28h:main} therefore gives
\begin{equation}\label{eq:short-natural}
 \kappa_n^{\rm d}\ge (1+M_*/3)^{-1}.
\end{equation}
For \(n\ge12\), \(n-5-\sigma=(n^2-15n+40)/(3n-8)>0\).
Consequently
\[
 \frac{L_*}{2}=\frac{3n}{16}
       +\frac{n(5n-8)}{16(2n^2-9n+8)} .
\]
This proves \eqref{ax28k:rate} with the height limit taken first.
No estimate at \(s=s_*\) is required.
\end{proof}

\subsection{Natural bounds in degrees five and above}
\label{ax28j:finite}
\sectionopening{In this subsection, we use Lemma~\ref{ax28g:energy}
and \eqref{ax28g:mix}. For the longer prime sums the proof of
Lemma~\ref{ax28g:energy} uses \cite[Section 8 and (9.8)]{C},
with the Dirichlet zero theorem of Section~\ref{sec:notation}.
We apply Propositions~\ref{prop:transfer}
and~\ref{prop:mass} with the support obtained in
Sections~\ref{ax28j:merged} and~\ref{ax28k:both}.}

\proofstep{A second proof of the distinct-zero bound}
For \(n\ge11\), Lemma~\ref{ax28g:energy} gives
\(\mathbb E_*(1/\mathsf U_D)\le1.25980440\).
Proposition~\ref{prop:transfer} with \(m=0\) and \(M=M_*\)
now yields
\begin{equation}\label{eq:long-natural}
 \kappa_n^{\rm d}\ge(1+0.25980440 M_*)^{-1}.
\end{equation}
This again proves \eqref{ax28k:rate}, since the change from
\eqref{eq:short-natural} affects the logarithmic bound by
at most \(\log((1/3)/0.25980440)\).
For Table~\ref{tab:higher} we further use the positive lower bound on
\(\mathsf d\) and the periodic majorant of Section~\ref{sec:major}.

For \(5\le n\le10\) keep the notation of
Theorem~\ref{ax28j:end}. For \(n\ge11\) take \(s_n=s_*\)
as in Theorem~\ref{ax28k:main}, with
\(\beta_n=n-2+s_n/2\) and \(L_n=L_*\).
In \eqref{ax28g:refined} replace \(L\) by \(L_n\), set
\(v_j=\min(2\alpha/\beta_n,L_n/j)\) and use
\[
 q(t)=[2-C^*(X(\beta_n t)/n)]_+,\qquad 1<t<2\alpha/\beta_n.
\]
Use zero when the bandwidth vanishes. Take \(c=0.73737891\)
in degree five and \(0.74234772\) thereafter. For the
distinct estimate use \eqref{ax28g:transfer} with
\(L_n\), \eqref{ax28g:mean} and Lemma~\ref{ax28g:energy}.

\begin{theorem}[Natural proportions in higher degree]\label{ax28j:table}
With the ranges of Theorem~\ref{ax28j:end} for \(5\le n\le10\)
and Theorem~\ref{ax28k:main} for \(n\ge11\), the last two
columns of Table~\ref{tab:higher} give strict lower bounds in percent for the natural ratios
\(\kappa_n\) and \(\kappa_n^{\rm d}\) respectively. The
middle columns specify the periodic comparison. For all
higher degrees the same formulas apply. Moreover, putting
\(p_0=2\log(3/2)\),
\begin{equation}
 \liminf_{n\to\infty}
 \frac{\log\kappa_n^{\rm d}+L_n/2}{L_n^{1/3}}
 \ge-(\pi^2 p_0^2/4)^{1/3}.
\end{equation}
\end{theorem}

\begin{papertable}{Parameters and lower bounds for \(5\le n\le32\)}\label{tab:higher}
\small
\begin{tabular}{rrrrr}
\hline
\(n\)&\(1000a\)&\(1000d\)&Simple critical (\%)&Distinct (\%)\\\hline
5&1060&307&7.03229&41.0486\\
6&957&262&2.14742&31.3496\\
7&920&248&1.21464&27.5474\\
8&890&237&0.699447&24.4449\\
9&860&225&0.364737&21.2781\\
10&830&215&0.177490&18.2921\\
11&802&206&0.0815832&15.5821\\
12&774&197&0.0332953&12.9899\\
13&747&188&0.0120305&10.5947\\
14&722&180&0.00419218&8.60170\\
15&700&174&0.00141416&6.95695\\
16&679&167&\(4.62710\cdot10^{-4}\)&5.60936\\
17&661&162&\(1.47148\cdot10^{-4}\)&4.51179\\
18&643&157&\(4.55671\cdot10^{-5}\)&3.62212\\
19&627&153&\(1.37589\cdot10^{-5}\)&2.90374\\
20&612&148&\(4.05704\cdot10^{-6}\)&2.32538\\
21&599&145&\(1.16956\cdot10^{-6}\)&1.86082\\
22&586&141&\(3.29989\cdot10^{-7}\)&1.48830\\
23&573&138&\(9.12189\cdot10^{-8}\)&1.18998\\
24&562&135&\(2.47253\cdot10^{-8}\)&0.951299\\
25&551&132&\(6.57743\cdot10^{-9}\)&0.760444\\
26&541&129&\(1.71852\cdot10^{-9}\)&0.607900\\
27&532&127&\(4.41311\cdot10^{-10}\)&0.486008\\
28&523&124&\(1.11452\cdot10^{-10}\)&0.388618\\
29&514&122&\(2.77005\cdot10^{-11}\)&0.310805\\
30&506&120&\(6.77842\cdot10^{-12}\)&0.248630\\
31&498&118&\(1.63406\cdot10^{-12}\)&0.198942\\
32&491&116&\(3.88273\cdot10^{-13}\)&0.159226\\
\hline
\end{tabular}
\end{papertable}

\begin{proof}
On \((1,2\alpha/\beta_n)\) the rescaled measure dominates
the pushforward of the original \(\mathsf b\) restricted
to \((\beta_n/\alpha,2)\). This pushforward has mean
\(dt/t\) and the weighted lower bound
\eqref{ax28g:mix} with the displayed \(q\), by substitution.
The proof of the latter uses the short prime estimate
of \cite[(7.11)]{C} for \(n\ge5\), hence includes five. No enlarged
mixed prime estimate is being used. The triangular test
bounds the total mass on this shorter interval by
\(2L_n/3+3/2\) as before. Applying the cube argument and
the complementary mass inequality to \eqref{eq:rescaled}
proves the asserted simple estimate.

For the distinct estimate let \(a,d\) be the tabulated parameters
and set \(M_n=\exp(AL_n+B)\) with \(A,B\) from
\eqref{ax28g:AB} and \eqref{ax28g:mean}. By
Theorems~\ref{ax28j:end} and~\ref{ax28k:main},
\(\rho_D(L_n)\le\mathsf d\le M_n\). With \(m_n=\rho_D(L_n)\)
and the distinct lower and reciprocal upper bounds
\(c_D,C_D\) of Lemma~\ref{ax28g:energy}, we obtain
\begin{equation}\label{eq:table-distinct}
 \kappa_n^{\rm d}\ge m_n c_D+
 \frac{(1-m_n)^2}{1-m_n+(M_n-m_n)(C_D-1)}
\end{equation}
by Proposition~\ref{prop:transfer}. In computing the right side
we may take any certified lower bound for \(m_n\) throughout,
since the proposition applies with that choice of \(m\).
The numerical details are given below.

For the asymptotic
statement the argument for \eqref{ax28g:asD} uses only
support, the logarithmic representation, the upper bound
on the reciprocal mean and the real part inequality.
Apply that proof to the rescaled law. In particular
\(L_n/2=3n/16+O(1)\). The earlier simple asymptotic
\eqref{ax28g:asS} remains available. In the mixed simple
estimate the change of variable shortens both the support
and the interval where the mixed density is positive.
It gives no corresponding change in the leading coefficient
of \(n\log n\).
\end{proof}

\proofstep{Computation of Table~\ref{tab:higher}}
The computation used \path{higher.py}
without arguments. All finite lower bounds use 160-bit
Arb enclosures or integer arithmetic. A floating-point
Nelder--Mead search on midpoint sums with 800 cells
suggested \(a,d\). Only the tabulated rational parameters
enter the proof. For \eqref{ax28g:mean} use 4096 equal
closed cells on \([0,1/2]\) and evaluate the entire
integrand on each. For \(x=a+d<2\) use
\[
 E_1(x)\ge-\gamma-\log x-
       \sum_{j=1}^{60}(-x)^j/(j\,j!).
\]
The next term with the outside minus sign is positive
and the terms decrease in magnitude.

With \(N=65536\) set \(R_i=10^{110}\) for \(0\le i\le N\) and
\(R_i=\lfloor(\sum_{k=i-N+1}^{i-1}R_k)/(i-1)\rfloor\)
for \(N<i\le17N\). This gives
\(\rho_D(t)\ge10^{-110}R_{\lceil Nt\rceil}\) by taking
the right sum in \(u\rho_D(u)=\int_{u-1}^u\rho_D(v)\,dv\)
at \(u=i/N\), moving the final term to the left and using
monotonicity. For \(J_j\) take whole cells \([l,r]\) of
length \(1/4096\) starting at one, with \(r\le v_j\).
Use \(q(r)\), the recursion at \(L_n-jl\), the \(j\)th
root and weight \(\log(r/l)\). Stop at nonpositive
lower bounds on \(q\).

For the infimum divide \([c,1]\)
into 256 equal cells \([l,r]\), using \(l\) for the
initial term and \(r\) for the powers in the denominator.
For \(a_i=1+(v_j-1)i/256\) let \(w_i\) be the lower bound
on \(g_j(a_i)\) from the same recursion and root. Use the
maximum of the computed \(J_j\) and
\[
 \sum_{i<h}w_i\log(a_{i+1}/a_i)+
 w_h(\log(v_j/a_h)-(2L_n/3+3/2)(1-l)),
 \qquad h=0,8,\ldots,248 .
\]
This follows by the proof of \eqref{ax28g:refined}
with the increasing step function stopped at \(a_h\).

The step function is bounded by \(g_j\) and its maximum
is \(w_h\), so this is valid even if the parenthesis is
negative.

The same printed bounds follow using \(J_j\) alone in
\eqref{ax28g:refined} with the denominator \(z^{j-1}\) retained.
The additional mass inequality changes none of these figures.
In particular \(X(\beta_5)/5=1/2<z_0\), so \(q\) vanishes
in degree five and the stated simple bound follows from
\(c\rho_D(L_5)\).

For Table~\ref{tab:higher} we subtract one unit after rounding
each positive lower endpoint down to six significant
digits. The recorded values are percentages.

\part{Distinct zeros of individual forms}
\section{Two estimates from the completed functions}\label{un:analytic}
We return to the setting of Theorem~\ref{un:thm}.
All notation in this part is local. For context on restricted
support see Rudnick and Sarnak \cite{unRS}. We first estimate the prime powers that occur in the second
moment of Section~\ref{un:moment}. We then count the zeros
uniformly, allowing \(t_j\) to approach either endpoint of
the height interval. Throughout the proof \(n,A\) are fixed.
We suppress \(F\) in the counting functions and put
\[
 \ell=n\log T,\qquad M=\frac{T\ell}{2\pi},\qquad
 \Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2).
\]
Write \(\widetilde F\) for the contragredient and set
\begin{align*}
 G(s)&=\prod_j\Gamma_{\mathbb R}(s+e_F+\mu_j),
 &\Lambda(s)&=G(s)L(s,F),\\
 G_D(s)&=\prod_{i,j}\Gamma_{\mathbb R}(s+\mu_i+\overline{\mu_j}),
 &D(s)&=L(s,F\times\widetilde F).
\end{align*}
The two sign characters cancel in the tensor product.
By unitarity \(\{-\mu_j\}_j=\{\overline{\mu_j}\}_j\) as
multisets. In particular we may also write
\[
 G_D(s)=\Gamma_{\mathbb R}(s)^n
        \prod_{i\ne j}\Gamma_{\mathbb R}(s+\mu_i-\mu_j).
\]
This identity holds with repeated parameters and in the
complementary series.
Both finite conductors are one. Write
\(a(p^k)=\sum_j\alpha_j(p)^k\) in terms of the Satake parameters.

We use the standard analytic properties recorded in
\cite[Sections 3.1--3.2]{unBTZ}. The Euler products converge
absolutely for \(\Rea s>1\), \(D\) has a simple pole at one,
and each of \(\Lambda(s)\) and \(s(s-1)G_D(s)D(s)\) is entire
of order one and satisfies
\(\Xi(s)=\omega\overline{\Xi(1-\bar s)}\), \(|\omega|=1\).
By M\"uller and Speh \cite[Proposition 3.3]{unMS}, with
\(\delta=1/(n^2+1)\),
\[
 |\Rea\mu_j|\le\tfrac12-\delta,\qquad
 |\alpha_j(p)|\le p^{1/2-\delta}.
\]
Thus the gamma factors have no poles in \(\Rea s\ge1/2\)
for \(G\), or in \(\Rea s\ge1\) for \(G_D\). By the Euler
products and reflection, the zeros of either entire function
lie in \(0\le\Rea s\le1\)
and, away from them,
\begin{equation}\label{un:had}
 \Rea\frac{\Xi'}{\Xi}(s)=
 \sum_{\Xi(\rho)=0}\Rea\frac1{s-\rho}.
\end{equation}
Indeed, in the Hadamard product centered at \(1/2\), remove the
central zero with its multiplicity. The remaining logarithmic
derivative at the center is purely imaginary by the functional
equation. The real parts of the convergence terms
\(1/(\rho-1/2)\) are absolutely summable by the strip bound
and order one, and cancel under \(\rho\mapsto1-\bar\rho\).

\begin{lemma}\label{un:rs}
For \(\sigma=1+2/\ell\) we have
\begin{equation}\label{un:pos}
 \sum_{p,k\ge1}\frac{(\log p)|a(p^k)|^2}{p^{k\sigma}}
 =-\frac{D'}{D}(\sigma)\le\frac{n\ell}{2}+O_{n,A}(1),
\end{equation}
where \(p\) runs over primes and \(k\) over positive integers.
\end{lemma}
\begin{proof}
The local parameters of \(D\) are
\(\alpha_i(p)\overline{\alpha_j(p)}\), giving the equality.
Indeed the logarithm of each Euler factor on the real axis
is \(\sum_{k\ge1}|a(p^k)|^2p^{-k\sigma}/k\).
These nonnegative series sum to \(\log D(\sigma)\) for
\(\sigma>1\), so differentiation there is justified by
convergence at any smaller argument still greater than one.
Every zero of the second completion has
\(\Rea(1/(\sigma-\rho))\ge0\). Hence \eqref{un:had} gives
\[
 -\frac{D'}D(\sigma)\le
 \frac1{\sigma-1}+\frac1{\sigma}+\Rea\frac{G_D'}{G_D}(\sigma).
\]
Each gamma argument before division by two has real part
at least \(2\delta\). The \(n\) diagonal arguments are real
and bounded. For \(i\ne j\), Stirling's formula bounds each
real logarithmic derivative by
\(\tfrac12\log(2+|t_i-t_j|)+O_n(1)\).
Since \(|t_i-t_j|\le 2AT\), the upper bound is
\[
 \frac{\ell}{2}+\frac{n(n-1)}{2}\log T+O_{n,A}(1)
 =\frac{n\ell}{2}+O_{n,A}(1).
\]
No lower bound for any \(|t_i-t_j|\) is used.
\end{proof}

\begin{lemma}\label{un:count}
Uniformly in the range of Theorem~\ref{un:thm}, for
\(y\in\mathbb R\) and \(-T\le a\le b\le T\),
\begin{gather*}
 \#\{\rho:|\Im\rho-y|\le1\}\ll_{n,A}\log(2+T+|y|),\\
 \#\{\rho:a\le\Im\rho\le b\}
 =\frac{(b-a)\ell}{2\pi}+O_{n,A}(T)
\end{gather*}
with multiplicities. In particular \(N=2M+O_{n,A}(T)\).
\end{lemma}
\begin{proof}
For \(h=1/2,2\) set \(B_h(t)=2\Rea(G'/G)(h+it)\).
Stirling's formula gives
\begin{equation}\label{un:stir}
 B_h(t)=\sum_j\log(2+|t+t_j|)+O_n(1),\qquad
 \int_{-T}^{T}|B_h(t)-\ell|^2\,dt\ll_{n,A}T.
\end{equation}
For the integral put \(t=Tx\). Each logarithm after subtraction
of \(\log T\) has square integral in \(x\) bounded by
\[
 \int_{-1-A}^{1+A}\log^2(2/T+|y|)\,dy
 \ll_A 1+\int_0^1\log^2 y\,dy .
\]

At \(s=2+it\) the finite logarithmic derivative is \(O_n(1)\)
by the Satake bound. Hence \eqref{un:had} gives, for
\(\rho=\beta+i\gamma\),
\[
 \sum_\rho\frac{2-\beta}{(2-\beta)^2+(t-\gamma)^2}
 =\tfrac12 B_2(t)+O_n(1).
\]
There are \(O_{n,A}(\log(2+T+|t|))\) zeros with
\(|\gamma-t|\le1\). Integrate from \(a\) to \(b\).
For \(|\gamma|\le4T\) the integral of each summand differs from
\(\pi\ind_{[a,b]}(\gamma)\) by
\(O((1+|\gamma-a|)^{-1}+(1+|\gamma-b|)^{-1})\).
The sum of these errors is \(O_{n,A}(\log^2 T)\) by the unit
interval count. The remaining integrals are \(O(T/\gamma^2)\)
each and sum to \(O_{n,A}(\log T)\). Now use
\eqref{un:stir} and Cauchy--Schwarz.
\end{proof}

\section{The second moment at short Fourier support}\label{un:moment}
We prove Theorem~\ref{un:thm} using only the counts and
analytic properties in Section~\ref{un:analytic}. Fix
\(0<d<d'<1\), \(0<\eta<1-d'\), and put
\[
 b=d/n,\qquad g(u)=b^{-1}\ind_{[-b/2,b/2]}(u),\qquad
 W(u)=\int_{\mathbb R}g(v)g(v-u)\,dv=\frac{(b-|u|)_+}{b^2}.
\]
Constants may depend on \(n,A,d,d',\eta\) and the smooth functions
below. They are independent of \(F\) and \(T\).

\subsection{The rank inequality}\label{un:rank}
We use the operator of \cite{unClaude,unAF} in the form
of \cite[Section 10.1]{C}. The height cutoff and the rank
inequality follow \cite[Sections 9.2 and 11.4]{C}.
We include the proof to make the
independence from the family estimates of
Section~\ref{sec:short-rate} explicit. We localize in height so that the explicit formula in
Section~\ref{un:ef} applies without changing the count in the
rank inequality. Let \(0\le H\le1\) be nonzero in
\(C_c^\infty((-1,1))\). Use the Fourier transform
\(\widehat H(v)=\int H(x)e^{-2\pi ivx}\,dx\) and define
\[
 \widehat H_T(v)=\widehat H(v)\chi(v/T^\eta),
 \qquad H_T(w)=\int\widehat H_T(v)e^{2\pi ivw}\,dv ,
\]
where \(\chi\) is smooth, even, real, supported in \([-2,2]\)
and one near zero. For \(z=(\rho-1/2)/i\) write
\[
 w_z=H_T(z/T),\qquad
 S(u)=\sum_{|\Rea z|\le T}w_z e^{i\ell uz},\qquad
 \|f\|_W^2=\frac1M\int W(u)|f(u)|^2\,du .
\]
The sum includes multiplicities. We have
\(w_{\bar z}=\overline{w_z}\).

\begin{lemma}\label{un:rk}
Uniformly for the forms in Theorem~\ref{un:thm},
\begin{equation}\label{un:rki}
 \frac{N}{N_{\rm d}}
 \le \frac{2+O(\ell^{-1})}{(\int H)^2}\|S\|_W^2 .
\end{equation}
For \(|u|\le b\) the sum \(S(u)\) may be extended to all
zeros with error \(O_J(T^{-J})\) for every \(J>0\).
\end{lemma}
\begin{proof}
On the real axis \(H_T-H=O_J(T^{-J})\) in every Schwartz
seminorm by rapid decay of \(\widehat H\). For \(|y|\le1/(2T)\)
the derivatives \(H_T^{(r)}(x+iy)\) are
\(O_{r,k}((1+|x|)^{-k})\) for each \(k\), by integration by parts
since \(|vy|\le T^{\eta-1}\) on the support. Thus
\(w_z=H(\Rea z/T)+O(T^{-1})\).
For \(|\Rea z|>T\), all derivatives of \(H\) vanish at
\(\Rea z/T\). Taylor expansion in the imaginary direction gives
\[
 |w_z|\ll_{J,k}T^{-J}(1+|\Rea z|/T)^{-k}.
\]
The unit interval count of Lemma~\ref{un:count} gives
\(\sum_z(1+|\Rea z|/T)^{-3}\ll T\log T\).
Since \(|e^{i\ell uz}|\le T^{d/2}\) on the support of \(W\),
the extension follows on using \(J+3\) in place of \(J\).

On \(L^2(\mathbb R)\) take
\[
 v_z(u)=\sqrt{g(u)}e^{i\ell uz},\qquad
 \mathcal A=\sum_{|\Rea z|\le T}w_z v_zv_{\bar z}^* .
\]
Here \(xy^*\) has kernel \(x(u)\overline{y(v)}\).
The involution \(\rho\mapsto1-\bar\rho\) acts by
\(z\mapsto\bar z\) with multiplicities, even for a non-self-dual
form. It exchanges each summand with its adjoint. Hence
\(\mathcal A=\mathcal A^*\), and its range lies in the span of
the \(N_{\rm d}\) vectors indexed by distinct locations.
Since \(\overline{v_{\bar z}(u)}v_z(u)=g(u)\), we obtain
\[
 \operatorname{tr}\mathcal A=\sum_{|\Rea z|\le T}w_z
 =M\int H+O(T).
\]
Indeed replacing \(w_z\) by \(H(\Rea z/T)\) contributes an error
of \(O(N/T)\), and partial summation in Lemma~\ref{un:count}
gives error \(O(T\int |H'|)\).
The kernel is \(\sqrt{g(u)g(v)}S(u-v)\), so
\[
 |\operatorname{tr}\mathcal A|^2
 \le N_{\rm d}\operatorname{tr}(\mathcal A^*\mathcal A)
 =N_{\rm d}\iint g(u)g(v)|S(u-v)|^2\,du\,dv
 =N_{\rm d}M\|S\|_W^2
\]
by Cauchy--Schwarz on the nonzero eigenvalues. Now use
\(N=2M+O(T)\) and \(T/M=2\pi/\ell\).
\end{proof}

\subsection{The explicit formula and separation of the prime powers}
\label{un:ef}
We now evaluate the moment in \eqref{un:rki} up to an error
tending uniformly to zero. Write \(m=p^k\) in sums over
prime powers and set
\[
 P_F(d,T)=\frac{2}{\ell^2}\sum_{m=p^k\le T^d}
 \frac{(\log p)^2|a(m)|^2}{m}\,W\left(\frac{\log m}{\ell}\right).
\]

\begin{proposition}\label{un:momentprop}
For fixed \(H,\chi,d,d',\eta\) as above, uniformly for the forms
of Theorem~\ref{un:thm},
\begin{equation}\label{un:mainmoment}
 \|S\|_W^2=\|H\|_2^2\left(\frac nd+P_F(d,T)\right)+O(\ell^{-1}).
\end{equation}
\end{proposition}
\begin{proof}
Put \(\phi(t)=H_T(t/T)e^{i\ell ut}\).
The explicit formula in our normalization is
\begin{align}
 \sum_z\phi(z)
 &=\frac1{2\pi}\int_{\mathbb R}\phi(t)B_{1/2}(t)\,dt
 \notag\\
 &\quad-\sum_{m=p^k}\frac{\log p}{\sqrt m}
 \left(a(m)\Theta_m^+(u)+\overline{a(m)}\Theta_m^-(u)\right),
 \label{un:explicit}\\
 \Theta_m^\pm(u)&=\frac{T}{2\pi}\widehat H_T
 \left(\frac{T}{2\pi}(\pm\log m-\ell u)\right).\notag
\end{align}
Indeed integrate
\((\Lambda'/\Lambda)(s)\phi((s-1/2)/i)\)
on the lines \(2\) and \(-1\), subtracting the left integral,
with measure \(ds/(2\pi i)\). For fixed \(T\) the test decays
rapidly in this strip. In each unit interval sufficiently far
from zero, the intervals of radius \(\log^{-2}|y|\) about the
nearby ordinates have total length \(O(1/\log |y|)\) by
Lemma~\ref{un:count}. Take horizontal sides at the remaining
heights \(y\) in both directions. Subtract the Hadamard logarithmic
derivative at \(2+iy\) from that at \(x+iy\), \(-1\le x\le2\).
Zeros with \(|y-\gamma|>1\) contribute \(O(\log |y|)\) by
summation of \(O(|y-\gamma|^{-2})\). The nearer ones contribute
\(O(\log^3|y|)\). At \(2+iy\) the logarithmic derivative is
\(O(\log|y|)\) by Stirling and the Euler product. This justifies
removal of the horizontal sides for each fixed \(F,T,u\).
The resulting identity is exact.

Reflect the left integral by \(s\mapsto1-s\). The two integrals
on \(\Rea s=2\) now have tests \(\phi((s-1/2)/i)\) and
\(\phi(-(s-1/2)/i)\) for \(F\) and \(\widetilde F\), respectively.
The gamma integrals move to the critical line without poles by
the bound on \(\Rea\mu_j\). Changing \(t\) to \(-t\) in the
dual integral adds the conjugate logarithmic derivative,
giving \(B_{1/2}\).

Expand the finite logarithmic derivatives absolutely at real
part two. For each \(m\) separately we have
\[
 \frac1{2\pi i}\int_{(2)}
 m^{-s}\phi\left(\pm\frac{s-1/2}{i}\right)\,ds
 =\frac1{2\pi\sqrt m}\int_{\mathbb R}
      e^{-it\log m}\phi(\pm t)\,dt
 =\frac{\Theta_m^\pm(u)}{\sqrt m}.
\]
The shift here is of an entire integrand. The coefficients are
\(-(\log p)a(m)\) and \(-(\log p)\overline{a(m)}\), respectively.
Only finitely many transforms are nonzero for fixed \(T,u\).
This proves \eqref{un:explicit}.

Replace \(B_{1/2}\) by \(\ell\). The squared \(W\)-norm of
the error is at most
\[
 \frac{\|W\|_\infty}{2\pi\ell M}
 \int_{\mathbb R}|H_T(t/T)|^2|B_{1/2}(t)-\ell|^2\,dt
 \ll\ell^{-2}
\]
by Plancherel, \eqref{un:stir} and the rapid decrease of
\(H_T-H\) outside \([-1,1]\). The main term
\(M\widehat H_T(-Mu)\) has squared norm
\[
 \int W(-v/M)|\widehat H_T(v)|^2\,dv
 =W(0)\|H\|_2^2+O(M^{-1}).
\]
Indeed \(W\) is Lipschitz, and
\(\int |v||\widehat H_T(v)|^2\,dv\ll 1\).

In the variable \(\ell u\) all transforms are supported
within \(4\pi T^{-1+\eta}\) of their respective centers
\(0,\pm\log m\). A term meeting \(|u|\le b\) must have
\(m\le T^{d'}\) for large \(T\). Distinct centers in this
range are separated by at least \(T^{-d'}\), by integrating
\(1/x\) between successive integers. Since \(d'<1-\eta\),
these supports are disjoint. Uniqueness of prime factorization
excludes repetitions among the \(m\)'s.

In particular the gamma main term is orthogonal to the
prime terms in the weighted integral. For each sign,
\[
 \int_{\mathbb R}|\Theta_m^\pm(u)|^2\,du
 =\frac{T}{2\pi\ell}\|H_T\|_2^2 .
\]
Dividing by \(M\) and using the Lipschitz bound for \(W\) gives
\[
 \|\Theta_m^\pm\|_W^2
 =\frac{\|H_T\|_2^2}{\ell^2}
 \left(W\left(\frac{\log m}{\ell}\right)
       +O\left(\frac{T^{-1+\eta}}{\ell}\right)\right).
\]
This holds also for centers just outside the support of \(W\).
With \(\sigma=1+2/\ell\) we have \(m^{\sigma-1}\le e^{2d'/n}\)
for \(m\le T^{d'}\). Hence Lemma~\ref{un:rs} gives
\[
 \sum_{m=p^k\le T^{d'}}
 \frac{(\log p)^2|a(m)|^2}{m}
 \le d'\log T\,e^{2d'/n}\left(-\frac{D'}D(\sigma)\right)
 \ll_{n,A}\ell^2.
\]
Thus the error from replacing \(W\) by its value at each
center is \(O(T^{-1+\eta}/\ell)\) in the sum of squared norms.
The sum of the main terms is \(\|H_T\|_2^2P_F(d,T)=O(1)\),
since both signs occur and \(W\) vanishes for \(\log m>d\log T\).
The gamma error has norm \(O(\ell^{-1})\), and the extension
error of Lemma~\ref{un:rk} has norm \(O_J(T^{-J})\).
By Cauchy--Schwarz their contribution to the squared norm
is \(O(\ell^{-1})\). Using \(\|H_T-H\|_2\ll T^{-1}\) and
\(W(0)=n/d\) proves \eqref{un:mainmoment}.
\end{proof}

\subsection{Proof of Theorem~\ref{un:thm}}\label{un:finish}
We first apply Lemma~\ref{un:rs} uniformly. For a fixed
representation the simple pole of \(D\) gives a more precise
evaluation of the positive measure needed in the same argument.

\begin{proof}[Proof of \eqref{un:uniform}]
For \(m=p^k\le T^d\) put \(x=(\log m)/(d\log T)\). Then
\begin{equation}\label{un:triangle}
 (\log p)W\left(\frac{\log m}{\ell}\right)
 =\frac{\ell}{k}x(1-x)\le\frac{\ell}{4}.
\end{equation}
Since \(m^{2/\ell}\le e^{2d/n}\), positivity gives
\[
 P_F(d,T)\le
 \frac{e^{2d/n}}{2\ell}
 \left(-\frac{D'}D(1+2/\ell)\right)
 \le \frac n4 e^{2d/n}+O_{n,A}(\ell^{-1}).
\]
Lemma~\ref{un:rk} and Proposition~\ref{un:momentprop} imply
\[
 \limsup_{T\to\infty}\ \sup_{\max|t_j|\le AT}
 \frac{N}{N_{\rm d}}
 \le\frac{2\int H^2}{(\int H)^2}
 \left(\frac nd+\frac n4 e^{2d/n}\right).
\]
Choose \(H=1\) on \([-1+\xi,1-\xi]\) and let \(\xi\downarrow0\).
The prefactor tends to one. Finally let \(d\uparrow1\) and
take reciprocals. For each \(d\) we may take \(d'=(1+d)/2\)
and \(\eta=(1-d)/4\). All cutoffs are fixed before the
height limit, so no uniformity as \(d\uparrow1\) is required.
\end{proof}

\begin{remark}[A check with fixed support]\label{un:strict}
In fact \(N_{\rm d}(T,F)\ge c_n N(T,F)\) for all sufficiently
large \(T\) depending only on \(n,A\). Keep the exponential
inside the maximum in \eqref{un:triangle} and set
\[
 B_n=\max_{0\le x\le1}x(1-x)e^{2x/n}<\frac{e^{2/n}}4 .
\]
The two factors attain their maxima at different points.
Since \(m^{2/\ell}=e^{2dx/n}\), we have
\[
 P_F(d,T)\le\frac{2B_n}{\ell}
    \left(-\frac{D'}D(1+2/\ell)\right)
 \le nB_n+O_{n,A}(\ell^{-1}).
\]
Choose \(d<1\) sufficiently close to one and then \(\xi>0\)
sufficiently small that
\[
 \frac{1/d+B_n}{1-\xi}<1+\frac{e^{2/n}}4.
\]
For the preceding choice of \(H\), the factor
\(2\int H^2/(\int H)^2\) is at most \(1/(1-\xi)\).
Thus with a single fixed choice of the test functions the
uniform upper limit of \(N/N_{\rm d}\) is strictly below
\(1/c_n\).
\end{remark}

\begin{proof}[Proof of \eqref{un:fixed}]
Write \(R=\log T\) and, with \(\delta_y\) denoting a unit
point mass, put
\[
 \nu_R=\frac1R\sum_{m=p^k}
 \frac{(\log p)|a(m)|^2}{m}\,\delta_{(\log m)/R}.
\]
For fixed \(F\) and any \(s>0\),
\[
 \int_0^\infty e^{-sy}\,d\nu_R(y)
 =-\frac1R\frac{D'}D(1+s/R)\longrightarrow\frac1s.
\]
Consequently \(\int f\,d\nu_R\to\int_0^\infty f(y)\,dy\)
for every continuous compactly supported \(f\) on \([0,\infty)\).
Indeed, approximate \(f(-\log v)/v\), extended by zero at
\(v=0\), uniformly on \([0,1]\) by polynomials. On multiplying
by \(v=e^{-y}\) the error is bounded by a constant times
\(e^{-y}\) with arbitrarily small constant, and the integrals
of the polynomial terms converge by the displayed limit.

By \eqref{un:triangle} and \(k\ge1\), applying this convergence
to \(f(y)=(y/d)(1-y/d)_+\) gives
\[
 \limsup_{T\to\infty}P_F(d,T)
 \le \frac2n\int_0^d \frac yd\left(1-\frac yd\right)dy
 =\frac{d}{3n}.
\]
Now \eqref{un:rki} and \eqref{un:mainmoment} give
\(\limsup N/N_{\rm d}\le n/d+d/(3n)\) after removing the
height smoothing. Let \(d\uparrow1\).
\end{proof}

\appendix
\section{Test functions and coefficients for degree four}\label{paper:arrays}

\sectionopening{In this appendix, we give the rational coefficients
used to prove \(\kappa_4>0.366910\) and \(\kappa_4^{\rm d}>0.687362\)
in Theorem~\ref{thm:four}. Both estimates follow from
Proposition~\ref{ax28e:transfer} once we bound \(B_{\rm env}\) and
\(I(\mathcal E)\). The first list specifies the \(31\) test functions.
The second gives their coefficients at the nodes of the
quotient \(r\) and on the two exterior intervals.
All decimals in the lists are exact.}

\paragraph{The test functions.}
Fix \(y=2.33\) in Lemma~\ref{ax28e:lp}. Write
\(\mathcal T_j(x)\) for the pair of a function and a constant
specified by entry \(j\) of the first list. The symbols
\texttt{T}, \texttt{J}, and \texttt{W} give respectively
\[
 (T_0,1),\qquad (J(a,p,k),1),\qquad (W(w,u,A),1)
\]
as in \eqref{ax28d:J} and \eqref{ax28b:W}, with \(T_0(t)=t/3\).
For \texttt{W}, each \((c,j)\) contributes \(c\) times
function \(j\) to \(A\). Thus entry \(4\) uses
\(A=J(3.4255,5.6225,1.69298)\).
For \texttt{F} the six parameters \((w,d,e,k,h,q)\)
give the pair \((Q_x,C_x)\) of \eqref{ax28f:pair}.

\paragraph{The coefficients.}
An entry beginning with \(x_i,a_i,h_i\) followed by pairs
\((j,c_{ij})\) defines
\[
 \mathcal P_i(x)=a_i(p+xz,P+xH)+h_i(s-xv,S_0+xG_0)
                  +\sum_j c_{ij}\mathcal T_j(x).
\]
For example, the second node is \(x_2=-0.50458\). Its entry gives
\begin{align*}
 \mathcal P_2(x)
 &=0.159080392(p+xz,P+xH)+0.245290088(s-xv,S_0+xG_0)\\
 &\quad +0.109489047(T_0,1)+0.213484789\mathcal T_5(x).
\end{align*}
We evaluate this pair at \(x_2\) for the nodal inequality and
at \(x_1,x_3\) for the two adjacent averages.

\paragraph{Verification.}
The entries marked \texttt{left} and \texttt{right} give
\(\mathcal P_0\) and \(\mathcal P_{22}\). By
Lemmas~\ref{ax28e:lp} and~\ref{ax28f:chord} we use
\begin{align*}
 \mathcal P={}&\{\mathcal P_0(x_1),\mathcal P_{22}(x_{21})\}
 \cup\{\mathcal P_i(x_i):1\le i\le21\}\\
 &{}\cup\left\{\tfrac12\bigl(\mathcal P_i(x_{i+1})+
                  \mathcal P_{i+1}(x_i)\bigr):1\le i<21\right\}.
\end{align*}
Taking the maximum of \(0\) and the constants \(C\) in
\(\mathcal P\) gives \(B_{\rm env}\). Taking the pointwise maximum of
\(0\) and \(1-Q(t)\) for \((Q,C)\in\mathcal P\) gives \(\mathcal E(t)\).
Section~\ref{ax28j:four} describes the interval estimates for
\(B_{\rm env}\) and \(\int_1^2 \mathcal E(t)\,dt/t\).

\begingroup\footnotesize
\begin{verbatim}
 1  J 3.92761 2.95225 3.25316
 2  T
 3  J 3.4255 5.6225 1.69298
 4  W 2.10144 0.65291 (1,3) (0,2)
 5  F 2.217024 0.896685 0.156001 1.101625 1.027664 1.047695
 6  F 2.293789 0.950557 0.310543 1.177636 0.887074 0.980867
 7  F 2.322897 0.922563 0.379981 1.170267 0.974913 1.041789
 8  F 2.363209 0.946574 0.322479 1.186669 0.893212 1.011983
 9  F 2.371728 0.950795 0.309814 1.203345 0.888089 0.999011
10  F 2.398588 0.953528 0.301298 1.199199 0.870969 1.005104
11  F 2.390672 0.957243 0.289279 1.173264 0.88496 1.004082
12  F 2.408281 0.949069 0.315063 1.20554 0.866526 0.999259
13  F 2.42125 0.956466 0.291793 1.215404 0.845613 0.979782
14  F 2.421548 0.957878 0.287168 1.220271 0.847847 0.975225
15  J 2.94441 1.75524 1.20164
16  F 2.300154 0.850416 -0.446438 1.103659 1.016746 1.063065
17  J 2.48983 3.84091 0.27434
18  F 2.344743 0.78308 -0.551564 1.006433 1.136633 1.064781
19  F 2.604615 0.358569 -0.790805 1.367176 1.250921 0.706555
20  F 2.303371 0.808436 -0.484142 1.134209 1.012309 1.141328
21  J 2.85532 3.85071 0.93461
22  J 3.83282 4.2756 3.01842
23  F 2.655164 0.471522 -0.739884 1.476491 0.780849 1.162374
24  F 2.562313 0.672005 -0.740544 0.849963 1.028601 0.975382
25  F 2.320141 0.836828 -0.501671 1.132054 1.050622 1.139086
26  F 2.329139 0.835397 -0.501745 1.135567 1.045317 1.140853
27  F 2.320284 0.836078 -0.502103 1.131492 1.050434 1.138084
28  F 2.592782 0.381589 -0.822345 1.379691 1.221341 0.70993
29  J 3.72939 2.57154 1.98713
30  J 3.98287 2.92435 3.3142
31  J 3.98783 4.72421 6.68142

left   0.0   0.2412957
    (1,0.287276156)  (2,0.974820485)  (4,0.601212926)
-0.965604   0.914856918   0.18589391
    (2,0.237502363)
-0.50458   0.159080392   0.245290088
    (2,0.109489047)  (5,0.213484789)
-0.45067   0.0   0.274951678
    (5,0.076643826)  (6,0.017605762)  (7,0.17264415)
-0.286985   0.0   0.268581053
    (8,0.000116175)  (6,0.184431683)  (7,0.082562997)
-0.248745   0.0   0.203679578
    (8,0.260532436)  (7,0.003541012)
-0.200199   0.0   0.189870077
    (8,0.075134019)  (9,0.186310708)
-0.185684   0.0   0.156682818
    (10,0.203775024)  (11,0.058732507)
-0.09301   0.0   0.14433614
    (12,0.160180192)  (13,0.10025696)
-0.057386   0.001330424   0.12434895
    (14,0.257737912)  (15,0.001734171)
-0.035605   0.0129175   -0.199265512
    (16,0.239588758)  (17,0.000653576)  (18,0.02053185)  (19,0.000165556)
0.0   0.004168787   -0.310978801
    (15,0.007756696)  (18,0.186392067)  (20,0.082338764)  (21,0.011603503)
0.03169   0.0   -0.3596814
    (22,0.02701205)  (17,0.006538168)  (15,0.009632653)  (18,0.264068055)
    (23,0.006184284)  (21,0.003849104)
0.056231   0.0   -0.215701475
    (4,0.065236396)  (24,0.028509033)  (16,0.233729498)  (17,0.00637779)
    (15,0.001199451)  (21,0.004002824)
0.102691   0.0189967   -0.262319673
    (4,0.042113439)  (24,0.055875988)  (16,0.200701334)  (15,0.000784299)
    (25,0.014702428)
0.126133   0.063441032   -0.436880327
    (24,0.141212287)  (5,0.004387779)  (18,0.0384974)  (26,0.111591873)
    (21,0.004948492)
0.161723   0.072720535   -0.470876376
    (24,0.178000202)  (27,0.119636821)  (5,0.004115593)  (15,0.001321918)
    (21,0.015591446)
0.278996   0.168948542   -0.430097223
    (1,0.087421514)  (4,0.066763886)  (17,0.002286893)  (15,0.007439574)
    (28,0.083792644)  (18,0.133270465)  (21,0.023122608)
0.422049   0.151209945   -0.57360185
    (1,0.274617611)  (22,0.185700218)  (17,0.022527988)  (25,0.065174214)
    (29,0.084957747)  (30,0.541494386)
0.46493   0.078491828   -0.608286812
    (1,0.139584395)  (24,0.222191813)  (22,0.251183365)  (6,0.02507164)
    (17,0.112976759)  (15,0.023854933)
0.674635   0.0   -0.429323779
    (1,0.440318171)  (4,0.466567458)  (22,0.278011471)  (17,0.045907959)
    (23,0.090827888)
0.784392   0.002606801   -0.429456053
    (1,0.364421653)  (4,0.500019189)  (22,0.279469885)  (15,0.008030476)
    (23,0.09018732)  (21,0.004671778)
right   0.0   -0.547436257
    (1,1.024958558)  (31,0.65711994)  (4,0.166635485)  (29,0.082560051)
\end{verbatim}
\endgroup

\paragraph{Reproduction of the numerical bounds.}
The ancillary files contain release 1 of the computations.
Place the files in the same directory and run
\texttt{python3 verify.py} with NumPy and python-flint installed
and assertions enabled. The four programs
\path{degree4.py}, \path{degrees23.py}, \path{energy.py} and
\path{higher.py} use the fixed data above, including the
coefficients in \path{paper_chord.json}. No optimization is required.
The file \path{verification.txt} records the versions and complete
output. The SHA-256 digest of \path{SHA256SUMS}, listing the five
programs and the JSON file, is the concatenation of
\begin{center}\ttfamily
 b1139b52d99ead1acf19325c4e52e817\\
 c4beebe3c8471cd3940e649124ab483a
\end{center}

\medskip
\noindent Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\\
Email address: \href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}

\end{document}